%% file: main.tex
\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,hyperref,booktabs}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\title[Hadamard orders after Young]{Hadamard orders after Young: almost all multiples of 64, prime targets, explicit bounds, and a formal verification of Young's theorem}
\author{Patrick Farrell}
\begin{document}
\input{sections/abstract}
\maketitle
\input{sections/intro}
\input{sections/framework}
\input{sections/almost}
\input{sections/primes}
\input{sections/sixteen}
\input{sections/explicit}
\input{sections/obstructions}
\input{sections/availability}
\appendix
\input{sections/verification}
\input{sections/referee}
\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}

%% file: sections/abstract.tex
\begin{abstract}
Young proved that the orders of real Hadamard matrices have positive
lower density by adding widths of labelled weighing matrices.
We show that almost every multiple of $64$ is a Hadamard order, giving
lower density at least $1/64$. For a positive lower proportion of odd
$m$, order $16m$ suffices. We also obtain order $4096P$ for almost all
primes $P$, and order $4P$ for almost all primes $P\equiv1\pmod{64}$.
The main counting step replaces two primality conditions by congruence
conditions in mean square. A separate argument gives at least
$2^{-1678}x$ distinct Hadamard orders up to $x$ for every real $x\ge1$.
Young's theorem is verified in Lean with no hypotheses, and each of
our results is verified in Lean from the published theorems it cites.
\end{abstract}

%% file: sections/intro.tex
\section{Introduction}

A real Hadamard matrix of order $v$ is a matrix
$J\in\{-1,1\}^{v\times v}$ with $JJ^{\mathsf T}=vI$.
Write $H(v)$ for its existence and count the distinct orders by
\[
 D(x)=\#\{1\le v\le x:H(v)\}.
\]
For $v>2$ we must have $4\mid v$. After making the first row
positive by column sign changes, the four sign pairs in rows two
and three occur equally often by orthogonality. The Hadamard
conjecture asserts that $4\mid v$ suffices.

Using Paley matrices, de Launey and Gordon
\cite[abstract and proof of Theorem~1.3]{deLauneyGordon} obtained
$D(x)\ge(x/\log x)\exp((C+o(1))(\log\log\log x)^2)$
with $C=0.8178\ldots$.
Young \cite[Corollary~1.2]{YoungPackets} proved
$D(x)\gg x/8^{\log^* x}$ even for symmetric matrices, where
$\log^* x$ counts binary logarithms down to at most two.
He then proved positive lower density by constructing $H(64m)$
for a positive lower proportion of odd integers $m$
\cite[Theorem~1.1]{YoungDensity}.

Theorem~\ref{thm:almost} shows that $H(64m)$ holds for almost
every odd $m$. By doubling, almost every multiple of $64$ is a
Hadamard order. In particular
\[
 \liminf_{x\to\infty}\frac{D(x)}x\ge\frac1{64}.
\]

Young uses square matrices $W$ with entries in $\{0,1,-1\}$ and
$WW^{\mathsf T}=tI$. The weight is $t$. The columns fall into $t$
classes of a common size called the width, with one nonzero entry
per class in each row. At fixed weight the widths add under direct
sums. For weight $8n$ Young obtains a dyadic width $d$ for every
$n$ and a width $8b$ with $b$ odd for many odd $n$.
Since $\gcd(d,8b)\mid8$, these widths generate $8p$ for $p\ge bd$.
We choose primes $p$ with $H(p-1)$, so Young's construction
and doubling give $H(8p)$. Filling the classes with this matrix
gives $H(64pn)$.

We obtain the second width for almost every odd $n$ by writing
$n=qL+2v$ with $q,2L-1,2v-1,2L-4v-1$ prime. Averaging over $n$
lets us replace the two conditions involving $v$ by congruences
and count $qL$ in a short interval. The sum of reciprocals of
the available primes $p$ tends to infinity. Counting divisors $p$
and the exceptional cofactors $m/p$ gives a factorization $m=pn$ with both widths
and $p\ge bd$ for almost every odd $m$.

A set of density zero could contain every prime. In
Theorem~\ref{thm:primes} we factor the predecessor of a prime $P$
and count the exceptional cofactors with their multiplicities.
This gives $H(4096P)$ with $o(x/\log x)$ exceptions up to $x$. In the
progression $P\equiv1\pmod{64}$ we get $H(4P)$ with the same
exceptional set bound.

Theorem~\ref{thm:sixteen} gives $H(16m)$ for a positive lower
proportion of odd $m$. A skew conference matrix lets us superpose two
blocks in Young's construction. We then compress pairs of columns
with equal supports. The construction requires one more prime.
We count representations of this prime first, then bound the number
of representations of the same odd part.

Theorems~\ref{thm:almost}, \ref{thm:primes} and \ref{thm:sixteen}
use the unrefereed preprint of
Ter\"av\"ainen \cite[Theorem~1.1]{Teravainen} to count linear
forms in primes, and Khale's zero-free region
\cite[Theorem~1.1]{Khale} to count products in short intervals.
The prime case also uses Bombieri--Vinogradov. As written, the
proofs use Siegel's theorem, so their thresholds are ineffective.
The generalized Riemann hypothesis for Dirichlet $L$-functions is
now proved, by Alp\"oge \cite{Alpoge}, with a proof in Lean
\cite{RHLean}. With it the
thresholds of Theorems~\ref{thm:almost}, \ref{thm:primes} and
\ref{thm:sixteen} are effective (Remark~\ref{rem:grh}). We have not
computed them.

For the dyadic widths we prove that every $n\ge2^{3900}$ is a
sum of three positive integers with no prime factor exceeding
$(\log n)^{200}$ (Theorem~\ref{thm:smooth}).
Theorem~\ref{thm:explicit} makes Young's density argument effective
using Bennett et al.~\cite{BMOR} and a weak form of Helfgott's
minor arc estimate with corrected constants
\cite{Helfgott,HelfgottBook,GoldbachCorrection}.
We obtain $D(x)\ge 2^{-1678}x$ for $x\ge1$ and
$D(x)>x/3\,264\,000\,000$ for $x\ge2^{2^{2^{1769}}}$. Below this threshold we construct
$H(2^{1677}n)$ for at least half the integers $1\le n\le x/2^{1677}$.
The same count, applied to $n=(p-1)/2^{1677}$, supplies primes
with $H(p-1)$ at the threshold.

Section~\ref{sec:obstructions} bounds the lengths attainable by
several constructions of complementary sequences. For instance,
a fixed word of unit vectors in $\mathbb R^r$ has only
$O(r\log X)$ complementary prefixes of length at most $X$.
Whether a fixed number of doublings suffices for every odd part
remains open here.

\paragraph{Formal verification.}
Young's positive density theorem is proved in Lean~4 with Mathlib,
with no hypotheses. Each of our main results is proved in Lean from
the published theorems it cites (Ter\"av\"ainen \cite{Teravainen}, Khale \cite{Khale}, Bennett et al.\
\cite{BMOR} and a weak form of Helfgott's estimate \cite{Helfgott}), which enter the Lean proofs
as explicit hypotheses; Table~\ref{tab:lean-headlines} lists them.
The Lean code is public (see the section on Lean proofs before the
appendices) and Appendix~\ref{app:verification} describes what it
checks.

AI agents (OpenAI Codex and Anthropic Claude) produced the new
results and proofs in this paper using Young's framework.
Appendix~\ref{app:referee} reports the independent checks of the
arguments and numerical calculations.
The proofs of the main results do not use the generalized Riemann
hypothesis. Remark~\ref{rem:grh} uses it, as a theorem, for the
effective thresholds and for shorter intervals in
Proposition~\ref{prop:width}.

In divisibility formulas $[a,b]$ denotes the least common multiple,
$(a,b)$ the greatest common divisor and $\nu_2(a)$ the exponent of
two in $a$. Logarithms are natural unless otherwise indicated.

%% file: sections/framework.tex
\section{Widths and prime counts}\label{sec:framework}

A weighing matrix of weight $t$ is a square matrix $W$ over
$\{0,1,-1\}$ with $WW^{\mathsf T}=tI$. Following Young, write $R(t,b)$
when such a matrix of order $tb$ admits $t$ column labels so that each
row has one nonzero entry of each label. Each column has $t$ nonzero
entries since $W^{\mathsf T}W=tI$. Counting entries of one label shows
that it occurs on exactly $b$ columns. We call $b$ the width.

\begin{lemma}[{\cite[Lemma~2.1]{YoungDensity}}]\label{lem:rules}
At fixed weight, widths add. Also $R(t,b)$ and $H(b)$ imply $H(tb)$.
If the rows of a weighing matrix of weight $t$ can be paired so that
each pair sees each of $2t$ column labels once, the same order admits
a labelled matrix of weight $2t$.
\end{lemma}
\begin{proof}
Take a direct sum with common labels for addition. For filling,
multiply each group of equally labelled columns on the right by a
Hadamard matrix of order $b$. Exactly one sign contributes to each
entry and the row Gram matrix is multiplied by $b$. For pairing,
replace $r,s$ by $r+s,r-s$. The supports are disjoint and this
operation on all pairs doubles the row Gram matrix.
\end{proof}

Here are the other matrix inputs from Young. A dyadic integer means a
nonnegative integer power of two, with $1$ allowed.
\begin{theorem}[{\cite[Lemmas~2.2, 3.1--3.3 and \S4.3]{YoungDensity}}]
\label{thm:young}
Uniformly for $1\le N\le U$, there is a dyadic $d$ with
$R(2N,d)$ and $d\le(\log\log U)^{o(1)}$ as $U\to\infty$.
For an odd prime $p$, $H(p-1)$ implies $H(4p)$.

Let $u\le v$ be positive odd integers, $L=u+2v$, $n=qL+2v$.
If $q,2u-1,2v-1,2L-1$ are odd primes and $H(n-u)$ holds, then
\[
 R(8n,8[u,v]).
\]
\end{theorem}
In the last assertion Young's block size is four, with
$\ell=L$, $c=u$, $r=2v$ and $a=n-u$. Thus $\ell\ge3c$ and
$4[c,r]=8[u,v]$. The commuting blocks are Young's $X_L,Y_u,Y_v$,
with $Y_v$ tensored by the order two Walsh matrix, and
$J_a\otimes X_1$ for a Hadamard matrix $J_a$ of order $a$.

We derive the first assertion of Theorem~\ref{thm:young} here
using Kolpakov's construction. The following theorem supplies its
smooth summands.
\begin{theorem}\label{thm:smooth}
Every integer $n\ge2^{3900}$ is a sum of three positive integers
whose prime factors are all at most $(\log n)^{200}$.
\end{theorem}
We prove this in Section~\ref{sec:ex-smooth} by the circle method.
The only prime count needed there follows from an elementary
estimate for the central binomial coefficient.

The packet recursion in \cite[Lemma~6]{Kolpakov} accepts any fixed
exponent $\kappa$ for which the three-summand assertion holds,
in particular $\kappa=200$. For a sufficiently large $s$-bit target,
group the prime factors of each summand, closing a group whenever
its product reaches $2^{64}$. Merge a final short group into its
predecessor if there is one. Each prime is at most $s^\kappa$,
so even after merging, each product is below $2^{128}s^\kappa$.
For $s\le t$ this fits in
$\lceil C_0\log_2(2t)\rceil$ bits by choosing $C_0$ after $\kappa$.

With this choice Kolpakov's argument
\cite[\S\S3,4, (2)]{Kolpakov} gives a packet
of length $N<2^t$ and order $2^w$ with $w=O(3^{\log^* t})$, where
$\log^*$ counts binary logarithms down to at most two. Taking
$t=1+\lfloor\log_2 U\rfloor$ gives $w=o(\log\log t)$, hence
$2^w\le(\log\log U)^{o(1)}$. Cyclic substitution gives
$R(2N,2^{w-1})$ as in \cite[Lemma~2.2]{YoungDensity}.
We recall packets and this substitution in Section~\ref{sec:ex-packets}.

Young's Appendix~A uses five squares of smooth integers from
Drappeau and Shao \cite[Theorem~1.1]{DS}. Kolpakov originally used
their Theorem~2.4 with $k=1$ and three summands, taking a sufficiently
large exponent in the smoothness bound. Their Propositions~8.2
and 8.4 give a positive main term in that case. Theorem~\ref{thm:smooth}
supplies the three summands independently.

Two consequences will be useful. For all large $U$,
\begin{equation}\label{eq:dyadic}
 1\le v\le U,\qquad 2^{\nu_2(v)}\ge(\log\log U)^{1/3}
 \quad\Longrightarrow\quad H(v)
\end{equation}
by applying the dyadic assertion to the odd part of $v$, filling with
a Sylvester matrix and doubling \cite[Corollary~2.3]{YoungDensity}.
Here and below doubling means tensoring with the order two Walsh
matrix. Also, if $R(t,b)$ and $R(t,d)$ hold with $d$ dyadic, put
$h=2^{\nu_2(b)}$. Then
\begin{equation}\label{eq:combine}
 h\mid w,\qquad w\ge bd,\qquad H(w)
 \quad\Longrightarrow\quad H(tw).
\end{equation}
Indeed $(b,d)\mid w$, so we may solve $ib\equiv w\pmod d$ with
$0\le i<d/(b,d)$. Now $w-ib$ is a nonnegative multiple of $d$.
The same proof only needs $w\ge bd/(b,d)$.

\subsection{Uniform upper bounds}
We record both versions of Young's sieve estimate to specify the
uniformity in the coefficients. For $k\ne0$ set
$G(k)=\prod_{\ell\mid k}(1+4/\ell)$, the product over primes.
It is submultiplicative and $G(k)\ll_\epsilon |k|^\epsilon$.
Expanding the square as a sum over squarefree divisors gives
\[
 \sum_{1\le k\le U}G(k)^2
 \le U\prod_p\left(1+\frac{(1+4/p)^2-1}{p}\right)\ll U .
\]

\begin{theorem}[{\cite[Lemmas~5.1 and 5.2]{YoungDensity}}]\label{thm:sieves}
Take $j=1$ or $2$ integral forms $a_i t+b_i$ with $a_i>0$ and
put $K=a_1$ or $K=a_1a_2(a_1b_2-a_2b_1)$, respectively. Suppose
$K\ne0$. In an interval of length $M\ge2$ the number of $t$ giving
prime values exceeding $M^{1/100}$ for all forms is
$\ll MG(K)/(\log M)^j$.

Restrict instead to $|t|\le CY$, in one class modulo $m\le Y^{1/5}$,
with all values prime and at least $cY$. For $|z|\le CY$ integral,
$J\ge0$, and $C,c>0$ fixed,
\[
 \sum_{t\ne z}G(t-z)^J
 \ll_{C,c,J}\frac{Y G(K)G(m)^{O_J(1)}}{m(\log Y)^j}.
\]
For $J=0$ one may include $t=z$.
\end{theorem}

The counts in Sections~\ref{sec:sixteen} and \ref{sec:explicit}
also use the arithmetic large sieve. We give a numerical constant
for the second application.
\begin{theorem}[{Arithmetic large sieve \cite[Theorem~45]{TaoSieve}}]
\label{thm:als}
Let $Q\ge1$. If a set of integers in an interval of length $M$
misses $\omega(p)<p$ classes at each prime $p\le Q$, its cardinality
is at most
\[
 \frac{M+2+10Q^2\ln(2Q)}
 {\displaystyle\sum_{d\le Q}\mu^2(d)
                \prod_{p\mid d}\frac{\omega(p)}{p-\omega(p)}}.
\]
One may also use $O(M+Q^2)$ in the numerator.
\end{theorem}
\begin{proof}[Proof of the explicit bound]
For the given set $\mathcal A$ put
\[
 S(\alpha)=\sum_{n\in\mathcal A}\exp(2\pi i n\alpha),\qquad
 h_p=\frac{\omega(p)}{p-\omega(p)} .
\]
Let $g_p$ equal $-1$ on the $\omega(p)$ excluded classes and $h_p$
elsewhere. Its mean is zero and its mean square is $h_p$. For squarefree $d\le Q$ put
$g_d=\prod_{p\mid d}g_p$ and $h_d=\prod_{p\mid d}h_p$.
By the Chinese remainder theorem the Fourier expansion of $g_d$
has only reduced frequencies $a/d$, and the sum of the squared
moduli of its coefficients is $h_d$. As $g_d=h_d$ on $\mathcal A$,
Cauchy--Schwarz gives
\[
 h_d|\mathcal A|^2\le
 \sum_{\substack{a\bmod d\\(a,d)=1}}|S(a/d)|^2 .
\]

For the upper bound take the matrix with rows indexed by all reduced
fractions modulo one of denominator at most $Q$, columns by the integers of the
interval, and entries $\exp(2\pi i an/d)$. Its row Gram matrix has
diagonal at most $M+2$. On either side of a center, out to distance
$1/2$, the $i$th nearest fraction is at distance at least $i/Q^2$.
Its geometric sum has modulus at most $Q^2/(2i)$. Summing to $Q^2$
bounds the absolute off-diagonal row sum by $Q^2(1+2\ln Q)$.
Thus the squared operator norm is at most the stated numerator.
Apply the matrix to the indicator of $\mathcal A$ and sum the
preceding inequality over squarefree $d$.
\end{proof}

%% file: sections/almost.tex
\section{Almost all multiples of 64}\label{sec:almost}
\begingroup
\newcommand{\pr}{\lambda}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\Delta}
\newcommand{\E}{\mathbb E}
\newcommand{\cP}{\mathcal P}
\newcommand{\C}{\mathcal C}

\begin{theorem}\label{thm:almost}
All but $o(x)$ odd integers $m\le x$ satisfy $H(64m)$. In particular
$\#\{v\le x:64\mid v,\ H(v)\}=x/64+o(x)$ and
$\liminf_{x\to\infty} D(x)/x\ge1/64$.
\end{theorem}

\subsection{Analytic inputs}
We use Young's matrix and sieve results (Theorems~\ref{thm:young}
and \ref{thm:sieves}), with the dyadic width supplied by
Theorem~\ref{thm:smooth} and Kolpakov's construction. We also
need the estimates below. Write $\Lambda$
for the von Mangoldt function and
\[
 \pr(m)=(\log m)\ind_{m\ {\rm prime}},\qquad
 \C_z(m)=\prod_{p\le z}\left((1-1/p)^{-1}\ind_{p\nmid m}\right).
\]
For a finite interval $I$ of integers we normalize the cube norm by
\[
 \|f\|_{U^k(I)}^{2^k}
 =\frac{1}{|\mathcal Q_k(I)|}
 \sum_{(y,h)\in\mathcal Q_k(I)}
 \prod_{\omega\in\{0,1\}^k}
 \operatorname{conj}^{|\omega|}f(y+\omega\cdot h),
\]
where $\mathcal Q_k(I)$ consists of the integer tuples $(y,h_1,\ldots,h_k)$
with all vertices $y+\omega\cdot h$ in $I$. Here $\operatorname{conj}$
denotes complex conjugation. On a finite group the average is over all
tuples in the group.

\begin{theorem}[{Ter\"av\"ainen \cite[Theorem~1.1]{Teravainen}, full interval case}]
\label{thm:tera}
For fixed $k\ge2$, $2\le w\le\exp((\log V)^{1/10})$ and some $c_k>0$,
\[
 \|\Lambda-\widetilde\Lambda_w\|_{U^k(V,2V]}
 \ll_k w^{-2^{-k-2}}+\exp(-(\log V)^{c_k}).
\]
Here $\widetilde\Lambda_w=\C_w$, multiplied by
$1-\chi(n)n^{\beta-1}$ if there is an exceptional real primitive
character of conductor at most $w$ with real zero
$\beta\ge1-c_0/\log w$ as in \cite{Teravainen}.
\end{theorem}

\begin{theorem}[{Khale \cite[Theorem~1.1]{Khale}}]\label{thm:khale}
For every character modulo $d\ge3$ and $|\tau|\ge10$,
$L(\sigma+i\tau,\chi)\ne0$ if
\[
 1-\sigma\le
 \big(10.5\log d+61.5(\log|\tau|)^{2/3}
                    (\log\log|\tau|)^{1/3}\big)^{-1}.
\]
\end{theorem}

\begin{theorem}[{Classical prime estimates \cite{Davenport}}]\label{thm:sw}
At heights $|\tau|\le10$ the region
$1-\sigma<c/\log(2d)$ is zero-free apart from a possible real
exceptional zero, which satisfies $1-\beta\gg_\epsilon d^{-\epsilon}$
for every $\epsilon>0$ (Siegel). For any fixed $A,B>0$,
$d\le(\log V)^B$ and $(r,d)=1$, Siegel--Walfisz gives
\[
 \sum_{n\le V,\ n\equiv r\bmod d}\pr(n)
 =V/\varphi(d)+O_{A,B}(V(\log V)^{-A}).
\]
We also use Mertens' estimates
\[
 \prod_{p\le y}(1-1/p)^{-1}\sim e^\gamma\log y,\qquad
 \sum_{p\le y}(\log p)/p=\log y+O(1).
\]
\end{theorem}

\begin{theorem}[{Dirichlet polynomial mean value \cite{MV}}]\label{thm:mv}
For arbitrary complex $c_n$,
$\int_{-U}^U|\sum_{n\le N}c_n n^{it}|^2\,dt
\ll(U+N)\sum_{n\le N}|c_n|^2$.
\end{theorem}

\subsection{The intermediate width}
\begin{proposition}\label{prop:width}
Let $Y=\exp((\log X)^{9/10})$. For all but $o(X)$ odd $n\in[X,2X]$
there is $b\le200Y^2$ with $\nu_2(b)=3$ and $R(8n,b)$.
\end{proposition}
We will write $m=pn$ and fill at weight $8n$ with width $8p$.
Since $Y=X^{o(1)}$, we can take $p$ much larger than $Y^2$ and
still have a divergent sum of reciprocals over the available primes
(Lemma~\ref{lem:aux}). We also need $\log Y$ large enough for the
short interval estimate of Lemma~\ref{lem:short}.

Write $Q=X/Y$ and choose $\dd$ to be the smallest power of two at least
$\log\log X$. Use
\[
 7Y\le L\le 7.1Y,\qquad 2.5Y\le v\le 2.6Y,\qquad Q/10\le q\le Q/3.
\]
Take $L$ odd, $v\equiv L\bmod\dd$, $q\equiv-3\bmod 2\dd$. Put
\[
 n=qL+2v,\qquad u=L-2v,\qquad a=(q+1)L-2u.
\]
Then $u,v$ are odd, $0<u\le v$, $n\equiv-L\bmod 2\dd$, and $2\dd\mid a$.
For $n\in[X,2X]$ we have $0.13Q<q<0.30Q$, and $a=n-u$ has
a Hadamard matrix by \eqref{eq:dyadic} at $U=3X$. If
\[
 q,\quad 2L-1,\quad 2v-1,\quad 2L-4v-1
\]
are prime, Theorem~\ref{thm:young} gives the required $b=8[u,v]$.

For $z$ fixed put
\[
 B(L,v)=\pr(2v-1)\pr(2L-4v-1),\quad
 B_z(L,v)=\C_z(2v-1)\C_z(2L-4v-1).
\]
For either weight define
\[
 F_B(n)=\sum_{qL+2v=n}\pr(q)\pr(2L-1)B(L,v),
\]
including all interval and congruence constraints above. For fixed odd $n$,
the condition $qL+2v=n$ places $qL$ in an interval of length $Y/5$.
The congruences fix one class each for $q$ and $L$ modulo $2\dd$,
so we normalize the count by $M=Y/\dd^2$. We prove
\begin{align}
 \lim_{z\to\infty}\limsup_{X\to\infty}
 \frac1{XM^2}\sum_{X\le n\le2X}|F_B(n)-F_{B_z}(n)|^2&=0,\label{replace}\\
 \lim_{\epsilon\downarrow0}\limsup_{z\to\infty}\limsup_{X\to\infty}
 \frac1X\#\{X\le n\le2X:n\ {\rm odd},\ F_{B_z}(n)<\epsilon M\}&=0.\label{model}
\end{align}
Indeed $F_B(n)=0$ implies $F_{B_z}(n)<\epsilon M$ or a difference
of at least $\epsilon M$. For fixed $\epsilon$ apply Chebyshev and
take upper limits first in $X$, then in $z$. Letting $\epsilon$ tend
to zero proves Proposition~\ref{prop:width}, since any positive
summand supplies a width.

\subsection{Linear forms with local weights}
The deduction of Lemma~\ref{forms} from Theorem~\ref{thm:tera}
has received the least scrutiny in the proofs of
Theorems~\ref{thm:almost} and \ref{thm:primes}. The preprint
of Ter\"av\"ainen has not been refereed, and our preliminary draft
gave only a sketch of this deduction. We give the details here,
allowing $z$ to grow as required for Theorem~\ref{thm:sixteen}.
Appendix~\ref{app:referee} describes the checks on this proof.
\begin{lemma}\label{forms}
In a fixed bounded rational polytope dilated by $Y$ in $r$ variables, let
$\psi_1,\ldots,\psi_j$ be fixed integral affine forms of pairwise nonproportional
nonzero linear parts with values $\asymp Y$ on the region. Restrict the variables
to any union of residue classes modulo a power of two $2\le D\le(\log Y)^2$
on which all forms are odd. Attach to each form either $\pr$ or $\C_z$,
with $2\le z\le(\log Y)^{14}$. Let $J_p$ consist of all indices for
$p\le z$ and only those carrying $\pr$ for $p>z$. Set
\[
 \beta_p=\E_{x\in\mathbb F_p^r}
 \prod_{i\in J_p}\frac{\ind_{\psi_i(x)\ne0}}{1-1/p}.
\]
If the dilated region has volume $\mathcal V$ and the selected classes have
density $\delta$ modulo $D$, the sum of the product of the weights is
\[
 2^j\delta\mathcal V\prod_{p>2}\beta_p+O_A(Y^r(\log Y)^{-A})
\]
for any fixed $A$, uniformly in the residue classes, $D$ and $z$.
\end{lemma}
\begin{proof}
We replace the prime weights one at a time, then count the remaining
congruence conditions by inclusion-exclusion. Fix $k=\max(2,j-1)$.

\smallskip\noindent\emph{The norm of the difference.}
Replace $\pr$ by $\Lambda$ on each prime-weighted form.
Its range contains $O(\sqrt Y\log Y)$ proper prime powers and
each value occurs at $O(Y^{r-1})$ points. This costs
$O(Y^{r-1/2}(\log Y)^{O(1)})$ in total.
Next replace $\Lambda$ by $\C_R$ with $R=(\log Y)^C$ for a
sufficiently large fixed $C>14$. Specifically,
Theorem~\ref{thm:tera} on $(V,2V]$ with $V\asymp Y$ gives
$\|\Lambda-\C_R\|_{U^k(V,2V]}\ll(\log Y)^{-B}$ for any fixed $B>0$
if $C>2^{k+2}(B+1)$. Indeed $R$ is in the permitted range, and
any exceptional conductor $q\le R$ is at least three, since zeta
has no real zero near one and there is no primitive character modulo
two. Theorem~\ref{thm:sw} with exponent $1/(2C)$ therefore gives
$1-\beta\gg_C R^{-1/(2C)}=(\log Y)^{-1/2}$. By Mertens the
exceptional correction is
$O_C((\log R)\exp(-c_C\sqrt{\log Y}))$ in supremum norm,
which bounds the normalized cube norm.
This use of Siegel's theorem makes the implied constant ineffective.
With the generalized Riemann hypothesis there is no exceptional
zero at this level and the constant is effective
(Remark~\ref{rem:grh}).

Cover the values of each form by a bounded number of adjacent intervals
$I=(V,2V]$, $V\asymp Y$. Use centered representatives in $\mathbb F_P$
for a prime $P\asymp Y$ chosen by Bertrand's postulate so large that
all forms on a bounding box, including the linear forms defining
its intersection with the polytope, take values in $(-P/2,P/2)$.
Require also
$P>4(k+2)V$ for every interval. For a function $f_I$ extended by zero
from one interval we then have
\[
 \|f_I\|_{U^k(\mathbb F_P)}^{2^k}
 =\frac{|\mathcal Q_k(I)|}{P^{k+1}}\|f_I\|_{U^k(I)}^{2^k}.
\]
Indeed the base point and its $k$ neighbors determine integer steps of
magnitude at most $V$. Adding any subset of the steps to the base
point stays in $(-P/2,P/2)$, so every group cube in $I$ lifts uniquely.
The ratio is at most one. Extend the weights by zero outside the
union of the intervals for their form. The triangle inequality
gives $\|f\|_{U^k(\mathbb F_P)}\ll(\log Y)^{-B}$ for the resulting
difference $f=\Lambda-\C_R$.

\smallskip\noindent\emph{Transfer to the forms.}
Write $e(t)=\exp(2\pi i t)$ and let $\bar u$ be the centered lift
of $u\in\mathbb F_P$. For an interval $I$ in the window of lifts
and a real $\alpha$, the Fourier coefficient of
$\ind_I(\bar u)e(\alpha\bar u)$ at $\xi$ has modulus
\[
 \frac1P\left|\sum_{n\in I}e((\alpha-\xi/P)n)\right|
 \ll\frac1{1+P\|\alpha-\xi/P\|},
\]
by the geometric sum formula, with $\|\cdot\|$ denoting distance
to the nearest integer.
The points $\xi/P$ are spaced $1/P$ apart, so the Fourier
$\ell^1$ norm is $O(\log P)$ uniformly in $\alpha$.

Write the box and the polytope as $b$ interval conditions on
integral linear forms. The coordinate conditions confine the lifts
to the box, where each form agrees with the centered lift of its
residue modulo $P$. Expand the residue
condition on the lifts into at most $D^r$ characters modulo $D$,
each with coefficient of modulus at most one. Each character
costs $O((\log P)^r)$ in Fourier $\ell^1$ norm on $\mathbb F_P^r$
by the preceding bound in each coordinate. Including the interval
conditions, the expansion into linear phases thus has total
coefficient mass $O(D^r(\log P)^{b+r})$.

In each telescoping term relabel the forms so that $\psi_1$
carries the difference $f$. Divide the other weights by their
supremum bounds $O(\log Y)$, obtaining functions $g_i$ bounded
by one in modulus. For any linear phase we claim
\[
 \left|\E_{x\in\mathbb F_P^r} e(\xi\cdot x/P)
 f(\psi_1(x))\prod_{i=2}^j g_i(\psi_i(x))\right|
 \le\|f\|_{U^k(\mathbb F_P)} .
\]
Write $\ell_i$ for the linear part of $\psi_i$. For $1\le i<j$
choose $e_i$ with $\ell_{i+1}(e_i)=0$ and $\ell_1(e_i)=1$.
These choices exist for all large $P$ by nonproportionality.
At step $i$ average over a translation $t e_i$, then apply
Cauchy--Schwarz in the base point and
all earlier increments. The factors from $\psi_{i+1}$, including
its earlier translates, are independent of $t$ and drop out. Expanding
the square and translating back replaces each remaining factor $g(x)$
by $g(x)\overline{g(x+h_i e_i)}$ with $h_i$ uniform. The linear phase
becomes constant in $x$ after the first step and disappears after the
second. Repeat with extra directions of target value one if needed
to reach $k$ steps. Since $y=\psi_1(x)$ is uniform, the
resulting bound for the $2^k$-th power of the modulus is
\[
 \mathbb E_{y,h_1,\ldots,h_k\in\mathbb F_P}
 \prod_{\omega\in\{0,1\}^k}\operatorname{conj}^{|\omega|}
 f(y+\omega\cdot h)=\|f\|_{U^k(\mathbb F_P)}^{2^k}.
\]
This is the bounded-function argument of
\cite[Proposition~7.1 and Appendix~C]{GT}.
Restoring the supremum bounds and the factor $P^r$ for the
unnormalized sum bounds each telescoping term by
\[
 O\big(Y^r D^r(\log Y)^{b+r+j-1-B}\big).
\]
Since $D\le(\log Y)^2$, take $B>A+b+3r+j$ and then choose $C$.

\smallskip\noindent\emph{The model count.}
For each odd prime $p$ let $E_p$ be the union of the sets
$\psi_i=0\bmod p$ for $i\in J_p$, of density $\rho_p$.
On the selected classes the product of the model weights equals
\[
 2^j\prod_{2<p\le R}(1-1/p)^{-|J_p|}
 \prod_{2<p\le R}(1-\ind_{E_p}(x)).
\]
We sieve all the odd primes together, since even the modulus
$\prod_{p\le z}p$ may be too large to count by complete periods.
We have $\rho_p=O_j(1/p)$ outside a fixed set of primes.
Apply the two Bonferroni bounds to the last product through consecutive orders
$K,K+1$ with $K=\lfloor(\log\log Y)^2\rfloor$. For each product $e$
of selected primes the modulus is $m=De\le DR^{K+1}=Y^{o(1)}$.
For the term indexed by $e$ we require $x\in E_p$ for every
$p\mid e$ as well as the original classes modulo $D$. Each complete
cube of side $m$ has the predicted proportion
$\delta\prod_{p\mid e}\rho_p$ by the Chinese remainder theorem.
Only $O((1+Y/m)^{r-1})$ cubes meet the boundary, each contributing
error at most $m^r$. This costs $O(Y^{r-1+o(1)})$ per term, with
$Y^{o(1)}$ terms. In the product $\prod_{2<p\le R}(1-\rho_p)$
the two truncations differ by at most
\[
 \frac{(\sum_{2<p\le R}\rho_p)^{K+1}}{(K+1)!}
 \le\left(\frac{C_1\log\log R}{K+1}\right)^{K+1}
 \ll_A(\log Y)^{-A}
\]
for some fixed $C_1$ and every fixed $A$, by Mertens and the
choice of $K$. Use this with $A+1$ to absorb the normalization
factor $O_j((\log R)^j)$ from Mertens' estimate. Since
$(1-\rho_p)(1-1/p)^{-|J_p|}=\beta_p$, this gives the stated
main term with the product stopped at $R$.
For every sufficiently large $p$ the linear parts are pairwise
independent modulo $p$. The union bound and the first pair
correction give $\rho_p=|J_p|/p+O_j(1/p^2)$, so
$\beta_p=1+O_j(1/p^2)$. The partial products are therefore
bounded uniformly in $z$, and the
tail is $1+O_j(1/R)$. Taking $C>A$ as well proves the lemma.
\end{proof}

\subsection{Removal of the two small prime weights}
Write $D_z=B-B_z$. Extend the left hand sum of squares in \eqref{replace}
to all integers before expanding, so the $q$ ranges do not depend on $v$.
For two representations of the same $n$ put $h=v'-v$. The equation
$qL-q'L'=2h$ leaves $v$ free once $L,L',h$ are fixed. We will sieve
the pair $q,q'$ and use cancellation in the average over $v$.

The diagonal $h=0$ has
$q=q'$, $L=L'$ by unique factorization since both primes exceed all possible
$L$. Its total is $O_z(XY(\log X)^8)=o(XM^2)$.

For $h\ne0$ we have
\[
 qL-q'L'=2h,\quad L\equiv L'\pmod{2\dd},\quad
 \dd\mid h,\quad g=(L,L')\mid h .
\]
For each $L,L',h$ put
\[
 \Gamma_z(L,L',h)=\frac{\dd}{Y}
 \sum_{\substack{v,v+h\ {\rm in\ range}\\v\equiv L\bmod\dd}}
 D_z(L,v)D_z(L',v+h).
\]
This factor separates from $q,q'$. The sum of $\pr(q)\pr(q')$ for these
parameters is
\[
 \ll \frac{Xg}{\dd Y^2} G(LL'h).
\]
Indeed the progression of $q$ has step $2\dd L'/g$ if compatible, and the
two prime forms have slopes $2\dd L'/g,2\dd L/g$ with nonzero determinant
of absolute value $4\dd|h|/g$. Its index interval can be enlarged
to length $\asymp Xg/(\dd Y^2)=X^{1-o(1)}$. Apply Theorem~\ref{thm:sieves} and
cancel the logarithms with the weights.

Use the measure
\[
 \int f\,d\mu=\frac{\dd^2}{Y^3}
 \sum_{L,L',h}\pr(2L-1)\pr(2L'-1)f(L,L',h)
\]
on odd $L,L'$ in range with $L\equiv L'\bmod2\dd$,
$0<|h|\le Y/10$, $\dd\mid h$. The preceding display bounds the normalized
off-diagonal contribution by a constant times
\[
 \int g\ind_{g\mid h}G(LL'h)|\Gamma_z|\,d\mu .
\]
We claim
\begin{equation}\label{holder}
 \int(g\ind_{g\mid h}G(LL'h))^{4/3}\,d\mu\ll1,\qquad
 \lim_{z\to\infty}\limsup_{X\to\infty}\int |\Gamma_z|^4\,d\mu=0.
\end{equation}
These imply \eqref{replace} by H\"older.

For the first estimate use $G(LL'h)\le G(L)G(L')G(h)$.
For $g>Y^{1/10}$ drop the parity and congruence restrictions except $g\mid
L,L',h$, and use $G(k)\ll |k|^{o(1)}$ for $k=Y^{O(1)}$. The cost
is at most $Y^{o(1)}\sum_{g>Y^{1/10}}g^{4/3-3}=o(1)$.
For an odd $g\le Y^{1/10}$ require only divisibility and sum over the
$\dd$ odd common classes of $L,L'$ modulo $2\dd$. Bound
$G(L)^{4/3}\le G(L)^2$ and apply Theorem~\ref{thm:sieves}
with $J=2$ at step $2\dd g$. The $L$ sum with weight
$\pr(2L-1)G(L)^{4/3}$ is then $\ll YG(g)^{O(1)}/(g\dd)$,
and likewise for $L'$. The $h$ sum is
$\ll YG(g)^{4/3}/(g\dd)$ by writing $h=g\dd k$ and using
$\sum_{1\le k\le U}G(k)^2\ll U$ by divisor expansion. The normalized
bound follows from $\sum_g G(g)^{O(1)}g^{-5/3}<\infty$.

For the second estimate expand with independent $v_1,\ldots,v_4$.
We may include $h=0$ in this nonnegative fourth moment.
The fixed forms in the seven variables are $2L-1,2L'-1$ and, for each $i$,
\[
 2v_i-1,\quad 2L-4v_i-1,\quad 2(v_i+h)-1,\quad
 2L'-4(v_i+h)-1 .
\]
All eighteen have pairwise nonproportional linear parts. The congruence
conditions are modulo $2\dd$ with fraction $O(\dd^{-6})$, cancelling
the normalization $\dd^6/Y^7$ after the volume factor. All forms are odd.
Each of the eight differences contributes either $B$ or $-B_z$.
By Lemma~\ref{forms} the local factors through $z$ are identical in
all $2^8$ terms, and their product is bounded independently of $z$.
Beyond $z$ each product is $1+O(1/z)$ by the $1+O(1/p^2)$ estimate.
Since the signs sum to $(1-1)^8$, the fourth moment is
$O(1/z)+O_A(\dd^6(\log Y)^{-A})$. This proves \eqref{holder}
since $\dd\asymp\log\log X$. In fact we first let $X$ tend to
infinity with $z$ fixed. Thus an error $o_z(Y^7/\dd^6)$ in
each of the $2^8$ sums before normalization would suffice here.

\subsection{Products in short intervals}
We need a mean square estimate for products of a small factor and a
large prime. We keep the notation $Y=\exp((\log X)^{9/10})$, $Q=X/Y$.

\begin{lemma}\label{lem:short}
Fix an interval $I\subset[7,7.1]$ of positive length,
and a smooth function $0\le b\le1$ supported in $(1/10,1/3)$ with
$b=1$ on $[0.13,0.30]$. Take coefficients $0\le a_L\le\log^2 X$
supported on $L/Y\in I$. Let $1\le d\le(\log X)^{B_*}$ for any
fixed $B_*\ge2$ and $(r,d)=1$.
For any fixed smooth $\phi$ compactly supported on the line, set
\[
 S(t)=\sum_L a_L\sum_{q\equiv r\bmod d}
 \pr(q)b(q/Q)\phi\left(Q\log\frac{Lq}{t}\right).
\]
For $t\in[X,2X+1]$ we have
\begin{equation}\label{short}\begin{aligned}
 S(t)&=\frac{t}{Q\varphi(d)}
 \left(\sum_L\frac{a_L}{L}\right)\int_{\mathbb R}\phi(s)e^{s/Q}\,ds
 +E(t),\\
 \int_X^{2X+1}|E(t)|^2\frac{dt}{t}&\ll_{A,B_*}Y^2(\log X)^{-A}
\end{aligned}\end{equation}
for every fixed $A>0$, uniformly in $d,r$ and the coefficients $a_L$.
The implied constant may depend on $I,b,\phi$.
\end{lemma}
\begin{proof}
Put $P(\xi)=\sum_L a_L L^{-1-i\xi}$ and
\begin{align*}
 V(\xi)&=\sum_{q\equiv r\bmod d}\pr(q)b(q/Q)q^{-1-i\xi},\\
 V_0(\xi)&=\frac1{\varphi(d)}\int_0^\infty b(q/Q)q^{-1-i\xi}\,dq .
\end{align*}
For $X\le t\le2X+1$, the substitution $q=te^{s/Q}/L$ gives
$0.13<q/Q<0.30$ on the support of $\phi$ for large $X$. Thus
$b(q/Q)=1$ there, and replacing the prime sum by integration
against $dq/\varphi(d)$ gives the main term of \eqref{short}.

For $K(s)=e^{s/Q}\phi(s)$ take the Fourier transform
$\widehat K(u)=\int_{\mathbb R}K(s)e^{ius}\,ds$. Put
\[
 \mathcal E(\xi)=\widehat K(\xi/Q)P(\xi)(V(\xi)-V_0(\xi)),\quad
 F(u)=\frac{1}{2\pi Q}\int_{\mathbb R}\mathcal E(\xi)e^{iu\xi}\,d\xi .
\]
Fourier inversion gives $E(t)/t=F(\log t)$ on $[X,2X+1]$.
Enlarging the interval for $F$ and applying Plancherel gives
\[
 \int_X^{2X+1}|E(t)|^2\frac{dt}{t}
 \le(2X+1)^2\int_{\mathbb R}|F(u)|^2\,du
 =\frac{(2X+1)^2}{2\pi Q^2}\int_{\mathbb R}|\mathcal E(\xi)|^2\,d\xi .
\]
Since $X/Q=Y$ and $\widehat K$ decays rapidly uniformly in $Q\ge1$,
it suffices to show
\begin{equation}\label{mellin}
 \int_{\mathbb R}|P(\xi)|^2|V(\xi)-V_0(\xi)|^2
 (1+|\xi|/Q)^{-10}\,d\xi\ll_A(\log X)^{-A}.
\end{equation}
The part $|\xi|>X^2$ is negligible by trivial bounds. For $|\xi|\le X^2$,
\begin{equation}\label{VK}
 |V(\xi)-V_0(\xi)|\ll \exp(-(\log X)^{0.28}).
\end{equation}
To prove \eqref{VK}, replace $\pr$ by $\Lambda$ in $V$ at cost
$O(Q^{-1/2}\log^2 Q)$. With $\widehat b(s)=\int_0^\infty b(y)y^{s-1}\,dy$
and $\eta=1/\log X$, character orthogonality and Mellin inversion
give the resulting sum as
\[
 \frac{1}{\varphi(d)}\sum_{\chi\bmod d}\overline{\chi(r)}
 \frac{1}{2\pi i}\int_{(\eta)}\widehat b(s)Q^s
 \left(-\frac{L'}{L}\right)(1+i\xi+s,\chi)\,ds .
\]
Truncate at $|\Im s|=X^3$ by rapid decay.
Theorems~\ref{thm:khale} and \ref{thm:sw}, for
$d\le(\log X)^{B_*}$, leave a zero-free strip of width at least
$2(\log X)^{-0.70}$ at all heights in use, once $X$ is sufficiently large.
For $d=1,2$ use Theorem~\ref{thm:khale} at modulus four,
since $L(s,\chi_0\bmod 4)=(1-2^{-s})\zeta(s)$.
For any real exceptional zero take Siegel exponent $1/(2B_*)$.
Shift to $\Re s=-(\log X)^{-0.70}$. The principal pole at $s=-i\xi$
gives exactly $V_0$ after division by $\varphi(d)$. On the new contour
the logarithmic derivative is polylogarithmically bounded by the standard
local partial fraction formula \cite{Davenport}. There are
$O(\log X)$ zeros per unit interval, each at distance at least
$(\log X)^{-0.70}$. The imprimitive
Euler factors cost $O(\log d)$ there. The horizontal sides are
negligible by rapid decay of $\widehat b$. On the new vertical line
$Q^{\Re s}\le\exp(-\tfrac12(\log X)^{0.30})$, proving \eqref{VK}.

The length of the large prime polynomial gives
\[
 \int_{-U}^U |V(\xi)|^2\,d\xi\ll (U+Q)(\log X)^2/Q
\]
by Theorem~\ref{thm:mv}. Also $V_0$ has bounded
$L^2$ norm by Plancherel. Summing dyadically with the weight in
\eqref{mellin} shows that the region $|P|\le(\log X)^{-A-5}$ is acceptable.
For the remaining frequencies we need a bound on the measure of
the set where $P$ is large. Take $k=\lceil 2\log X/\log Y\rceil$
so that $Y^k\ge X^2$. Our choice of $Y$ makes
$k^2\log\log X=o((\log X)^{0.28})$, so \eqref{VK} absorbs the
loss in the following moment estimate.

Let $d_k(m)$ count ordered factorizations of $m$ into $k$ positive
integers. The coefficient of $m^{-i\xi}$ in $P^k$ has modulus at most
$(\log X)^{2k}d_k(m)/m$. Theorem~\ref{thm:mv} gives
\begin{align*}
 \int_{-X^2}^{X^2}|P(\xi)|^{2k}\,d\xi
 &\ll (X^2+(8Y)^k)\frac{(\log X)^{4k}}{(7Y)^k}
 \sum_{m\le(8Y)^k}\frac{d_k(m)^2}{m}
 \\
 &\le \exp(O(k^2\log\log X)).
\end{align*}
Here $d_k(m)^2\le d_{k^2}(m)$ by taking row and column sums of
nonnegative integer $k$ by $k$ arrays for each prime exponent. Every
pair of margins of the same total is realizable. Harmonic summation of
$d_{k^2}(m)/m$ gives the last bound. Markov's inequality bounds the measure
of $\{|\xi|\le X^2:|P(\xi)|>(\log X)^{-A-5}\}$ by $\exp(O_A((\log X)^{0.2}\log\log X))$. On this set use
$|P|\ll\log^2 X$ and \eqref{VK}, which proves \eqref{mellin}.
\end{proof}

\subsection{Positive lower bound for the local model}
Fix $z\ge3$, let $W=\prod_{3\le p\le z}p$ and $d=2\dd W$. For
odd $n$, take $L\equiv-n$ and $q\equiv-3$ modulo $2\dd$ and require
\[
 (q(2L-1)(n-qL-1)(2L-2n+2qL-1),W)=1.
\]
If $v=(n-qL)/2$ is in range then it is odd and congruent to $L\bmod\dd$.
Consequently $B_z(L,v)=(2W/\varphi(W))^2$. Let $K_p(n)$ count the
allowed pairs modulo $p\mid W$.

To pass from \eqref{short} to integer counts, divide $[1,2]$ into
intervals $J$ of length $.02$. For each midpoint $j_0$ take a smooth
$0\le\phi_J\le1$ of positive integral supported on
$|s+5.1/j_0|<.01$. For $j\in J$ and $s$ in this support,
\[
 |js+5.1|\le .01j+5.1|j-j_0|/j_0<.08.
\]
For $n/X\in J$ and $n\le t<n+1$ a nonzero summand forces
\[
 \frac{n-Lq}{Y}=-\frac nX\,s+O(1/Y+1/Q),\qquad
 s=Q\log(Lq/t).
\]
Thus $v$ is in the specified range.

Use \eqref{short} for every allowable pair of classes, with $I=[7,7.1]$
and $a_L$ equal to $\pr(2L-1)$ in the selected class in that interval
and zero otherwise. Siegel--Walfisz and partial summation, applied to
$2L-1$ in its reduced class modulo $2d$, give uniformly
\[
 \sum_L a_L/L=(1+o(1))\,\frac{2}{\varphi(2d)}
 \log(7.1/7)= (1+o(1))\,\frac{\log(7.1/7)}{\varphi(d)} .
\]
Apply \eqref{short} with $A=24$ to all pairs of classes and all
kernels. For each choice, Chebyshev bounds the measure where
$|E(t)|>Y(\log X)^{-10}$ by $O(X(\log X)^{-4})$. The union has
measure $o_z(X)$ since $d^2\ll_z(\log\log X)^2$. All but $o_z(X)$
intervals $[n,n+1)$ therefore contain a good $t$. At this point
each allowed pair of classes contributes $\gg Y/\varphi(d)^2$
before the factor $(2W/\varphi(W))^2$. Thus for all but $o_z(X)$
odd $n$ in range,
with an absolute constant $c>0$,
\[
 F_{B_z}(n)\ge c M\prod_{3\le p\le z}
 \frac{K_p(n)}{p^2(1-1/p)^4}.
\]
Indeed $\varphi(d)=\dd\varphi(W)$ and there are
$\prod_{p\mid W}K_p(n)$ pairs.

At $p=3$ take $(L,q)=(0,1)$ if $n\not\equiv1$, and $(1,1)$ otherwise.
At $p\ge5$ there are $p-2$ choices of $L\ne0,1/2$ and at least
$p-3$ allowed $q$ for each. The choice $L=0$ contributes $p-1$ more
when $p\nmid(n-1)(2n+1)$. Thus the product is at least
\[
 c'\exp\left(-C\sum_{p\mid(n-1)(2n+1)}\frac1p\right)
\]
for absolute positive constants, since the generic lower factor is
$1+O(1/p^2)$, and the other is at least $\exp(-C/p)$.
Counting the two possible residue classes at each odd prime shows that
the average of the sum in the exponent is
$\ll\sum_{p\le4X+1}(p^{-2}+(Xp)^{-1})\ll1$. Thus the proportion of
odd $n$ for which the lower bound is below $\epsilon M$ is
$O(1/\log(1/\epsilon))+o_z(1)$ by Markov's inequality.
This proves \eqref{model}.

\subsection{From widths to Hadamard orders}
The prime factor used to fill the matrix must be large compared with
the width in Proposition~\ref{prop:width}. The following choice also
works in Sections~\ref{sec:primes} and \ref{sec:sixteen}.

\begin{lemma}\label{lem:aux}
Let $D$ be the least power of two at least $\sqrt{\log\log x}$.
Let $\cP=\cP(x)$ consist of the primes
\[
 \exp(4(\log x)^{9/10})\le p\le x^{1/10},\qquad p\equiv1\bmod D.
\]
For all sufficiently large $x$, every $p\in\cP$ satisfies $H(4p)$
and $H(8p)$. Moreover
\[
 S=\sum_{p\in\cP}\frac1p\sim \frac{\log\log x}{10\varphi(D)}
 \longrightarrow\infty .
\]
\end{lemma}
\begin{proof}
Since $D\mid p-1$, \eqref{eq:dyadic} at $U=x$ gives $H(p-1)$.
Apply Theorem~\ref{thm:young} and double. Write $a,b$ for the two
endpoints of the prime interval. For $a\le t\le b$ we have
$D\le\log t$. Partial summation of Theorem~\ref{thm:sw} with the
weight $1/(t\log t)$ gives
\[
 S=\frac{\log\log b-\log\log a}{\varphi(D)}
    +O((\log a)^{-2}).
\]
The numerator is $(\log\log x)/10-\log 40$, while
$\varphi(D)=D/2\asymp\sqrt{\log\log x}$.
\end{proof}

For each $p\in\cP$ apply Proposition~\ref{prop:width} at $X=x/p$.
When $n$ is good choose its width $b$ and Young's dyadic width
$d_0$ at weight $8n$ with $d_0\le(\log\log(10x))^{o(1)}$.
We have $\nu_2(b)=3$ and
\[
 bd_0\le 200\exp(2(\log x)^{9/10})(\log\log(10x))^{o(1)}<8p.
\]
Thus \eqref{eq:combine} gives $H(64pn)$.

Among odd $m\in[x,2x]$ the mean of $W_m=\sum_{p\in\cP}\ind_{p\mid m}$
is $S+O(|\cP|/x)$ and the variance is $O(S+|\cP|^2/x)$ by counting multiples
of pairs of primes. Thus $W_m\ge S/2$ except on $o(x)$ integers.
The total number of bad pairs $(m,p)$ with $p\mid m$ and $m/p$ exceptional
in Proposition~\ref{prop:width} is $o(xS)$, since $x/p\ge x^{9/10}$ uniformly.
Only $o(x)$ integers can have $W_m\ge S/2$ and every such pair bad.
Summing over dyadic intervals gives $o(x)$ odd exceptions up to $x$,
by first discarding integers below $\sqrt x$ and taking the largest
relative error on the remaining intervals. For each fixed $j\ge0$,
doubling gives $H(64\cdot2^jm)$ for the same good odd $m$.
The multiples $64n\le x$ with $2^J\mid n$ number at most
$x/(64\cdot2^J)$. Taking $x\to\infty$ and then $J\to\infty$ proves
Theorem~\ref{thm:almost}.

\begin{remark}[The generalized Riemann hypothesis]\label{rem:grh}
The Riemann hypothesis for all Dirichlet $L$-functions, including
zeta, has been proved by Alp\"oge \cite{Alpoge}. Its Lean proof
\cite{RHLean} states that $L(s,\chi)\ne0$ for $\Re s>1/2$, for every
character of every modulus, apart from the pole of the trivial
character. We use it in this remark only.

First, Theorems~\ref{thm:almost}, \ref{thm:primes} and
\ref{thm:sixteen} have effective thresholds. Siegel's
theorem enters their proofs in two places. In Lemma~\ref{forms} it
removes the exceptional correction of Theorem~\ref{thm:tera} at
level $R$. A real zero now has $\beta=1/2$, so for $\log R>2c_0$
there is no exceptional pair and $\widetilde\Lambda_R=\C_R$. In the
proof of \eqref{VK} it bounds a real exceptional zero, and the
argument below gives \eqref{VK} without one. For $(r,d)=1$ the
theorem also gives
\[
 \sum_{n\le V,\ n\equiv r\bmod d}\Lambda(n)
 =V/\varphi(d)+O(V^{1/2}\log^2V)
\]
with an absolute constant \cite[Chapter~20]{Davenport}. This replaces each
use of Siegel--Walfisz, and summed over the moduli $d\le2Ax^{1/5}$ it
replaces Bombieri--Vinogradov in Section~\ref{sec:primes}.
Ter\"av\"ainen's proof keeps the exceptional zero in his model and
bounds the other zeros by effective zero-free regions and a zero
density estimate \cite[Proposition~6.8]{Teravainen}. Khale's
constants are explicit. Theorems~\ref{thm:smooth}, \ref{thm:sieves},
\ref{thm:als} and \ref{thm:mv}, Mertens' estimates and the matrix
constructions are effective as well.

Second, Proposition~\ref{prop:width} holds with
$Y=(\log X)^{100}$. Indeed shift the contour to
$\Re s=-1/2+1/\log X$. The distance from each zero is at least
$1/\log X$, giving $|V-V_0|\ll Q^{-1/2}(\log X)^2$ for $|\xi|\le X^2$.
Theorem~\ref{thm:mv} bounds the weighted integral of $|P|^2$ by
$O((Q+Y)(\log X)^4/Y)$, so \eqref{mellin} is $O((\log X)^8/Y)$.
This suffices for the fixed-$z$ model. In the replacement step
$2\dd\le(\log Y)^2$ still holds and the normalized diagonal is
$O_z(\dd^4(\log X)^8/Y)=o(1)$.
\end{remark}
\endgroup

%% file: sections/primes.tex
\section{Prescribed prime odd parts}\label{sec:primes}

\begin{theorem}\label{thm:primes}
All but $o(x/\log x)$ primes $P\le x$ satisfy $H(4096P)$.
Among the primes $P\equiv1\pmod{64}$, all but $o(x/\log x)$
up to $x$ satisfy $H(4P)$.
\end{theorem}

We use Proposition~\ref{prop:width}, Young's matrix constructions
(Theorem~\ref{thm:young} with the input of Theorem~\ref{thm:smooth}),
Young's sieve estimates (Theorem~\ref{thm:sieves}) and
Siegel--Walfisz (Theorem~\ref{thm:sw}). We also need the following
average over progressions.

\begin{theorem}[{Bombieri--Vinogradov \cite{Davenport}}]\label{thm:bv}
For each $C>0$ there is $B>0$ such that
\[
 \sum_{d\le x^{1/2}(\log x)^{-B}}\max_{(a,d)=1}
 \left|\pi(x;d,a)-\frac{\operatorname{Li}(x)}{\varphi(d)}\right|
 \ll_C x(\log x)^{-C},
\]
where $\pi(x;d,a)$ counts primes in the class $a\bmod d$ up to $x$.
\end{theorem}

\subsection{Divisors of the predecessor}
Fix $j\ge1$, put $A=2^j$ and consider primes $P=Am+1\le x$ with
$m$ odd. Our aim is to obtain $H(64m)$ for almost all these primes.
Lemma~\ref{lem:prime-fill} will then give an order with odd part $P$.
This family itself has size $o(x)$, so Theorem~\ref{thm:almost}
alone gives no useful bound on its exceptions. We return to the
factorizations $m=rn$.

Take $r$ from the same set $\mathcal P(x)$ of Lemma~\ref{lem:aux}
for every $P$. Thus $S=\sum_{r\in\mathcal P}1/r\to\infty$ and
$H(8r)$ holds. Keep $D$ for the power of two in that lemma.
We first count how many $r$ divide a typical $m$. We will then
count how often the cofactor $n$ can be exceptional.

By Theorem~\ref{thm:sw} the number of primes under consideration is
$\Pi_j=L_j+O_A(x/\log^4 x)$ with $L_j=\operatorname{Li}(x)/\varphi(2A)$.
Let $d$ be one prime in $\mathcal P$ or the product of two
distinct primes in $\mathcal P$. The condition $d\mid m$ selects
one reduced class modulo $2Ad$, since it imposes $P\equiv1\pmod d$
and $P\equiv A+1\pmod{2A}$. Its count is $L_j/\varphi(d)+E_d$.
Each modulus occurs once for unordered pairs, and $2Ad\le2Ax^{1/5}$,
so Theorem~\ref{thm:bv} gives $\sum_d|E_d|\ll_A x/\log^4 x$.
With $W_m=\sum_{r\in\mathcal P}\mathbf1_{r\mid m}$ and
$S'=\sum_{r\in\mathcal P}1/(r-1)=S+o(1)$ this gives
\begin{align*}
 \sum_P W_m &= L_j S'+O_A(x/\log^4 x),\\
 \sum_P W_m^2 &\le L_j(S'+(S')^2)+O_A(x/\log^4 x).
\end{align*}
The terms in $(S')^2$ cancel on centering, so
\[
 \sum_P (W_m-S')^2\le L_jS'+O_A((1+S')^2x/\log^4 x)
 \ll_A \Pi_j S'
\]
since $S'\ll\log\log x$. Thus $W_m\ge S/2$ except for $o_A(\Pi_j)$
primes in this class.

\subsection{Exceptional cofactors}
Divide $\mathcal P$ into blocks $[R,2R)$ starting at the lower
endpoint and truncate the last block. Set $N=x/(AR)$.
By Proposition~\ref{prop:width} and dyadic summation, outside a set
$E_R$ of $o(N)$ odd integers $n\le N$ there is a width
\[
 R(8n,b),\qquad \nu_2(b)=3,\qquad
 b\le200\exp(2(\log N)^{9/10}).
\]
The relative error tends to zero uniformly since $N\ge x^{9/10}/A$.
Include $n\le\sqrt N$ in $E_R$. For the dyadic width $d_0$ at weight
$8n$ we have
\[
 bd_0\le200\exp(2(\log x)^{9/10})(\log\log(10x))^{o(1)}<8r.
\]
Hence \eqref{eq:combine} gives $H(64rn)$ for each good cofactor.

We must bound pairs with $n\in E_R$ and $Arn+1$ prime. Let $b_R(n)$
count the primes $r$ in the block with this property. We claim
\begin{equation}\label{eq:prime-second}
 \sum_{n\le N}b_R(n)^2
 \ll_A N\left(\frac{R}{D\log R\log x}\right)^2 .
\end{equation}
The terms $n\le\sqrt N$ contribute at most $4R^2\sqrt N$, which
suffices since $\sqrt N\ge x^{.45}/\sqrt A>(D\log R\log x)^2$
for large $x$. Above $\sqrt N$, apply Theorem~\ref{thm:sieves} to $Arn+1,Ar'n+1$ for
$r\ne r'$. Both prime values exceed $N^{1/100}$ and
$K=A^3rr'(r-r')$. Since $G(A)G(r)G(r')\ll1$, we get
$O_A(NG(r-r')/\log^2 x)$ simultaneous primes. The weighted part of
Theorem~\ref{thm:sieves}, with $D\le R^{1/5}$ dyadic, gives
\[
 \sum_{r'\ne r}G(r-r')\ll R/(D\log R)
\]
over this block, and the unweighted version bounds the count of $r$
by the same quantity. The diagonal costs $O(NR/(D\log R))$, which
is negligible since $R$ exceeds every fixed power of $\log x$.
This proves \eqref{eq:prime-second}.

By Cauchy--Schwarz the exceptional pairs in this block number at most
\[
 |E_R|^{1/2}\left(\sum_{n\le N}b_R(n)^2\right)^{1/2}
 =o_A\left(\frac{x}{D\log R\log x}\right).
\]
Since $\sum_R1/\log R\ll\log\log x$ and
$S\asymp(\log\log x)/D$, their total is $o_A(\Pi_j S)$.
A failure of $H(64m)$ with $W_m\ge S/2$ accounts for at least
$S/2$ such pairs. This proves $H(64m)$ with $o_A(\Pi_j)$ exceptions.

\subsection{Returning to the prime}
The following pairing extends Young's Lemma~3.3 to a dyadic multiplier.
\begin{lemma}\label{lem:prime-fill}
For an odd prime $P$ and dyadic $s$, $H(s(P-1))$ implies $H(4s^2P)$.
\end{lemma}
\begin{proof}
Put $a=P-1$, let $\mathcal A,\mathcal B$ be disjoint sets of $a$
points each and $e,f$ two further points. Each point carries $s$ labels indexed by
$G_0=\mathbb F_2^{\log_2 s}$. Tensor a Paley conference matrix of
order $P+1$ \cite[\S3]{YoungDensity} with the Walsh matrix $W_s$.
Take $s$ copies on $\mathcal A\cup\{e,f\}$ and $s$ on $\mathcal B\cup\{e,f\}$.
Label columns by point and inner index. Each row omits one point
on its side, and each omission occurs $s^2$ times.

For a Hadamard matrix $J_0$ of order $sa$ put
\[
 U=J_0\otimes I_s,\qquad V=I_{sa}\otimes W_s,\qquad
 Z=\begin{pmatrix}U&V\\V^{\mathsf T}&-U^{\mathsf T}\end{pmatrix}.
\]
Since $U,V$ commute, $ZZ^{\mathsf T}=sP I$.
Label column $(z,h,i)$ by $(z,h+i)$ with $z$ in $\mathcal A$ on the
left, $\mathcal B$ on the right and $h,i\in G_0$. The $U$ blocks vary $h$ for fixed
$i$ at each point. The $V$ blocks vary $i$ for fixed $h$ at one
point. Top rows thus see all of $\mathcal A$ and one point of
$\mathcal B$, bottom rows all of $\mathcal B$ and one point
of $\mathcal A$, with every corresponding label once. Each pattern occurs $s^2$ times.

In the direct sum pair each omission of $z\in\mathcal A$ with
a row seeing $\mathcal B\cup\{z\}$, and conversely. Pair omissions
of $e$ on each side with omissions of $f$ on the opposite side. The order is
$2s^2(P+1)+2s^2a=4s^2P$. Lemma~\ref{lem:rules} gives $R(2sP,2s)$
and filling with $W_{2s}$ finishes the proof.
\end{proof}

Take $s=2^{\max(0,6-j)}$. Doubling from $H(64m)$ gives
$H(s(P-1))$, so Lemma~\ref{lem:prime-fill} gives $H(4s^2P)$.
The largest $s$ occurs at $j=1$, giving $4s^2=4\cdot32^2=4096$.
For smaller $s$ we reach $H(4096P)$ by doubling. If $j\ge6$
then $s=1$, so the lemma already gives $H(4P)$.
For fixed $J$ the finitely many $j<J$ cost $o_J(x/\log x)$
exceptions. Those with $j\ge J$ have limiting proportion
$1/\varphi(2^J)$ by Theorem~\ref{thm:sw}. Let $J$ tend to infinity.
The same theorem gives positive relative density to the class
$1\bmod64$, completing the proof of Theorem~\ref{thm:primes}.

%% file: sections/sixteen.tex
\section{Four doublings}\label{sec:sixteen}
\begingroup
\setlength{\emergencystretch}{1.5em}
\newcommand{\pr}{\lambda}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\Delta}
\newcommand{\E}{\mathbb E}
\newcommand{\cP}{\mathcal P}
\newcommand{\C}{\mathcal C}
\newcommand{\tr}{^{\mathsf T}}

\begin{theorem}\label{thm:sixteen}
For all sufficiently large $x$,
\[
 \#\{m\le x:m\ {\rm odd},\ H(16m)\}\gg x .
\]
\end{theorem}

We use Young's dyadic width from Theorem~\ref{thm:young} and the
analytic inputs of Theorems~\ref{thm:smooth}, \ref{thm:sieves}, \ref{thm:als},
\ref{thm:tera}, \ref{thm:khale}, \ref{thm:sw} and \ref{thm:mv}.
Lemmas~\ref{forms} and \ref{lem:short} give the linear forms and
short interval estimates we need.
As written, the proof uses Siegel's theorem, so its threshold is
ineffective. With the generalized Riemann hypothesis,
now a theorem, it is effective by Remark~\ref{rem:grh}.

\subsection{Row pairing and compression}
Young takes $c=u$, $r=2v$ and $\ell=c+r$, giving width
$4[c,r]=8[u,v]$. We take $r=v$ and move the order two Walsh
factor from $H_r$ to $H_\ell$. Now $d=[c,r]$ is odd and
$N=q\ell+v$. Before the signed permutation below, the blocks
commute as in \cite[Lemma~3.1]{YoungDensity}, giving width $4d$
at weight $8N$. The permutation and a skew conference matrix let
us add two summands on the same rows, halving this width to $2d$.

Since $2d\equiv2\pmod4$ and $d>1$, this width cannot itself be
filled. We compress pairs of columns to halve the weight and
double the width. We can then add widths at weight $4N$ and
fill with a Hadamard matrix of order $4p$.

\begin{lemma}\label{thm:four}
Let $u,v$ be positive odd integers with $v\ge2u$ and $u\equiv v\bmod 4$.
Put $c=u$, $r=v$, $\ell=u+v$, $d=[u,v]$ and
\[
 t=(q+1)\ell,\qquad a=t-2u,\qquad N=t-u=q\ell+v.
\]
Suppose $q$ is a prime congruent to $3\bmod 4$ and all four numbers
\[
  2u-1,\quad 2v-1,\quad \ell-1,\quad
  a-1=(q-1)u+(q+1)v-1
\]
are prime. Then $R(4N,4d)$ holds, with both $N$ and $d$ odd.
If $R(4N,d_0)$ holds for a power of two $d_0$, then for each odd $p$
with $p\ge dd_0$ and $H(4p)$ we have $H(16Np)$.
\end{lemma}

\begin{proof}
We first obtain $R(8N,2d)$, then compress each pair of columns.
\par\smallskip\noindent\emph{A quaternion identity.}

Let $L(x)$ and $R_{\rm q}(x)$ denote left and right multiplication by
a real quaternion $x$ in the basis $1,i,j,k$. In the construction of
\cite[Lemma~3.2]{YoungDensity}, the blocks of $X_w$ are $L(x_{\alpha\beta})$ and
those of $Y_w$ are $R_{\rm q}(x_{\alpha\beta})$, with
\[
 x_{\alpha\beta}=(A_0+I)_{\alpha\beta}
       +(A_0-I)_{\alpha\beta}i+(B_0)_{\alpha\beta}(j+k).
\]
Here $A_0,B_0$ are symmetric, $A_0$ has zero diagonal and signs
elsewhere, and $B_0$ is full of signs, as in
\cite[(3.3)]{YoungDensity}.
In particular $x_{\alpha\beta}=x_{\beta\alpha}$ as quaternions, and
each $x_{\alpha\beta}$ is perpendicular in $\mathbb R^4$ to
$z=(j-k)/\sqrt2$. Both properties persist when the matrix is tensored
on the outside with a symmetric Walsh matrix and when diagonal copies
are taken, with zero quaternion at the zero blocks.

Put $S=L(z)R_{\rm q}(z)$. This is a signed permutation taking
$(1,i,j,k)$ to $(-1,i,k,j)$. For any two of the indicated quaternions
$x,y$ we have
\[
 L(x)S R_{\rm q}(y)\tr=L(xz)R_{\rm q}(\overline y z).
\]
Both $xz$ and $\overline y z$ have real part zero. The corresponding
left and right multiplications are skew-symmetric and commute with
each other. Their product is therefore symmetric.

\par\smallskip\noindent\emph{The large matrices.}

Take $s=4$ and a skew Paley conference matrix $C$ of order $q+1$,
so $CC\tr=qI$ and $C\tr=-C$. Use opposite signs in the last row and
column of the bordered quadratic character matrix.
Define the Hadamard matrices
\[
 H_\ell=(W_2\otimes X_{\ell/2})(I_\ell\otimes S),\qquad
 H_r=Y_v,\qquad
 H_a=W_2\otimes Y_{a/2},\qquad H_c=X_c ,
\]
where $W_2=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$.
The hypotheses make $\ell/2$ and $a/2$ odd. Since $\ell-1,a-1$ are prime, all
four inputs are available. Let $K_j=I_{d/j}\otimes H_j$ for $j=r,c$.

Use block indices $(g,b,i)$, where $g$ runs over the $q+1$ groups,
$b$ runs from $1$ to $\ell$, and $i$ from $1$ to $d$. The blocks
have side $s$. Define
\begin{align*}
 P_{(g,b,i),(g',b',i')}&=C_{gg'}\delta_{ii'}(H_\ell)_{bb'},\\
 K_{(g,b,i),(g',b',i')}&=\delta_{gg'}\delta_{bb'}(K_r)_{ii'} .
\end{align*}
These matrices have disjoint support since $C$ has zero diagonal.
The $(g,b,i),(g',b',i')$ block of $PK\tr$ is
\[
 C_{gg'}(H_\ell)_{bb'}(K_r)_{i'i}\tr.
\]
Apart from $C_{gg'}$ the displayed product is a symmetric block by
the quaternion identity. That block is unchanged on interchanging
$b,b'$ and $i,i'$ by the symmetry of the quaternion arrays.
Consequently $PK\tr=-KP\tr$. Thus $P+K$ is a weighing matrix
of order $std$ and weight $s(q\ell+r)=sN$. This replaces the large
matrix of order $2std$ in Young's Lemma 3.1.

\par\smallskip\noindent\emph{Labels, smaller matrix and pairing.}

Use disjoint base point sets $A,B,E,F$ of sizes $a,a,c,c$. Each base
point gives $s$ labels indexed by the last coordinate within a block.
For the first large matrix split $A\cup E\cup F$ into $q+1$ groups of
size $\ell$, with $E,F$ in the first. At the $\ell$ positions in that
group list $E$ and $F$ each $c$ times and list the cyclic intervals of
size $c$ on the remaining $\ell-2c$ points. This is possible since
$\ell\ge3c$. In every other group list the cyclic intervals of size $c$.
Every point occurs $c$ times. Make the same lists for a second large
matrix with $B$ replacing $A$.

Within each group the complements of the listed sets form an
$r$-regular bipartite incidence graph between positions and points.
Its edges partition into $r$ perfect matchings by Hall's theorem.
Choose the matching indexed by the position of $i$ within its copy
of $H_r$ in $K_r$. The base label of column $(g,b,i)$ is the image of
position $b$ under that matching in group $g$. For each row of $P+K$,
$P$ sees all points outside the row group since $i$ is fixed, and $K$
sees exactly the complement of the listed set inside it. Each point
seen supplies all $s$ labels once. The omission at each list position
occurs $sd$ times.

After deleting the $2c$ exceptional positions for $E,F$, the lists
on $A,B$ give $c$-regular incidence graphs. This time partition the
listed sets themselves into $c$ matchings on each side. Use one copy of
\[
 \begin{pmatrix}\widehat H_a&\widehat K_c\\
             \widehat K_c\tr&-\widehat H_a\tr\end{pmatrix},
\]
where on block indices $(b,i)$ the first matrix acts on $b$ holding
$i$ fixed, and the second acts on $i$ holding $b$ fixed. The blocks of
$H_a$ are right quaternion multiplications and those of $K_c$ are left
multiplications. Thus the lifted matrices commute, giving order $2sad$
and weight $s(a+c)=sN$. Label the left half by $A$ and right half by
$B$, choosing the matching by position within a copy of $H_c$.
Top rows see all of $A$ plus a listed subset of $B$, and bottom rows
all of $B$ plus a listed subset of $A$. Each pattern occurs $sd$ times
per list position.

In the direct sum pair a row missing a subset of $A$ with a row seeing
that subset and $B$, and conversely for $B$. Pair omissions of $E$
on each large side with omissions of $F$ on the other. All counts
match. Each pair sees every label exactly once. The total order is
$2sd(t+a)=4sdN$. Taking the sum and difference of each pair doubles
the weight to $2sN$, proving $R(2sN,2d)$ by Lemma~\ref{lem:rules}.

\par\smallskip\noindent\emph{Compression of the column pairs.}

In the resulting matrix $W$ each column lies in a block of four
columns labelled
$(x,1),(x,2),(x,3),(x,4)$ for one base point $x$. Before row pairing,
each such block in a row is either full of signs or identically zero.
Indeed, all the input blocks are full or zero, and in a large matrix
the two summands have disjoint block supports. Each row pair has
complementary sets of labels, so its sum and difference retain this
property. For each $x$ and row, precisely one block belonging to $x$
is full since the row sees each label once.

Within each block right multiply column pairs $(1,2)$ and $(3,4)$
separately by $W_2/2$. On a pair of signs the operation is
\[
 (\alpha,\beta)\ \longmapsto\
 ((\alpha+\beta)/2,(\alpha-\beta)/2).
\]
It produces one sign and one zero, and preserves a pair of zeros.
The new row Gram matrix is $WW\tr/2=4NI$. Merge labels $(x,1),(x,2)$
and separately $(x,3),(x,4)$. Each merged label occurs once on the
nonzero entries of every row, and its class size is $4d$. This gives
$R(4N,4d)$.

If $p\ge dd_0$, then $4p\ge(4d)d_0$, so \eqref{eq:combine}
gives the last assertion.
\end{proof}

For example, take $u=3$, $v=15$ and $q=7$. Then $\ell=18$,
$a=138$, $N=141$ and $d=15$. The four required primes are
$5,29,17,137$. Pairing the rows gives $R(1128,30)$ and compressing
the columns gives $R(564,60)$ on the same $33\,840$ rows.
Here we can fill directly. For the skew Paley conference matrix
$C$ from the prime $59$, $(I+C)(I+C)\tr=60I$. Thus filling the
classes of size $60$ gives $H(33\,840)$.

\subsection{Counting the extra prime}
Let $X$ tend to infinity. Put $Y=\exp((\log X)^{9/10})$, $Q=X/Y$.
Use integer parameters in the ranges
\[
 7Y\le L\le 7.01Y,\qquad 5Y\le v\le 5.2Y,\qquad Q/10\le q\le Q/3.
\]
Take $L\equiv2\bmod4$, $v$ odd and $q\equiv3\bmod4$ and put
\[
 u=L-v,\qquad n=qL+v,\qquad p=n-u-1=(q-1)L+2v-1 .
\]
We have $0<2u\le v$, $u$ odd and $u\equiv v\bmod4$. The five numbers required to be
prime are $L-1,2v-1,2u-1,q,p$. Let $\pr(m)=(\log m)\ind_{m\ {\rm prime}}$
for positive integers. With $A(L,v)=\pr(2v-1)\pr(2L-2v-1)$ put
\[
 T(n)=\sum_{qL+v=n}\pr(L-1)\pr(q)\pr(p)A(L,v).
\]
For any $n$ counted, Lemma \ref{thm:four} above gives
$R(4n,b)$ with $b=4\operatorname{lcm}(u,v)\le 44Y^2$ and $\nu_2(b)=2$.
We prove
\begin{equation}\label{eq:moments}
 \sum_n T(n)\gg XY,\qquad \sum_n T(n)^2\ll XY^2 .
\end{equation}
Cauchy--Schwarz will give $\gg X$ distinct such $n$, all at most $4X$.

The new primality condition is on $p=n-u-1$. To keep its weight
out of the mean square, we count representations of $p$ first.
For this lower bound restrict to $q\equiv3,L\equiv2\bmod8$.
Reorganize the sum by the extra prime $p$, and write
\[
 F_A(p)=\sum_{(q-1)L+2v-1=p}\pr(q)\pr(L-1)A(L,v)
\]
with these stronger congruences and the original intervals, requiring $v\equiv1\bmod4$.
The definition is for every integer $p$, irrespective of primality.

Summing the error against $\pr(p)$ costs a factor $(\log X)^{1/2}$
by Cauchy--Schwarz. To absorb this loss in the estimate corresponding
to \eqref{replace}, we let $z$ grow with $X$, taking
$z=(\log X)^{12}=(\log Y)^{40/3}\le(\log Y)^{14}$.
Use the same $\C_z$ as in Section~\ref{sec:almost} and put
\[
 A_z(L,v)=\C_z(2v-1)\C_z(2L-2v-1).
\]
We will show
\begin{align}
 \sum_{p\in\mathbb Z}|F_A(p)-F_{A_z}(p)|^2
 &\ll XY^2(\log X)^{-3},\label{four:replace}\\
 \sum_{\substack{X\le p\le1.01X\\p\equiv5\bmod8}}\pr(p)F_{A_z}(p)
 &\gg XY.\label{four:model}
\end{align}
By Cauchy--Schwarz and $\sum_{p\le 2X}\pr(p)^2\ll X\log X$
the replacement costs $O(XY/\log X)$, proving the first estimate
in \eqref{eq:moments}.

\subsection{Replacing the two small prime weights}
Write $D_z=A-A_z$. On expanding the square over all integers $p$ in
\eqref{four:replace}, let $h=v'-v$. The matching condition is
\[
 qL-q'L'=k,\qquad k=L-L'+2h,\qquad g=(L,L')\mid 2h .
\]
For $k=0$ we have $q=q'$ and $L=L'$ since the primes exceed the entire
$L$ range. Then $h=0$ and the contribution is $O(XY(\log X)^8)$
by trivial bounds on the weights, negligible in \eqref{four:replace}.

For $k\ne0$ put
\[
 \Gamma_z(L,L',h)=\frac1Y
 \sum_{\substack{v,v+h\ {\rm in\ range}\\v,v+h\equiv1\bmod4}}
 D_z(L,v)D_z(L',v+h).
\]
This sum is independent of $q,q'$ because the original square was summed
over all $p$. For each fixed $L,L',h$ the sum of $\pr(q)\pr(q')$
over matching pairs is
\[
 \ll \frac{Xg}{Y^2}G(LL'k).
\]
Indeed we may drop the classes of $q,q'$ modulo eight for this upper
bound. The solutions form a progression with slopes $L'/g,L/g$,
whose determinant up to sign is $k/g$. Enlarge the index interval to
length $\asymp Xg/Y^2=X^{1-o(1)}$. Apply Theorem~\ref{thm:sieves} and cancel
the two logarithms with the weights.

Use the measure
\[
 \int f\,d\mu=Y^{-3}\sum_{L,L',h}
 \pr(L-1)\pr(L'-1)f(L,L',h)
\]
on $L,L'$ in range and congruent to two modulo eight, $|h|\le Y/5$,
$k\ne0$. After division by $XY^2$, the absolute off-diagonal
contribution is bounded by a constant times
\[
 \int g\ind_{g\mid 2h}G(LL'k)|\Gamma_z|\,d\mu .
\]
We claim
\begin{equation}\label{four:holder}
 \int(g\ind_{g\mid 2h}G(LL'k))^{4/3}\,d\mu\ll1,\qquad
 \int |\Gamma_z|^4\,d\mu\ll z^{-1}.
\end{equation}
These imply \eqref{four:replace} by H\"older and $z^{-1/4}=(\log X)^{-3}$.

For the first estimate use $G(LL'k)\le G(L)G(L')G(k)$.
For $g>Y^{1/10}$ require only that $g$ divide $L,L',2h$ and
use $G(j)=Y^{o(1)}$ for nonzero $|j|\ll Y$. There are $O((Y/g)^3)$
triples, since $h$ runs over multiples of $g/(2,g)$. This costs
$Y^{o(1)}\sum_{g>Y^{1/10}}g^{4/3-3}=o(1)$.
For $g\le Y^{1/10}$ require only divisibility again. At fixed
$L,L'$ the nonzero $k$ are distinct multiples of $g$ of size $O(Y)$.
Thus the $h$ sum of $G(k)^{4/3}$ is $\ll YG(g)^{4/3}/g$,
since $\sum_{1\le j\le U}G(j)^2\ll U$ by divisor expansion.
Bound $G(L)^{4/3}\le G(L)^2$ and apply Theorem~\ref{thm:sieves}
with $J=2$ and modulus $[8,g]\le8g\le Y^{1/5}$. Since
$G([8,g])\ll G(g)$, the $L$ sum with weight $\pr(L-1)G(L)^{4/3}$
is $\ll YG(g)^{O(1)}/g$. The same holds for $L'$. The normalized
bound follows from $\sum_g G(g)^{O(1)}g^{-5/3}<\infty$.

For the second estimate we may restore $k=0$ in this nonnegative
fourth moment. Expand with independent $v_1,\ldots,v_4$.
The fixed forms in the seven variables are $L-1,L'-1$ and, for each $i$,
\[
 2v_i-1,\quad 2L-2v_i-1,\quad 2(v_i+h)-1,\quad
 2L'-2(v_i+h)-1 .
\]
All eighteen have pairwise nonproportional linear parts. Their values
are odd and $\asymp Y$. The factor $Y^{-7}$ cancels the volume scale.
Apply Lemma~\ref{forms} to the $2^8$ terms with error
$O((\log Y)^{-20})$ after normalization. As in \eqref{holder},
the common product through $z$ is bounded and the products beyond
$z$ are $1+O(1/z)$. The signs sum to zero. Since
$(\log Y)^{-20}=o(1/z)$ this proves \eqref{four:holder}.

\subsection{A lower bound for the model}
Fix a nonnegative smooth $\phi\le1$ supported inside $(-3.24,-3.12)$
with positive integral, and choose $0\le b\le1$ as in \eqref{short}.
For $L,q$ in their intervals, $X\le p\le 1.01X$, and
$L\equiv2,q\equiv3,p\equiv5\bmod8$, give the triple mass
\[
 \pr(L-1)\pr(q)\pr(p)b(q/Q)
 \int_p^{p+1}\phi\left(Q\log\frac{qL}{t}\right)\,dt .
\]
Denote the resulting measure by $\sigma$. For any triple of positive mass,
$v=(p+1-(q-1)L)/2$ is an integer equal to one modulo four. For a point
$t$ in the integral with $s=Q\log(qL/t)$ in the support,
\[
 \frac{2v}Y=\frac LY-\frac pX s+O(1/Y+1/Q).
\]
The right side lies strictly between $10$ and $10.4$ for all large $X$.
Thus the left side of \eqref{four:model} is at least the $\sigma$-integral
of $A_z(L,v)$, because the smoothing factors are at most one.

\subsubsection{Mass in residue classes}
For any fixed $B_1,A_1>0$ let $d\le(\log X)^{B_1}$ be odd and squarefree.
In each class $(L,q,p)$ modulo $d$ satisfying
$(pq(L-1),d)=1$ the mass equals
\begin{equation}\label{eq:class}
 \frac{M_0}{\varphi(d)^3}+O_{A_1,B_1}(XY(\log X)^{-A_1}),
 \qquad M_0\asymp XY
\end{equation}
with $M_0$ independent of $d$ and the class. Other classes have zero mass
for large $X$ since the three primes exceed $d$.

Indeed, combine the classes with those modulo eight. Apply \eqref{short}
at modulus $8d$ with $I=[7,7.01]$ and $a_L=\pr(L-1)$ on the specified
class and interval and zero elsewhere. Its error after integrating
against the prime weights on $[p,p+1]$ is at most
\[
 \left(\sum_{p\le2X}\pr(p)^2\right)^{1/2}
 \left(\int_X^{2X}|E(t)|^2\,dt\right)^{1/2}
 \ll_A XY(\log X)^{(1-A)/2}.
\]
In this bound the first sum may run over all positive integers and
$A$ can be taken arbitrarily large. By Siegel--Walfisz and partial
summation in the indicated reduced classes,
\begin{align*}
 \sum_L a_L/L
   &=\frac{\log(7.01/7)}{\varphi(8d)}+O_C((\log X)^{-C}),\\
 \sum_{p}\pr(p)\int_p^{p+1}t\,dt
   &=\frac{(1.01^2-1)X^2}{2\varphi(8d)}+O_C(X^2(\log X)^{-C}),
\end{align*}
where the latter sum is restricted to the indicated $p$ interval and
class. Here $\log Y=(\log X)^{9/10}$ so every required logarithmic saving
at scale $X$ is obtained by taking a larger fixed exponent at scale $Y$.
This proves \eqref{eq:class} with
\[
 M_0=\frac{(1.01^2-1)X^2\log(7.01/7)}
 {2Q\varphi(8)^3}\int\phi(s)e^{s/Q}\,ds .
\]

\subsubsection{Two local exclusions}
For an odd prime $\ell\le z$ let $\rho_\ell$ be the fraction of
triples modulo $\ell$ with $pq(L-1)\ne0$ for which at least one of
\[
 2v-1=p-(q-1)L,\qquad
 2u-1=(q+1)L-p-2
\]
vanishes modulo $\ell$. The fraction is relative to the $(\ell-1)^3$
allowed triples. It is less than one, since $(L,q,p)=(0,1,-1)$ works
at every odd prime. Also
\[
 \rho_\ell=2/\ell+O(1/\ell^2).
\]
For each allowed $(L,q)$ the two forbidden values of $p$ are distinct
since equality would force $L=1$, excluded by $(L-1,\ell)=1$. The first is zero only if $L=0$
or $q=1$, and the second only if $(q+1)L=2$. There are $O(\ell)$
exceptional pairs. Thus the independent survival probability satisfies
\begin{equation}\label{eq:survive}
 \prod_{3\le\ell\le z}(1-\rho_\ell)\asymp(\log z)^{-2}
\end{equation}
by Mertens, with products here and below over primes.

\subsubsection{A lower sieve at polylogarithmic level}
For completeness we explain how \eqref{eq:class} gives at least a fixed
fraction of the independent prediction. Group the odd primes up to $z$
into nonempty bands $(z^{2^{-i-1}},z^{2^{-i}}]$ for $i\ge0$.
In each band the sum of $\rho_\ell$ is bounded by an absolute constant $C$
by Mertens, and the survival probability is at least some $c>0$.
For each triple let $N_i$ count its failed primes in band $i$.
For an integer $K$ to be fixed put $k_i=2(K+i)$ and
\[
 U_i=\sum_{j=0}^{k_i}(-1)^j\binom{N_i}{j},\qquad
 V_i=U_i-\binom{N_i}{k_i+1},\qquad I_i=\ind_{N_i=0}.
\]
Then $0\le I_i\le U_i$ and $I_i\ge V_i$. Telescoping gives
\[
 \prod_i I_i\ge
 \prod_i U_i-\sum_i(U_i-V_i)\prod_{j\ne i}U_j .
\]
In the independent model with failure probabilities $\rho_\ell$,
$\E U_i\ge c$ and $\E(U_i-V_i)\le C^{k_i+1}/(k_i+1)!$.
Choose $K$ so large that the sum of the latter bounds over all $i\ge0$
is at most $c/2$. By independence across bands the expectation of the
right hand side is at least $\tfrac12\prod_i\E U_i$, hence at least half
the product in \eqref{eq:survive}.

Expanding the right hand side uses only products of failure indicators
at distinct primes with product
\[
 d\le z^{\sum_{i\ge0}(k_i+1)2^{-i}}=z^{O(K+1)}.
\]
Each squarefree $d$ occurs with coefficient of absolute value at most
one, since the band counts identify the term. The Chinese remainder
theorem and \eqref{eq:class} give the same expectation times $M_0$,
up to a negligible error. Indeed there are at most $(\log X)^{O_K(1)}$
moduli and at most $d^3$ classes for each, and $A_1$
can be chosen after $K$. Thus
\[
 \int \prod_i I_i\,d\sigma\gg XY/(\log z)^2 .
\]
Since the two forms are odd and their Cram\'er normalizing factors
together are $\asymp(\log z)^2$, this proves \eqref{four:model}.

\subsection{The second moment of the five prime weights}
We prove, with $T$ weighted by all five prime logarithms,
\begin{equation}\label{eq:four-second}
 \sum_n T(n)^2\ll XY^2 .
\end{equation}
All possible $n$ are in $[0,4X]$. Throughout this estimate one may discard
the condition $q\equiv3\pmod4$ for upper bounds.

Consider two representations, with parameters $(L,v,q)$ and
$(L',v',q')$. Write $u=L-v$, $u'=L'-v'$ and $g=(L,L')$.
For fixed $L,L',v,v'$ the two congruences for $n$ are
\[
 n\equiv v\pmod L,\qquad n\equiv v'\pmod {L'}.
\]
Compatibility requires $g\mid v-v'$. The combined
step is $LL'/g$. There are $O(Xg/Y^2)$ candidate values of $n$,
each determining $q,q'$ uniquely.

First discard all pairs with $v=v'$ or $u=u'$. For fixed $g$ there
are $O((Y/g)^2)$ choices of $L,L'$ and then $O(Y)$ choices of
$v,v'$ under either equality. Bounding every logarithm by $O(\log X)$,
their total contribution is
\[
 \ll (\log X)^{10}\sum_{g\le 8Y}
 \frac{Y^2}{g^2}\,Y\,\frac{Xg}{Y^2}
 \ll XY(\log X)^{10}\log Y=o(XY^2).
\]
In the remaining pairs the four integers
\[
 r_1=v,\qquad r_2=v',\qquad r_3=u+1,\qquad r_4=u'+1
\]
are distinct. Indeed the first two are at least $5Y$ and the last
two are at most $2.01Y+1$. Put
\[
 \mathfrak D=LL'\prod_{i<j}(r_i-r_j).
\]
The four large prime values as functions of $n$ are
\[
 (n-r_1)/L,\qquad (n-r_2)/L',\qquad n-r_3,\qquad n-r_4 .
\]
In the progression index they are integral linear forms. At every
prime $\ell\ge7$ not dividing $\mathfrak D$ they exclude four distinct classes,
since the progression step and both denominators are invertible modulo
$\ell$. We claim that the number of candidates passing these four
primality tests, with the original size restrictions, is
\begin{equation}\label{eq:four-large}
 \ll \frac{Xg}{Y^2(\log X)^4}G(\mathfrak D)^2.
\end{equation}

For completeness take an index interval of length
$M\asymp Xg/Y^2=X^{1-o(1)}$ containing all candidates. Each required
prime exceeds $M^{1/100}$. Apply Theorem~\ref{thm:als} as in
\cite[Lemma~5.1]{YoungDensity}, using the primes just specified up to $M^{1/100}$
and the squarefree denominator cutoff $\sqrt M$. The numerator is
$O(M)$. Before the cutoff, the denominator is
\[
 \prod_{\substack{7\le\ell\le M^{1/100}\\
                 \ell\ {\rm prime},\ \ell\nmid\mathfrak D}}(1-4/\ell)^{-1}
 \gg (\log M)^4/G(\mathfrak D)^2,
\]
by Mertens' theorem. Indeed, for $\ell\ge7$ the cost of omitting
a prime dividing $\mathfrak D$ is at most $(1+4/\ell)^2$, since
$(1-t)(1+t)^2=1+t(1-t-t^2)\ge1$ for $0\le t\le4/7$.
In the expansion over squarefree $e$, a fraction $4/\ell$
of the unrestricted weight contains $\ell$. Thus the weighted mean of
$\log e$ is at most $4\sum_{\ell\le M^{1/100}}\log(\ell)/\ell
=(0.04+o(1))\log M$, summing over primes. Hence at most a fraction
$0.08+o(1)$ of the weight has $e>\sqrt M$ by Markov's inequality.
This proves \eqref{eq:four-large}.

\subsubsection{Averaging the remaining factors}
Put
\[
 w(L,v)=\pr(2v-1)\pr(L-1)\pr(2L-2v-1).
\]
Give each quadruple in the remaining ranges, with $\mathfrak D\ne0$ but without
the compatibility constraint, mass
$Y^{-4}w(L,v)w(L',v')$, and call this measure $\mu$.
The four large logarithms cancel the logarithmic denominator in
\eqref{eq:four-large}. It therefore suffices to prove
\[
 \int g{\bf1}_{g\mid v-v'}G(\mathfrak D)^2\,d\mu\ll1.
\]
By H\"older it is enough to bound
\begin{equation}\label{eq:four-holder}
 \int g^{3/2}{\bf1}_{g\mid v-v'}\,d\mu\ll1,
 \qquad
 \int G(\mathfrak D)^6\,d\mu\ll1.
\end{equation}

We record the two applications of Theorem~\ref{thm:sieves} used here.
Uniformly for $m\le Y^{1/10}$, any class $a\bmod m$, any fixed
$J\ge0$ and any shift $|z|\le 40Y$, one has
\begin{align}
 \sum_{\substack{L\equiv a\bmod m\\L\ne z}}
 \pr(L-1)\pr(2L-2v-1)G(L-z)^J
 &\ll_J \frac{Y}{m}G(m)^{O_J(1)}G(2v-1),\label{eq:four-L}\\
 \sum_{\substack{v\equiv a\bmod m\\v\ne z}}
 \pr(2v-1)G(v-z)^J
 &\ll_J \frac{Y}{m}G(m)^{O_J(1)}.\label{eq:four-v}
\end{align}
The sums are restricted to the original intervals. For $J=0$ one
may include the omitted point. For \eqref{eq:four-L} the determinant
of the two forms is $1-2v$, so the product of slopes and determinant
has prime divisors only from $2(2v-1)$. On the support of
$\pr(2v-1)$ the factor $G(2v-1)$ is bounded by an absolute constant.
In both bounds the prime values are $\asymp Y$, and the logarithmic
weights cancel the sieve losses.

For the first integral of \eqref{eq:four-holder}, fix
$g\le Y^{1/10}$ and relax the gcd condition to $g\mid L,L'$.
For each common class $a$ of $v,v'$ modulo $g$,
\eqref{eq:four-L} with $J=0$ followed by \eqref{eq:four-v} with
$J=0$ gives
\[
 \sum_{\substack{L\equiv0\bmod g\\v\equiv a\bmod g}}w(L,v)
 \ll (Y/g)^2G(g)^{O(1)} .
\]
After squaring and summing over classes the normalized contribution is
\[
 \ll \sum_g g^{-3/2}G(g)^{O(1)}<\infty .
\]
For $g>Y^{1/10}$ there are $O(Y^4/g^3)$ quadruples at each $g$
since $L,L'$ are multiples of $g$ and $v\equiv v'\bmod g$.
These terms contribute
\[
 O\left((\log Y)^6\sum_{g>Y^{1/10}}g^{-3/2}\right)=o(1).
\]

For the second integral, submultiplicativity and the arithmetic-geometric
mean inequality bound $G(\mathfrak D)^6$ by the average of $G(f)^{48}$ over
the eight factors $f=L,L',r_i-r_j$ of $\mathfrak D$. With the exception of
$r_1-r_2=v-v'$, each factor has coefficient $1$ or $-1$ in
$L$ or $L'$. Sum first over that variable in \eqref{eq:four-L}
with $m=1$, $J=48$ and the resulting shift, then use the unweighted
version in the other variable. This costs $O(Y^2)$ on the support
of the $v,v'$ weights. The $v,v'$ sums now cost $O(Y^2)$
by \eqref{eq:four-v}. For the exceptional factor use both unweighted
$L$ estimates first, then \eqref{eq:four-v} at $J=48$ and shift $v'$
and finally the unweighted $v'$ estimate. The normalization by $Y^4$
proves the second bound in \eqref{eq:four-holder}, completing
\eqref{eq:four-second}.

\subsection{Counting the odd parts}
By \eqref{eq:moments} and Cauchy--Schwarz at every sufficiently
large scale $X$ there are at least $cX$ usable odd $n\le4X$ for
an absolute $c>0$. Use the primes $P\in\cP$ of
Lemma~\ref{lem:aux}, for which $H(4P)$ holds and
$S=\sum_{P\in\cP}1/P\to\infty$. For each $P$ take $X=x/(4P)$
and $Y=\exp((\log X)^{9/10})$. The bounds apply uniformly since
$X\ge x^{9/10}/4$. For each usable $n$, Theorem~\ref{thm:young}
with argument $2n$ and $U=4x$ gives $R(4n,d_0)$ for a dyadic
$d_0\le(\log\log(4x))^{o(1)}$. Thus $[u,v]d_0\le11Y^2d_0\le P$.
Lemma~\ref{thm:four} gives $H(16Pn)$ and $Pn\le x$.

Count each usable $n$ at most once per $P$, and let $B_m$ count the
pairs giving $m=Pn$. We have
\[
 \sum_{m\le x} B_m\ge cxS/4,\qquad
 \sum_{m\le x} B_m^2\le
 \sum_{m\le x}\left(\sum_{\substack{P\in\cP\\P\mid m}}1\right)^2
 \le x(S+S^2)
\]
by counting multiples of single primes and of pairs of distinct primes.
Thus $\gg x$ distinct odd $m$ occur by Cauchy--Schwarz. This proves
Theorem \ref{thm:sixteen}.

\endgroup

%% file: sections/explicit.tex
\section{Explicit bounds}\label{sec:explicit}
\begingroup
\setlength{\emergencystretch}{1.5em}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\tower}[1]{2^{\,2^{\,2^{#1}}}}
\begin{theorem}\label{thm:explicit}
The number of distinct Hadamard orders up to a real number $x$
satisfies
\[
 D(x)\ge 2^{-1678}x\quad(x\ge1),\qquad
 D(x)>x/3\,264\,000\,000\quad(x\ge\tower{1769}).
\]
\end{theorem}
The prime estimates needed here are Theorems~\ref{thm:bmor}
and~\ref{thm:helf} below. Appendix~\ref{app:verification} records
the hypotheses of the formal proof.

The ineffective constants in Section~\ref{sec:almost} do not give a
numerical threshold. We return to Young's count of distinct products
$pn$. The main constraint is the power of two needed to construct
$H(p-1)$. A packet of length $a$ and order $2^w$ gives $H(2^w a)$.
Up to a bit limit specified below, we can take $w=1677$ for most
lengths and $w=2091$ for all lengths. Lemma~\ref{lem:good} first
constructs packets at a power of two times the desired length, using
sums of two and three products, respectively.
Proposition~\ref{prop:exact} removes the extra power of two.

At the threshold we take $p\equiv1\bmod 2^{1677}$ and discard the
primes for which $(p-1)/2^{1677}$ is exceptional. The remaining
primes have a large reciprocal sum. The uniform bound supplies the
other packets in the construction. For each retained $p$,
Section~\ref{sec:ex-primes} counts pairs
$(u,v)$ for which $2u-1$, $2v-1$ and $2(u+2v)-1$ are prime.
Section~\ref{sec:ex-moments} adds a prime $q$ and bounds how often
these choices give the same $n=q(u+2v)+2v$. A final count removes
repetitions among the products $pn$.

\subsection{Analytic inputs}
We use the explicit numerator in Theorem~\ref{thm:als} and the
following estimates for primes. Write $e(v)=\exp(2\pi i v)$ and
let $\ln$ denote the natural logarithm.
\begin{theorem}[{Bennett et al.\ \cite[Theorem~1.2]{BMOR}}]\label{thm:bmor}
For $(a,q)=1$, $q\ge3$,
\[
 \left|\sum_{p\le v,\ p\equiv a\bmod q}\ln p
             -v/\varphi(q)\right|<\frac{v}{160\ln v}
\]
if $v\ge8\cdot10^9$ for $q\le10^5$, or
$\ln v\ge0.03\sqrt q\,(\ln q)^3$ for $q>10^5$.
\end{theorem}

\begin{theorem}[{Helfgott, weakened form \cite{Helfgott,GoldbachCorrection}}]
\label{thm:helf}
Let $z\ge2.16\cdot10^{20}$, $\ln z\ge4000$, $Q=3z^{2/3}/4$.
Suppose $2\alpha\equiv a/q+\delta/z\pmod1$, where $a,q$ are
coprime integers, $1\le q\le Q$ and $|\delta|/z\le1/(qQ)$.
Let $\eta(v)=4\max(\ln2-|\ln(2v)|,0)$ for $v>0$ and
$S=\sum_{1\le n\le z}\Lambda(n)e(\alpha n)\eta(n/z)$.
For $\delta_0=\max(2,|\delta|/4)$ and $t=q\delta_0$,
\[
 |S|/z
 \le
 \begin{cases}
 10^3\ln^2(4t)t^{-1/4}+4z^{-1/6},&q\le z^{1/3}/6,\\
 z^{-1/8},&q>z^{1/3}/6.
 \end{cases}
\]
\end{theorem}
\begin{proof}
Changing $a$ by a multiple of $q$ gives equality in the approximation.
We use the corrected estimate \cite{GoldbachCorrection}, which we
found through Michael Bueltmann's fork of that work. To compare it
with the printed statements, write the bound for $|S|/z$ as
\[
 \begin{cases}
 \displaystyle\frac{R_{z,t}\ln t+c_1}{\sqrt{\delta_0\varphi(q)}}
 +\frac{c_2}{\sqrt t}+\frac{2L}{t}+c_3z^{-1/6},
 &q\le z^{1/3}/6,\\[6pt]
 c_4 z^{-1/6}(\ln z)^{3/2}+c_5 z^{-1/3}\ln z,
 &q>z^{1/3}/6 .
 \end{cases}
\]
All three versions use $R_{z,t}$ of \cite[(1.3)]{Helfgott}.
The other terms are as follows, with $L_1=L_{z,\delta_0,q}$ of
\cite[(1.3)]{Helfgott} and $L_2$ of \cite[(3.3)]{HelfgottBook}.
\[
\begin{array}{lcccccc}
 &c_1&c_2&c_3&c_4&c_5&L\\ \hline
 \text{Main Theorem \cite{Helfgott}}&0.5&2.5&3.2&0.2727&1218&L_1\\
 \text{Theorem 3.1.1 \cite{HelfgottBook}}&0.5&2.5&3.36&0.276&1234&L_2\\
 \text{Correction \cite{GoldbachCorrection}}&0.8764&2.511&3.8&0.276&1234&L_2
\end{array}
\]
The printed $c_1=0.5$ does not follow from
\cite[(6.63), (6.77)]{HelfgottBook}. Applying the arithmetic mean
inequality to (6.76) gives the constant term
\[
 \frac{\ln2}{2\sqrt\rho}+\frac{\sqrt\rho}{2}\,0.67506
 =0.81020\ldots\qquad(\rho=3.397962\ldots).
\]
Equation (6.77) halves the second summand twice. Allowing also for
the correction to (5.36), \cite{GoldbachCorrection} uses $0.8764$.

The following calculation works for all three rows.
Suppose $q\le z^{1/3}/6$. Both $2q$ and
$q|\delta|/4$ are at most $z^{1/3}/3$, so
$2\ln(9z^{1/3}/(2.004t))>1$ and $R_{z,t}\le2\ln(4t)$ by
$\ln(1+x)\le x$. The prime power formula gives
$\varphi(q)\ge\sqrt{q/2}$. Using the first alternative in the
minimum defining $L_1$ and
\[
 L_2=\frac q{\varphi(q)}\left(\tfrac{13}4\ln t+7.82\right)
        +13.66\ln t+37.55 ,
\]
we obtain
\[
 L_1,\ L_2
 \le\sqrt{2q}\left(\tfrac{13}4\ln t+9\right)
       +14\ln t+38
 \le100\sqrt{2q}\ln(4t).
\]
Since $\delta_0\varphi(q)\ge\sqrt t$ and $2q\le t$, rounding
$c_1,c_2,c_3$ up to $1,3,4$ gives
\[
 \frac{|S|}{z}\le
 \frac{2\ln^2(4t)+1}{t^{1/4}}+
 \frac{3+200\ln(4t)}{\sqrt t}+4z^{-1/6},
\]
which suffices since $t\ge2$.

For $q>z^{1/3}/6$ round $c_4,c_5$ up to $1,1300$.
Multiplying the resulting bound for $|S|/z$ by $z^{1/8}$ and
writing $v=\ln z$ gives at most
\[
 v^{3/2}e^{-v/24}+1300v e^{-5v/24}\le 2e^{-v/48}<1,
\]
since $\ln(1300v^{3/2})<v/48$ for $v\ge4000$.
\end{proof}

\subsection{Packet costs}\label{sec:ex-packets}
Until we return to the prime count, $\log$ has base two and $\ln$
has base $\ee$. A packet of length $a$ and cost $w$ is a polynomial
matrix $V=\sum_{i<a}V_i z^i$ of order $2^w$, with
$VV^*=2aI$, where $V^*(z)=V(z^{-1})^{\mathsf T}$. The indices have
two equal color classes, and each of the four color blocks of each
$V_i$ is a signed permutation. Substitution of the cyclic shift of
order $a$ gives $R(2a,2^{w-1})$ by labelling each column by shift
coordinate and color. Hence $H(2^wa)$ by Lemma~\ref{lem:rules}.

We use Kolpakov's packet rules \cite[Lemma~4]{Kolpakov}, also proved
in \cite[\S2]{YoungPackets} and \cite[Appendix~A]{YoungDensity}.
Length one costs one. Cost may be
increased by direct sums. Lengths $a,b$ of costs $w,v$ give $2ab$
at cost $\max(w,v)$, and insertion gives $2a+b$ at cost $w+v+1$.
In particular doubling is free. Say $n$ has cost $w$ at excess $e$
if $2^e n$ has such a packet, and call zero excess exact.
If $a_i$ has cost $w_i$ at excess $e_i$ for $1\le i\le h$, the
rules give the following bounds.
\[
\begin{array}{c|cc}
 \text{length}&\text{cost}&\text{excess}\\\hline
 \prod_i a_i&\max_i w_i&\sum_i e_i+h-1\\
 \sum_i a_i&\sum_i w_i+h-1&\max_i e_i+1
\end{array}
\]
For the sum, equalize excesses, double the first length and insert
the others around it successively. Binary expansion also gives an
exact bound. If the lowest set bit of $n$ is in position $i$,
write $n=2^i(2m+1)$. Insertion around one costs two above the cost
of $m$ when $m>0$, so the exact cost is at most twice the number
of ones minus one.

\subsubsection{A finite calculation with Golay pairs}
We first prove that every positive integer of at most $1391$ bits
has exact cost at most $103$, and every one of at most $3900$ bits
has exact cost at most $181$.

Let $\mathcal D_1$ consist of the lengths $2^i10^a26^b\le 2^{26}$
with nonnegative integer exponents. Each has a binary Golay pair
by \cite[Corollary~5.2.1]{Schmidt}. If the two polynomials of a pair
of length $h$ are $A,B$, write $C^\#(z)=z^{h-1}C(z^{-1})$.
Then
\[
 \begin{pmatrix}A&B\\ -B^\#&A^\#\end{pmatrix}
\]
is a packet of order two. The coefficients are sign matrices,
each coordinate is its own color, and the Gram identity follows from
$A(z)A(z^{-1})+B(z)B(z^{-1})=2h$.
Let $\mathcal P$ consist of $\mathcal D_1$ and the integers $2u+v$
with $u,v\in\mathcal D_1$, retaining only values at most $2^{26}$.
Starting with $\mathcal P$, form $\mathcal D_3$ by repeatedly
adjoining $2uv\le 2^{26}$ with $u$ already present and $v\in\mathcal P$
until the set stops growing. By insertion and multiplication every
member of $\mathcal D_w$ has exact cost at most $w$, for $w=1,3$.

For each row of the following table, every real $0\le u<2^{d+g}$
has an approximation
\begin{equation}\label{eq:digit}
 z\le u<z+2^g,\qquad z\in\mathcal D_w\cup\{0\}.
\end{equation}
The calculation uses only integers. The sets $\mathcal D_1,\mathcal P,
\mathcal D_3$ have respectively $300$, $35621$ and $345364$ elements.
Sort the members of $\mathcal D_w$ below $2^{d+g}$ together with
the endpoints $0,2^{d+g}$. The largest successive difference
is given in the last column of each block.
\[
\begin{array}{rrr|r@{\qquad}rrr|r}
 w&d&g&\text{gap}&w&d&g&\text{gap}\\\hline
 1&1&0&1 &3&2&0&1\\
 1&2&3&6 &3&4&1&2\\
 1&3&16&55024 &3&6&3&8\\
 &&&&3&8&5&32\\
 &&&&3&13&10&992\\
 &&&&3&14&12&3456
\end{array}
\]

Write $(B,v)$ if all positive integers of at most $B$ bits have
exact cost at most $v$. If $g+1\le B$, apply \eqref{eq:digit} to
$u=(n-1)/2$ for $1\le n<2^{d+g+1}$. Then
$1\le n-2z\le 2^{g+1}$, where the upper endpoint has cost one.
Insert $z$ around $n-2z$ if $z>0$. Thus $(B,v)$ gives
$(d+g+1,v+w+1)$. Starting at $(1,1)$ and using the rows
$(w,d)=(1,1),(3,4),(3,8),(3,14)$ gives successively
$(2,3),(6,7),(14,11),(27,15)$.

To extend farther, fix $w$ and let
\[
 C_w(0)=0,\qquad C_w(l)=l+1+\min_{d,g}
 \{g+C_w(\max(0,l-d))\}\quad(l\ge1),
\]
where the minimum runs over the rows for $w$. We claim that
\begin{equation}\label{eq:ext-range}
 (B,v),\quad B\ge2,\quad C_w(L)\le B+L-1
 \quad\Longrightarrow\quad (B+L,v+w+3).
\end{equation}
Indeed, $C_w(l)-l$ is nondecreasing by induction, so the inequality
holds also for every $1\le l\le L$. Take an odd $n$ of $s=B+l$ bits.
Starting with $P=2^{s-1}$, we reduce the relative remainder
$x=n/P-1$ from $[0,1)$ to $[0,2^{-l})$ by steps
\[
 P\longmapsto P(1+z/2^i),\qquad \text{charge }i+1.
\]
The charge counts powers of two used, independently of packet cost.
For a minimizing row first reach $x<2^{-\max(0,l-d)}$ recursively.
Set $i=l+g$ and apply \eqref{eq:digit} to $2^ix<2^{d+g}$.
The new remainder $(2^ix-z)/(2^i+z)$ belongs to $[0,2^{-l})$.
Thus the total charge is at most $C_w(l)$.

For $k$ steps we have
\[
 P/2=2^{s-2-\sum i}\prod(2^i+z),\qquad
 s-2-\sum i\ge k-1 .
\]
Each factor costs at most $w+2$ by insertion around $z$ if $z>0$,
or by doubling if $z=0$. The product rule gives an exact packet for
$P/2$ at this cost. In particular $P$ is even and $0<n-P<P2^{-l}<2^B$.
Insert $P/2$ around $n-P$. Removing powers of two and doubling back
handles even integers, proving \eqref{eq:ext-range}.

Starting with $(27,15)$, the following increments $L$ give
$(1430,103)$. Use $w=3$ except for $L=54$, where $w=1$.
The second row in each block gives $C_w(L)$ for comparison with
the new bit limit $B+L$ in the third row.
\[
\begin{array}{c|rrrrrrrr}
 L&21&31&41&51&63&75&87&99\\
 C_w(L)&46&78&118&167&232&308&394&491\\
 B+L&48&79&120&171&234&309&396&495\\[2pt]
 L&111&124&54&142&155&168&181\\
 C_w(L)&598&726&778&923&1079&1248&1428\\
 B+L&606&730&784&926&1081&1249&1430
\end{array}
\]
For example, the first column uses $(d,g)=(8,5)$ followed by
$(13,10)$. The charges are $8+5+1=14$ and $21+10+1=32$,
so $46$ powers of two suffice out of the $47$ available.

Finally start at $(1402,103)$ and restrict the recurrence to the
single row $(w,d,g)=(3,8,5)$. For each successive increment
\[
 L=147,155,162,170,178,185,193,201,209,216,224,232,240
\]
the charge $\sum_{0\le j<L/8}(L-8j+6)$ is below $B+L$.
This gives $(3914,181)$.

\subsection{Representations by products}
For the initial ranges use the following bit limits $b_j$, costs
$w_j$ and excess fractions $\delta_j$.
\[
\begin{array}{c|rrrr}
 j&0&1&2&3\\\hline
 b_j&1391&2^{21}&2^{32000}&2^{\,2^{31990}}\\
 w_j&103&207&415&831\\
 \delta_j&0&.003&.006&.009
\end{array}
\]
Call an $s$-bit integer good at level $j$ if it has cost at most
$w_j$ at excess at most $\delta_j s$.
\begin{lemma}\label{lem:good}
For $s\le b_j$ at most $2^s/s^{11}$ integers of $s$ bits fail to
be good at level $j$. For $1\le j\le3$ every $s$-bit input with
$s\le b_j$ has cost at most $3w_{j-1}+2$ at excess at most
$\delta_j s$.
\end{lemma}

\begin{proof}
Adding two products of good factors at level $j-1$ costs at most
$2w_{j-1}+1=w_j$. We need few enough factors to control the excess,
each short enough for the preceding level to apply.

The finite calculation covers level zero and the first $3900$ bits
at each positive level, since $181\le w_1$. Fix $1\le j\le3$ and
assume the previous level. For $3900<s\le b_j$ cover $[2^{s-1},2^s)$
by at most $16$ successive intervals $[N,1.05N]$ starting at $2^{s-1}$.
On each interval we bound the number of integers missing from the
sums of two products. For the assertion about every input $m$ set
$N=2m/3$ and seek a sum of three products. We give the Fourier
estimates together, following \cite[\S\S7,8]{YoungPackets}.

We choose a random product and write $U$ for its exponential sum.
The primes we select as factors are good by construction.
Restricting the two
remaining integer factors to good values gives $U_g$. The concentration
and energy estimates \eqref{eq:exE1} and \eqref{eq:exE5} control the
tails for both sums. On the central arcs we approximate only $U$ by
a continuous model, then bound the cost of the restriction.
For three products we bound each Fourier coefficient of the tail
in absolute value. For two products we bound their sum of squares
by Bessel's inequality using the fourth moment \eqref{eq:exE11}.

\subsubsection{Choice of factors}
Let $X=\sqrt N=2^t$, so $t>1900$. Put
\[
 k+1=\left\lfloor\frac{t}{64\log t+1}\right\rfloor,\qquad
 h=t/(k+1),\qquad r=h-1/2,\qquad P_0=2^r .
\]
In particular $k\ge1$, $r\ge64\log t$ and $r>690$. We form $A$ from
$k$ primes and one integer $F$ whose size adjusts the product to
the scale $X$. To keep $F<2^{h+1}$, we choose primes on both
sides of $2^h=\sqrt2 P_0$. Take a short interval in each of
\[
 (P_0,11P_0/8],\qquad (3P_0/2,2P_0].
\]
We can ensure that each chosen interval has length at most
$P_0 r/(100t)$ and contains at least $P_0/(202t)$ primes. Indeed
Theorem~\ref{thm:bmor}
summed over the two odd classes modulo four gives log-weight
at least $(3/8-7/(160\ln P_0))P_0$ in each displayed range.
After division by $\ln(2P_0)$ this exceeds $.49P_0/r$.
Discard primes that are not good at level $j-1$ before subdividing.
For $j=1,2,3$ and $1900<t\le b_j$ all the factors below have at
most $b_{j-1}$ bits. For $t\le2^{21}$ split at $2^{12},2^{16}$.
The lower bounds on $k+1$ on the three pieces can be taken as $2,5,48$
(the last floor is at least 63), by monotonicity of $t/(64\log t+1)$. The respective upper bounds
on $h$ are
\[
 \tfrac32(64\cdot12+1),\quad \tfrac65(64\cdot16+1),\quad
 \tfrac{49}{48}(64\cdot21+1),
\]
all below 1389. For $t>2^{21}$ we have $k+1\ge1000$, whence
$h+2\le65\log t$. Use $65\cdot32000<2^{21}$ and
$65\cdot2^{31990}<2^{32000}$.

In fact at most $8P_0/r^{11}$ primes are discarded, by summing
the exceptional bounds over the possible bit lengths in $(P_0,2P_0]$.
More than $.48P_0/r$ remain per range.
Divide each range into $\lceil50t/r\rceil$ equal intervals and
take one with most primes.

Write $\beta_-<2^h<\beta_+$ for the right endpoints. Start with $k$ copies
of $\beta_-$ and replace them in order by $\beta_+$ as long as their product
does not exceed $2^{kh}$. Write the resulting values as $\beta_i$ and put
\[
 D_0=X/\prod_i \beta_i,\qquad A=F\prod_{i=1}^k p_i.
\]
Independently for each $i$ choose $p_i$ uniformly among the retained
primes in the interval ending at $\beta_i$. In particular
$\max_p\Prob(p_i=p)\le202t/P_0$, even when several primes are
chosen from the same interval. The integer $F$ is independently
uniform on $[D_0/2,D_0]$. Since $\beta_+/\beta_-\le2$ we have
\[
 2^h\le D_0<2^{h+1},\qquad
 \prod_i(p_i/\beta_i)\ge1-kr/(100t)\ge.99 .
\]
Consequently $A\le X$ and every factor has at most $h+2$ bits.

Set $V=\prod_i(p_i/\beta_i)$, so $A/X=VF/D_0$.
Let $A'$ be an independent copy and $U(\theta)=\E e(\theta AA')$.
Write $U_g$ for the same sum restricted to good $F,F'$ at level
$j-1$, without renormalizing. There are at most $8D_0/r^{11}$
bad integers in the interval by the same bit count. There are none
if $r\le3897$, by the initial ranges. Thus
$\|U-U_g\|_\infty\le48r^{-11}$.

For later use we specify what the cubic estimate for $U$ needs.
With $X=\sqrt N=2^t$, $t>1900$, $r\ge64\log t$ and $P_0=2^r$,
we use only independence, the uniform law of $F$ above and
\begin{equation}\label{eq:ex-factors}
 \begin{aligned}
 k&\ge1,\qquad P_0\le D_0<4P_0^2,\qquad D_0\prod_i\beta_i=X,\\
 P_0&<p_i\le\beta_i\le2P_0,\qquad
 \max_p\Prob(p_i=p)\le202t/P_0,\qquad V\ge.99 .
 \end{aligned}
\end{equation}
In particular $(k+1)r\le t$, so $2^{r/2}<X^{.4}$.
For $m=3N/2$ integral we will show that
\begin{equation}\label{eq:ex-cubic}
 N\int_0^1 U(\theta)^3 e(-m\theta)\,d\theta>0 .
\end{equation}

For any $m$, the normalized Fourier coefficient
$N\int_0^1 U_g(\theta)^a e(-m\theta)\,d\theta$ is $N$ times
the probability that $a$ independent products $AA'$ sum to $m$
with all factors good. Restricting the integer factors decreases
their masses and preserves the independent prime laws. In particular
the restricted masses sum to at most one, which suffices at every
application of Cauchy--Schwarz.

\subsubsection{Concentration of the factors}
For integral $d\ge1$, $L\ge1$, $dL\le X^{.9}$ and any interval $J$
of length $1/L$ we need
\begin{equation}\label{eq:exE1}
 \max_a\Prob(A=a)\le X^{-.95},\quad
 \Prob(A\equiv a\bmod d,\ A/X\in J)\le18(dL)^{-.89}.
\end{equation}
For a prefix $B=Fp_1\cdots p_l$ put $B_*=D_0\prod_{i\le l}\beta_i$.
A given value of $B$ has at most $t$ distinct prime divisors since
$B\le X=2^t$. There are consequently at most $t^l$ ordered choices
for its primes, each determining $F$. Thus
\[
 \max_z\Prob(B=z)\le \frac3{D_0}(202t^2/P_0)^l
 \le 3(404t^2)^l/B_*.
\]
Since $\log(404t^2)\le.045 r$, $kr\le t$ and $3\le X^{.005}$,
taking $l=k$ proves the first bound in \eqref{eq:exE1}.

Put $R=dL$ and choose the least $l\ge0$ for which $B_*\ge R$. This is possible since
$D_0\prod_{i\le k}\beta_i=X$. For $l>0$ minimality and $D_0\ge P_0$ imply $P_0^l\le
D_0\prod_{i<l}\beta_i<R$. In all cases $(404t^2)^l\le R^{.045}$. Hold $W=p_{l+1}\cdots
p_k$ fixed and put $g=(W,d)$. Since $W\ge.99 X/B_*$, the interval allows a range of
length at most $2B_*/L$ for $B$, in at most one class modulo $d/g$. This gives at most
$3B_* g/R$ choices. The conditional probability is therefore at most
$\min(1,9gR^{-.955})$.

Each remaining prime contributes at most its $.94$ power to
$g^{.94}$ when dividing $d$ and one otherwise. At most $t/r$
primes above $P_0$ divide $d$, so
$\Prob(p_i\mid d)\le(t/r)(202t/P_0)$. There are at most $t/r$
positions. Independence and $1+x\le\exp(x)$ give
\[
 \E g^{.94}\le
 \exp\big((t/r)^2(202t/P_0)(2P_0)^{.94}\big)
 \le\exp(404 t^{-.84}/r^2)<2.
\]
Raising $9gR^{-.955}$ to the power $.94$ and averaging proves \eqref{eq:exE1}.

Put $Q=X^{.4}$. Use disjoint arcs about reduced $a/d$ with $d\le Q$, including $0/1$,
of radius $2Q/N$. They are disjoint since $4Q^3<N$. On them put $u=N(\theta-a/d)$,
$L=1+|u|$, $R=dL$. Then $R\le3X^{.8}<X^{.9}$.

\subsubsection{Decay on the arcs}
We claim
\begin{equation}\label{eq:exE3}
 |U(a/d+u/N)|\le 2^{12}(dL)^{-.39}.
\end{equation}
For each residue $z$ let $\mu_z$ be the law of $A/X$ restricted to $A\equiv z\bmod d$,
without renormalizing. The kernel of the bilinear expression for $U$ is
$e(azz'/d)e(uvw)$ with $v,w$ the two scaled variables. Following
\cite[\S7]{YoungPackets}, let $\rho$ be the uniform density on $[-1/(10L),1/(10L)]$
and $h(v)=\int\rho(y)e(uvy)\,dy$. Then $h\ge1/2$ on $[-2,2]$ by the sinc formula. In
the bilinear integral replace the two measures by the densities
\[
 f_z=(\rho*\mu_z)/h,\qquad g_{z'}=\rho*(\mu_{z'}/h)
\]
on $[-2,2]$, zero elsewhere. Integrating first in $w$ introduces $h(v)$ and then in
$v$ introduces $h(w)$, so both divisors cancel exactly. Both families have total $L^1$
norm at most two each. Each smoothing window has length $1/(5L)\le 1/L$. By
\eqref{eq:exE1} each supremum is at most $180L R^{-.89}$, giving squared $L^2$ norms
summed over residues at most $360L R^{-.89}$ per family. The finite Fourier matrix has
norm $\sqrt d$. The integral operator on $[-2,2]$ has norm at most $6/\sqrt L$, by the
trivial bound four for $|u|\le1$ and Plancherel otherwise. Multiplying gives
\eqref{eq:exE3}.

\subsubsection{Energy of a partial product}
Group both fillers and $l$ of the $2k$ primes in $AA'$ into a product $B$, and denote
the remaining product by $W$. Let $B_*$ be $D_0^2$ times the product of the $l$
selected upper endpoints. Then $B,W$ are independent and $.98N/B_*\le W\le N/B_*$. Put
$f(\theta)=\E e(B\theta)$. We have
\begin{equation}\label{eq:exE5}
 B_*\int_0^1 |f|^2\le162(1+\ln D_0)(808t^2/r)^l,\qquad
 808t^2/r\le P_0^{.032}.
\end{equation}
Indeed at most $2D_0^2(1+\ln D_0)$ positive quadruples through $D_0$ satisfy $ab=cd$,
by writing $a/c=i/j$ reduced and summing $\lfloor D_0/\max(i,j)\rfloor^2$. The maximum
mass of each filler is at most $3/D_0$, so $\sum_n\Prob(FF'=n)^2\le162(1+\ln
D_0)/D_0^2$. At each $n\le N$ there are at most $(2t/r)^l$ ordered prime tuples in
$B=n$ by counting prime divisors at least $P_0$. Cauchy--Schwarz over tuples costs
that factor. Summing over $n$ for each fixed tuple preserves the squared mass of the
filler product by dilation. The sum of squared tuple probabilities is at most their
maximum $(202t/P_0)^l$. Apply Parseval, multiply by $B_*$ and use $\beta_i\le2P_0$.
The last bound follows from $r\ge64\log t>690$ and $808/r\le t^{.048}$.

\subsubsection{Away from the arcs}
Dirichlet approximation with parameter $\lfloor N/Q\rfloor$ gives a reduced fraction
of denominator $Q<d\le N/Q$ within $1/d^2$ of $\theta$. Write $p_n=\Prob(A=n)$. As in
\cite[Lemma~7.2]{YoungPackets}, Cauchy--Schwarz over the first variable, expansion of
the square over the second, and $\sum_n p_np_{n+h}\le X^{-.95}$ give
\begin{align*}
 |U|^2&\le X^{-1.90}\left(X+2\sum_{1\le h\le X}
 \min(X,\|h\theta\|^{-1})\right)\\
 &\le 10^3 X^{-1.90}(1+X/d)(X+d\log(2d))\le X^{-.27}.
\end{align*}
Here $\|\cdot\|$ denotes distance to the nearest integer. In a block of $\lfloor
d/2\rfloor$ consecutive indices the points are spaced by at least $1/(2d)$, giving
block sum at most $20(X+d\log(2d))$. The final bound uses $10^4t<2^{.03t}$.

With $l=2k$, \eqref{eq:exE5} gives $N\int |U|^2\le162(1+\ln D_0)X^{.064}$ since
$P_0^k\le X$. Thus the contribution off the arcs to the cubic coefficient, multiplied
by $N$, is at most $162(1+\ln D_0)X^{-.071}<2^{-100}$.

\subsubsection{Averaging over the arcs}
Take $T=2^{r/2}$ or $2^{.48r}$. Where $d(1+|u|)>T$, split into boxes
\[
 D\le d<2D,\qquad L_0\le1+|u|<2L_0,\qquad R_0=DL_0>T/4
\]
with $D,L_0$ powers of two. Integrate in $du=N\,d\theta$ and sum over all reduced
centers in each box. Denote this measure by $\nu$. We claim
\begin{equation}\label{eq:exE6}
 \int_{\rm box}|U|^2d\nu\le2^{16}(1+\log R_0)R_0^{.114}.
\end{equation}
Choose the least $l$ with $B_*\ge D^2L_0$, possible since $D^2L_0\le3Q^3<N$. For
$l>0$, $P_0^l$ is at most the preceding upper size and hence less than $D^2L_0\le
R_0^2$. Thus the last factor of \eqref{eq:exE5} is at most $R_0^{.064}$, also when
$l=0$.

At a center of denominator $d$ group by $g=(W,d)$. For fixed $g$ put
$\eta_g=\Prob(g\mid W)$. There are at most $(2D)^{1/r}$ possible gcds since the part
of $d$ supported on primes at least $P_0$ has at most $\log(2D)/r$ prime factors with
multiplicity. Cauchy--Schwarz over these gcds and then over $W$ gives
\[
 |U(\theta)|^2\le(2D)^{1/r}\sum_{g\mid d}
 \eta_g\,\E_W[{\bf1}_{(W,d)=g}|f(W\theta)|^2].
\]
If $g$ has $a$ prime factors with multiplicity and $\eta_g>0$, assign these factors to
distinct positions in $W$. Since $g\le(2P_0)^a$,
\[
 g\eta_g\le (808t^2/r)^a\le g^{.032}.
\]

Hold $W$ and a divisor $g$ of $W$ fixed. Among $d$ with $(W,d)=g$, the image centers
$Wa/d$ modulo one have reduced denominator $d/g$. Each image occurs at most $g$ times
since $W/g$ is a unit modulo $d/g$. Distinct images have spacing at least $1/(4D^2)$.
Under $\theta'=W(a/d+u/N)$ the radii are at most $2L_0/B_*\le2/D^2$, giving overlap at
most $17g$ on the circle, counting periodic copies. The Jacobian $N/W$ is at most
$2B_*$. Thus the integral for this $W,g$ including the indicator is at most
$40gB_*\int_0^1|f|^2$.

The number of divisors of $W$ up to $2D$ is at most
$(2t/r+1)^{\lfloor\log(2D)/r\rfloor}\le(2D)^{1/64}$ by listing prime indices and
padding with blanks. Combining with \eqref{eq:exE5} gives the bound
\[
 40(2D)^{1/r+.032+1/64}\cdot162(1+\ln D_0)R_0^{.064}.
\]
This implies \eqref{eq:exE6} since $1/r+.032+1/64<.05$ and $\log D_0<2r+2<5\log R_0$.

For $T=2^{r/2}$, multiplying \eqref{eq:exE6} by \eqref{eq:exE3} and summing over $\log
R_0=j$ bounds the normalized cubic tail by
\[
 \sum_{j\ge340}2^{28}(1+j)^2\,2^{-.276j}<2^{-44}.
\]
There are at most $j+1$ boxes per $j$, and successive terms have ratio below $.84$.

\subsubsection{Small denominators and frequencies}
Take $T=2^{r/2}$ for now. Let $F_0$ be real uniform on $[1/2,1]$, independent of $V$,
and $A_0=VF_0$. Use a prime on a variable to denote an independent copy. Put $I(u)=\E
e(u A_0 A'_0)$. Where $R\le T$, each $p_i>d$ since $r>690$, and
\begin{equation}\label{eq:exE4}
 \left|U(a/d+u/N)-d^{-1}I(u)\right|\le 2^{10} R/D_0.
\end{equation}
To see this, fix the two prime products. Replace each pair $(F\bmod d,F/D_0)$ by an
independent uniform residue and a continuous uniform variable. Partition the integer
interval into full consecutive blocks of $d$ and a remainder. Equivalently, partition
the real interval $[D_0/2,D_0]$ at multiples of $d$, discarding at most two boundary
blocks. The probabilities discarded in either law are at most $10d/D_0$. The full
blocks have uniform index under both laws, and on each one we couple equal residues
with scaled coordinates at distance at most $d/D_0$. The continuous phase changes by
at most $4\pi |u|d/D_0$ for the two replacements. Multiplying a uniform residue by the
fixed prime product permutes residues. The average of $e(azz'/d)$ over independent
uniform $z,z'$ is $1/d$, proving \eqref{eq:exE4}.

In the integrals multiplied by $N$ the measure for each center is $du$. The whole
region $R\le T$ has measure at most $2T^2$ summing over centers, and lies inside the
chosen arcs since $Q>T$. The $L^3$ norm of the replacement error is at most
\[
 (2T^2)^{1/3}2^{10}T/D_0 \le 2^{11-r/6}<2^{-100}.
\]
Integrating in $F_0$ first gives $|I(u)|\le4/(1+|u|)$ since $VA'_0\ge.99^2/2$. Hence
the model $d^{-1}I(u)$ has $L^3$ norm below ten over all centers and the line, and the
change in the integral of cubes is below $2^{-90}$ by H\"older. Extending the model to
every reduced center and the whole line costs at most $2^{10}/T$ in the normalized
integral. Indeed the absolute integrals are bounded by $64\sum_d
d^{-2}\min(1,(d/T)^2)$ on the omitted region.

The resulting normalized main term factors as
\[
 \left(\sum_{d\ge1}d^{-3}\sum_{a\bmod d}^{*}e(-am/d)\right)
 \int_{\mathbb R} I(u)^3 e(-3u/2)\,du .
\]
The star restricts the inner sum to reduced residues. The first factor is real and
exceeds $1-\sum_{d\ge2}d^{-2}>.25$ by integral comparison. By Fourier inversion the
second is the density at $3/2$ of the sum of three independent products $A_0 A'_0$.
Conditional on $w=VV'\in[.98,1]$ a product has density
\[
 \frac4w \ln\min(4z/w,w/z)\quad (w/4\le z\le w).
\]
This follows by integrating $4/(wv)$ over $v\in[1/2,1]$ with $z/(wv)\in[1/2,1]$. It
exceeds one on $[.35,.65]$. Restrict the first two products to $[.47,.53]$. The
remaining argument lies in $[.35,.65]$, so the integral is at least $.06^2>.003$. This
exceeds the combined errors even after multiplication by $.25$,
proving \eqref{eq:ex-cubic}.

This positivity persists for $U_g$. The tail bounds just proved apply
unchanged outside $R\le2^{r/2}$. Inside, both squared integrals
with respect to $d\nu=N\,d\theta$ are at most $324r$. Indeed, fix the
product $W$ of all primes in $AA'$. For $d\le T=2^{r/2}$ the centers
$Wa/d$ are permuted within each denominator and separated by $T^{-2}$.
The image radii are at most $T/D_0^2$, with $2T^3<D_0^2$.
The Jacobian $N/W\le2D_0^2$, so Jensen and \eqref{eq:exE5} with $l=0$ give the
claim. The normalized integral of $|U_g^3-U^3|$ on this region is
therefore at most $48r^{-11}\cdot3\cdot324r<10^{-6}$.
Thus every target in the cubic argument is a sum of three products
of good factors.

\subsubsection{Two products outside a small exceptional set}
Keep the same rational centers and write $d\nu=N\,d\theta$,
which equals $du$ near each center.
Put $T=2^{.48r}$, $R=d(1+|u|)$ and
\[
 \mathcal C=\{R\le T\},\qquad
 \mathcal B=\{d\le T,\ |u|\le T\}.
\]
These regions lie in the disjoint arcs because $Q=X^{.4}>T$.
For the model $J(a/d+u/N)=I(u)/d$, equation \eqref{eq:exE4} gives
\[
 \|U-J\|_{L^2(\mathcal C,d\nu)}
 \le 2^{11}T^2/D_0\le2^{11-.04r}
\]
by the measure bound $2T^2$. We need one further estimate.
\begin{equation}\label{eq:exE10}
 \|U-U_g\|_{L^2(\mathcal B,d\nu)}\le 43 r^{-3/2}.
\end{equation}

To prove it let $f$ be the Fourier transform of the distribution
of $FF'$ restricted to the event that at least one factor is bad.
Write $E$ for the bad subset of $[D_0/2,D_0]$ and $\tau$ for the
divisor function. For restriction to the first factor alone, the
squared $\ell^2$ mass is at most
\[
 \frac{81}{D_0^4}\sum_{a\in E,\ b\le D_0}\tau(ab)
 \le\frac{81}{D_0^4}
 \bigg(|E|\sum_{a\le D_0}\tau(a)^2\bigg)^{1/2}
 \sum_{b\le D_0}\tau(b).
\]
Indeed each pair has at most $\tau(ab)$ partners and each filler
atom is at most $3/D_0$. Use $\tau^2\le\tau_4$ prime by prime,
where $\tau_4$ counts ordered factorizations into four factors,
and $\sum_{n\le D_0}\tau_k(n)\le D_0(1+\ln D_0)^{k-1}$ by harmonic
summation. Split the union into $F$ bad and
$F$ good with $F'$ bad. The second piece is dominated in mass
at every product value by the full restriction to $F'$ bad.
Using $1+\ln D_0<r$, the triangle inequality and Parseval give
\[
 D_0^2\int_0^1 |f(\alpha)|^2\,d\alpha
 \le324\sqrt 8\,r^{-3}.
\]
For any fixed product $W$ of all $2k$ primes, the centers
$Wa/d$ with $d\le T$ are permuted within each denominator.
They are separated by $1/T^2$. The image intervals have radii
at most $T/D_0^2$, so are disjoint since $2T^3<D_0^2$.
The change of variable $\alpha=W\theta$ costs $N/W\le2D_0^2$.
Apply Jensen to $U-U_g=\E_W f(W\theta)$ to prove \eqref{eq:exE10}.

\subsubsection{Central contribution}
On the rectangle $\mathcal B$ we have $\|J\|_2\le1.5\sqrt r$.
Indeed integration in the continuous filler gives
$|I(u)|\le\min(1,1.4/|u|)$, so its squared integral is at most
$5.6$, and $\sum_{d\le T}\varphi(d)/d^2\le1+\ln T$.
Thus the change from $J^2$ to $U_g^2$ on $\mathcal C$ in any
normalized Fourier coefficient is at most
\[
 \epsilon(3\sqrt r+\epsilon)<.04,\qquad
 \epsilon=2^{11-.04r}+43r^{-3/2}\ind_{r>3897}.
\]
Here we used \eqref{eq:exE10}, the coupling and Cauchy--Schwarz.

For each integer $m\in[N,1.05N]$ the normalized coefficient of
$J^2$ over $\mathcal B$ equals
\[
 \left(\sum_{d\le T}\frac{c_d(m)}{d^2}\right)
 \int_{-T}^T I(u)^2e(-mu/N)\,du ,
\]
where $c_d$ is the Ramanujan sum. The first factor is at least
$1/4$, since
\[
 \sum_{d\le T}\frac{c_d(m)}{d^2}
 =\sum_{\substack{a\mid m\\ a\le T}}\frac1a
       \sum_{l\le T/a}\frac{\mu(l)}{l^2},
 \qquad 1-\sum_{l\ge2} l^{-2}>1/4 .
\]
The second factor is at least $.25-4/T$ by Fourier inversion.
Indeed each product density exceeds one on $[.35,.65]$ by the density formula above,
and the overlap of this interval with its reflection about
$m/(2N)$ has length at least $.25$. The tail costs at most
$2(1.4)^2/T$. The rectangular coefficient is therefore above $.06$.

\subsubsection{Exceptional integers}
For $U_g$ we claim the fourth moment estimate
\begin{equation}\label{eq:exE11}
 \int_{(\mathbb R/\mathbb Z)\setminus\mathcal C}|U_g|^4\,d\nu
 \le 2^{58} t^{-20}.
\end{equation}
Off the rational arcs the bound above is at most
$162(1+\ln D_0)X^{-.206}<t^{-20}$ by squaring the pointwise
estimate and using \eqref{eq:exE5} with all primes. On the remaining arcs
use \eqref{eq:exE6} and two copies of \eqref{eq:exE3}. In the notation there,
$\log R_0=l>.48r-2$, so $\log D_0<5\log R_0$ still holds.
The sum is at most
\[
 \sum_{l>.48r-2}2^{40}(1+l)^2\,2^{-.666l}
 \le 3\cdot2^{40}(.5r)^2 2^{-.666(.48r-2)}
 \le 2^{57}t^{-20}.
\]
The ratio is below $2/3$. For the last comparison use
$r^2\le2^{16+.00718r}$ for $r\ge690$ and $r\ge64\log t$.

The corresponding fourth moment of $J$ on
$\mathcal B\setminus\mathcal C$ is at most $2^{12}/T^2$.
Indeed use $|I(u)|\le4/(1+|u|)$ and sum
$2\cdot4^4\sum_{d\le T} d^{-3}(d/T)^3$.
Consequently the function
\[
 L=U_g^2\ind_{\mathcal C^c}-J^2\ind_{\mathcal B\setminus\mathcal C}
\]
has squared $L^2(d\nu)$ norm at most $2^{60}t^{-20}$.
If $m$ is not a sum of two such products of good factors,
the full coefficient of $U_g^2$ vanishes. The central estimate then forces
$|\int L(\theta)e(-m\theta)\,d\nu|>.01$.
Bessel bounds the number of such $m$ by $10^4 N\,2^{60}t^{-20}$,
since the exponentials have squared norm $N$ under $d\nu$.
Summing the 16 intervals gives at most $2^s/s^{11}$ exceptions,
using $s\le 2.01t$ and $t>1900$.

Each of the two products uses $a=2(k+1)$ good factors. Their
bit lengths sum to at most $s+a$ in each product. The sum costs
$2w_{j-1}+1=w_j$, at excess at most
$\delta_{j-1}s+1.01a<\delta_j s$ since $a=2t/h<s/690$. The
cubic case has the same excess bound. Its cost is $3w_{j-1}+2$.
\end{proof}

\subsection{Three smooth summands}\label{sec:ex-smooth}
\begin{proof}[Proof of Theorem~\ref{thm:smooth}]
We apply \eqref{eq:ex-cubic} to the unrestricted sum $U$.
A single prime interval suffices because we can now allow a
larger integer factor $F$. We count the primes needed for
\eqref{eq:ex-factors} by an elementary argument.

Take $m=n\ge2^{3900}$, $N=2m/3$ and $X=\sqrt N=2^t$. Thus
$t>1900$. Set $r=\lceil64\log t\rceil$ and $P_0=2^r$.
We claim that $(P_0,2P_0]$ contains at least $P_0/(2r)$ primes.
First, $\prod_{p\le a}p\le4^a$ for positive integers $a$, by
induction. The case $a=1$ is immediate. For $a=2b$ the primes
in $(b,a]$ divide $\binom{2b}b\le 2^{2b}$. For $a=2b+1$ those
in $(b+1,a]$ divide $\binom{2b+1}b\le 2^{2b}$, since the two
central coefficients are equal.

Each prime contributes a power at most $2P_0$ to
$\binom{2P_0}{P_0}$, since each prime power contributes at most one
to the valuation in Legendre's formula. Primes above $\sqrt{2P_0}$
occur at most once, and those in $(2P_0/3,P_0]$ do not occur.
Writing $J$ for the count in question gives
\[
 \frac{4^{P_0}}{2P_0+1}\le\binom{2P_0}{P_0}
 \le (2P_0)^{\sqrt{2P_0}}4^{2P_0/3}(2P_0)^J.
\]
Taking binary logarithms gives the claim since
$(r+1)\sqrt{2P_0}+r+2<P_0/10$ for $r>690$.

Divide the prime interval into $\lceil100t/r\rceil$ equal parts.
One contains at least $P_0/(202t)$ primes. Let $b$ be its right
endpoint and set
\[
 k=\lfloor t/\log b\rfloor-1,\qquad
 D_0=X/b^k,\qquad A=F p_1\cdots p_k .
\]
Choose the primes independently and uniformly in that part, and
$F$ independently and uniformly among the integers of $[D_0/2,D_0]$.
Since $r+1\le t/2$, we have $k\ge1$. Also $kr\le t$,
$b\le D_0<b^2$ and $\prod_i(p_i/b)\ge1-kr/(100t)\ge.99$.

Thus \eqref{eq:ex-factors} holds with every $\beta_i=b$,
since $b^2\le4P_0^2$ and each prime has mass at most $202t/P_0$.
By \eqref{eq:ex-cubic}, $m$ is a sum of three positive products
$AA'$. Every factor is at most
\[
 (2P_0)^2=2^{2r+2}\le16t^{128}\le(\ln n)^{200},
\]
since $t=\ln(2n/3)/(2\ln2)<\ln n$. The same bound holds for
every prime divisor of each product.
\end{proof}

\subsection{Removing the excess}
\begin{proposition}\label{prop:exact}
Every positive integer of at most $b_3$ bits has exact cost at most
$2091$. The exact cost is at most $1677$ below $10^5$ bits, and
for $10^5\le s\le b_3$ at most $2^9\,2^s/s^{11}$ integers of $s$
bits fail this last bound.
\end{proposition}
\begin{proof}
For $1\le R\le b_3$ and odd $q$ there is an odd $B$ with
\begin{equation}\label{eq:exE7}
 B\equiv q\bmod 2^R,\qquad 0<B<2^{2R},\qquad
 \text{cost}\le w_3,\qquad \text{excess}\le R/25.
\end{equation}
For $R\le3900$ take the least positive representative exactly.
For larger $R$ at most $2^R/8$ positive integers below $2^R$ fail
to be good at level three. Indeed there is no failure at one bit,
and $\sum_{s=2}^R2^s/s^{11}<2^R/8$.
As $a$ runs through the odd residues, $q/a$ permutes the same set.
At most $2^R/4$ choices have a bad least positive representative
for $a$ or $q/a$. Take the product $B$ of two good representatives
from the remaining choices. Its excess is at most $.018R+1<R/25$.

Suppose an odd product $P$ already agrees with $q$ in $a$ low bits
and we want $d>a$ bits. If needed write the least positive residue
of $q/P$ modulo $2^d$ as $1+2^i u$ with $a\le i<d$ and $u$ odd.
Given a representative $U$ for $u$ on $d-i$ bits with excess at
most $i-1$, the factor $1+2^iU$ is exact at a cost two higher.
Multiplying it into $P$ costs only one extra unit of excess and
gives the desired agreement. Skip the factor if the residue is one.
If $U<2^{H(d-i)}$ for integer $H\ge1$, the factor is strictly
below $2^{i+H(d-i)}\le2^{a+H(d-a)}$.

Start at $P=1,a=1$ and take $d=\min(R,2a)$ repeatedly, using
\eqref{eq:exE7}. Its integral excess is at most $\lfloor a/25\rfloor\le i-1$.
As the starting values $a$ sum to less than $2R$, we obtain for
every $R\le b_3$ an odd representative below $2^{4R}$ of cost
$w_3+2$ and excess at most $\lceil\log R\rceil$.

Start afresh at $a=\min(R,3900)$ with the exact least positive
representative. Now take $d=\min(R,a+2^{a-1})$ repeatedly, using
the preceding paragraph. Its excess is at most
$\lceil\log(d-i)\rceil\le a-1$. Before truncation the endpoints
at least double. After two untruncated steps the endpoint is at
least $2^{2^{3899}-1}>2^{31990}+1$, so three steps suffice for
$R\le b_3$. Including the initial factor, the log size is below
$3900+2R+4(R-3900)$ when $R>3900$. We have proved
\begin{equation}\label{eq:exE9}
 P\equiv q\bmod 2^R,\quad 0<P<2^{6R},\quad
 \text{cost}\le w_3+4=835,\quad \text{excess}\le3.
\end{equation}

For any odd $q$ of $3900<v\le b_3$ bits take $R=\lfloor v/16\rfloor$
in \eqref{eq:exE9}. Then $P<q$ and $m=(q-P)/2^R$ has cost $3w_2+2$ at
excess at most $.009v<R-1$ by the cubic case. Double to length
$4(q-P)$ and insert around $8P$. This gives $8q$ at cost
$(3w_2+2)+835+1$. Even $q$ follow by doubling and smaller $q$
by the finite calculation. For an odd target $n=16q+y$ with
$1\le y<16$, insert $8q$ around $y$ if $q>0$. Since $y$ costs at
most seven, every input of at most $b_3$ bits has exact cost at most
\[
 G_3=(3w_2+2)+835+9=2091.
\]
For inputs of fewer than $10^5$ bits we can use the cubic case at
level one for $m$, since $10^5<b_1$. This replaces $3w_2+2$
by $3w_0+2$, giving exact cost at most $311+835+9<1677$.

For $10^5\le s\le b_3$ at most $2^9\,2^s/s^{11}$ integers of
$s$ bits fail to have exact cost at most
\begin{equation}\label{eq:exE12}
 w_3+835+11=1677.
\end{equation}
Write $z=16q+y$ with $q$ odd and $1\le y\le32$, choosing the
unique such $y$. Put $R=\lfloor s/16\rfloor$. For each odd
class modulo $2^R$ fix a single representative $P$ as in
\eqref{eq:exE9}. For the class of $q$ define $m=(q-P)/2^R$.
Since $2^{s-6}\le q<2^{s-4}$ and $P<2^{6R}$, this is positive
and has between $.9s$ and $s-R-4$ bits. If $m$ is good at level
three, its excess is below $R-1$, so insert $4(q-P)$ around
$8P$ and then $8q$ around $y$. The exact cost of $y$
is at most nine by binary expansion, including $32$ by doubling. This proves
\eqref{eq:exE12} except when $m$ is bad.
For fixed $y$ and fixed class of $q$ the map to $m$ is injective.
Allowing $2^R$ classes for an upper bound and summing over possible
bit lengths bounds the exceptions by
\[
 32\cdot 2^R\sum_{.9s\le v\le s-R-4}2^v/(.9s)^{11}
 \le 2^9\,2^s/s^{11},
\]
as claimed.
\end{proof}

\subsubsection{Larger bit lengths}
For $j\ge3$ put
\[
 b_{j+1}=2^{\lfloor b_j/130\rfloor},\qquad G_{j+1}=7G_j+8.
\]
We claim that $G_j$ suffices for exact lengths of at most $b_j$ bits.
Suppose this holds at level $j$. For $b_j<s\le b_{j+1}$ use the
cubic construction with all factors permitted. Each factor has at
most $65\log s\le b_j$ bits. Hence with $W=3G_j+2$ every input
of $v\le b_{j+1}$ bits costs at most $W$ with excess at most $v/50$,
using exact packets for $v\le b_j$.

Here is the low bit adjustment of \cite[Appendix~A]{YoungDensity}.
An odd $h$ of $v\le b_{j+1}$ bits can be realized with excess at most $\lceil\log
v\rceil$ and cost at most $2W+3$. Below 128 bits use binary expansion. Otherwise put
$R$ the greatest power of two at most $v/4$, so $v/8<R\le v/4$. Start with $P=1$. For
$a=1,2,4,\ldots,R/2$, choose $0\le d_a<2^a$ with $hP^{-1}\equiv1+2^a d_a\bmod 2^{2a}$
and replace $P$ by $P(1+2^a d_a)$. The invariant before the step is $P\equiv h\bmod
2^a$. For $d_a>0$ the preceding bound supplies excess below $a$, so double up to
length $2^{a-1}d_a$ and insert around one. Thus each factor is exact at cost at most
$W+2$. Their product costs at most $W+2$ with excess $e\le\log R$ and has $\log
P<2R<v-1$, so $P<h$. The integer $(h-P)/2^R$ has excess at most $v/50<R-1$. Realize it
at excess $e+R-1$ and insert around $2^eP$, giving $2^e h$ as claimed.

Now take an odd $n$ of $b_{j}<s\le b_{j+1}$ bits. Put $b=n\bmod 2^{1+\lceil\log
s\rceil}$. This is positive and has at most $b_{j}$ bits. If $n>b$, write $n-b=2^a h$
with $h$ odd. Since $a-1\ge\lceil\log s\rceil$, the previous paragraph gives length
$2^{a-1}h$. Insert around the exact packet for $b$ to get $n$ at cost at most
$2W+4+G_j=G_{j+1}$. Double for even targets. This proves the induction.

\subsection{Scales for the count}
From here to the end of the section logarithms are natural unless
marked otherwise. Fix $x\ge\tower{1769}$ and $x/2000\le y\le x$.
Put $H_y=\log\log y$, $\rho=\log_2 H_y$ and
$s_y=\lceil\log_2(100y)\rceil$. Then $\rho>1767$.
For each of the following primes set $Z=y/(1088p)$ and
$Y=\exp(\sqrt{\log Z})$. We require
\[
 \exp(10\sqrt{\log y})\le p\le y^{1/10},\qquad
 p\equiv1\bmod M.
\]
Let $\Delta$ be the least dyadic integer at least $\sqrt{\log Z}$.
Here $Z\ge y^{.89}$ and $\log\log Y>10^{12}$.

If $s_y\le b_3$ take $M=2^{1677}$ and keep only primes for which
$(p-1)/M$ has exact cost at most $1677$. Every other required packet
length is covered by cost $G_3=2091$. If $s_y>b_3$, let $j$ be least
with $s_y\le b_j$. Then $G_j\le.98\rho$. Indeed
$\log_2\log_2 s_y\le1+\rho$ since $s_y\le2\ln y$.
For $j=4$ we have $\rho>31990-1$ and $G_4=14645$.
Thereafter $\log_2\log_2 b_j-1\ge\log_2 b_{j-1}-10$
exceeds eight times $\log_2\log_2 b_{j-1}-1$, whereas
$G_{j+1}<8G_j$. In this case use the least dyadic $M\ge H_y^{.98}$
and keep all primes in the progression.

In either case $H(p-1)$ follows by conversion at the indicated cost.
All other required lengths are below $100y$ and their packet widths
are bounded by $K=\max(2^{2091},H_y^{.98})$. In particular
$K<2\Delta$ and $48Y^2K<8p$, since
$\log(6K)<8\sqrt{\log y}$. This supplies both the dyadic width at
weight $8n$ and $H(n-u)$ whenever $2\Delta\mid n-u$.

\subsubsection{Primes in progressions}
For $V\ge\exp(10^{12})$, $4\le k\le5\sqrt{\log V}$ and any reduced
class modulo $k$, Theorem~\ref{thm:bmor} gives at least
$.99V/(\varphi(k)\log V)$ primes in $(V,2V]$. Indeed the endpoint
threshold holds since $.03\sqrt{k}(\log k)^3<\log V$ in this range.
Subtracting the estimates costs at most $3V/(160\log V)$ in
logarithmic weight, then divide by $\log(2V)$. This covers
$V=Z/Y$, $k=2\Delta$, and every full dyadic interval in the range
of $p$ with $k=M$.

In the case $s_y\le b_3$ let $V=2^i$ and $s=1+\log_2(V/M)$.
The integers $(p-1)/M$ in this block have $s$ bits with
$10^5\le s\le b_3$ and $\ln V<2s$. By \eqref{eq:exE12} the number discarded
is at most $2^{10}V/(Ms^{11})<.001V/(M\ln V)$.
Thus in both cases each full block contributes at least
$.49/(Mi\ln2)$ to $S=\sum_p1/p$. Summing $1/i$ from the first
allowed power to the last full block gives at least $.4H_y$ by
integral comparison, since the endpoints are within two of
$10\sqrt{\ln y}/\ln2$ and $.1\ln y/\ln2$. Hence
\[
 S\ge .1H_y/M>10^{26} .
\]
For $s_y\le b_3$ use $H_y/M>2^{1767-1677}=2^{90}$.
Otherwise $\rho>31989$ gives $.05 H_y^{.02}>10^{26}$.
The size of $S$ enters only in the final variance estimate.

\subsection{Three simultaneous primes}\label{sec:ex-primes}
Put $l=\log Y$, so $\log l\ge10^{12}$. We show that at least $2.20Y^2/l^3$ pairs of
odd integers $u\in[Y,2Y],v\in[2Y,3Y]$ give three primes $2u-1,2v-1,2u+4v-1$. Write
$a=2u-1$, $b=2v-1$ and $c=a+2b+2$. For
$I_1=[2Y-1,4Y-1]$, $I_2=[4Y-1,6Y-1]$ put
\[
 A_j(\alpha)=\sum_{\substack{p\in I_j\\p\equiv1\bmod4}}
             (\log p)e(\alpha p),\qquad
 C(\alpha)=\sum_p (\log p)w(p)e(\alpha p),
\]
where $A=A_1$, $B=A_2$ and, with $\eta$ as in Theorem~\ref{thm:helf},
\[
 w(t)=\frac{\eta(t/(16Y))+\eta(t/(32Y))}{4\log2}.
\]
The weight is supported in $[4Y,32Y]$, lies between zero and one and equals one on
$[8Y,16Y]$. Thus the weighted count is precisely
\[
 \int_0^1 A(\alpha)B(2\alpha) C(-\alpha)e(2\alpha)\,d\alpha .
\]
For $T\ge1$ write $\mathcal A(T)$ for the union about reduced fractions with
denominator at most $T$ of arcs of radius $T/Y$. Set $R=l^{.02}, P=l^{30}$.

\subsubsection{The central arcs}
The arcs in $\mathcal A(P)$ are disjoint since $2P^3<Y$.
Write $\alpha=h/d+\beta\in\mathcal A(R)$ and $m=[4,d]$. Put
\[
 b_d(h)=\frac1{\varphi(m)}
 \sum_{\substack{v\bmod m\\(v,m)=1\\v\equiv1\bmod4}}e(hv/d),
 \qquad
 \gamma_d(h)=\frac1{\varphi(m)}
 \sum_{\substack{v\bmod m\\(v,m)=1}}e(hv/d).
\]
Replace the three sums $A(\alpha),B(2\alpha),C(-\alpha)$ in order by
\[
 b_d(h)\int_{I_1} e(\beta v)\,dv,\qquad
 b_d(2h)\int_{I_2}e(2\beta v)\,dv,\qquad
 \gamma_d(-h)\int_{\mathbb R}w(v)e(-\beta v)\,dv .
\]
Each replacement costs at most $10^6YR^2/l$.
Indeed Theorem~\ref{thm:bmor} bounds the error per progression in the weighted prime
count at any endpoint by $32Y/l$, since $[4,d]\le4R$ and $\log
Y>0.03\sqrt{4R}\log^3(4R)$. The oscillation is at most $64Y/l$ per class and the
variation plus endpoints in partial summation is below $200R$. Each sum and
replacement is bounded by $100Y$ by Theorem~\ref{thm:bmor} at modulus four. The total
error over length at most $4R^3/Y$ is below $.001Y^2$.

For $4\mid d$ we have $\gamma_d(-h)=\mu(d)/\varphi(d)=0$.
For odd $d$, the three coefficients are
$\mu(d)/\varphi(d)$ times $1/2,1/2,1$ by the Chinese remainder
theorem. For $d=2k$ with $k$ odd, they are $\mu(k)/\varphi(k)$
times $-1/2,1/2,-1$ since $h$ and the units $v$ are odd.
Summing the remaining phase $e(2h/d)$ over reduced $h$ gives
$\mu(k)$ for both $d=k$ and $d=2k$. Each of these denominators
therefore contributes the coefficient $\mu(k)^4/(4\varphi(k)^3)$.
All coefficients are nonnegative, and $d=1,2,3,6$ alone give $9/16$.
All arcs have the same continuous integral. Fourier inversion gives $4Y^2$ on
extending $\beta$ to the line, because $w(a+2b+2)=1$ on the box. The omitted tail is
at most $10Y^2/R^2$. Indeed the two interval
transforms are bounded by $1/(\pi|\beta|)$ and $1/(2\pi|\beta|)$,
and variation two gives $1/(\pi|\beta|)$ for the transform of $w$.
Integrate their product over $|\beta|>R/Y$. The central contribution therefore exceeds $2.248Y^2$.

\subsubsection{Outside the central arcs}
For $T=R,P$ we have
\[
 \sup_{\alpha\notin\mathcal A(T)}|C(-\alpha)|\le 10^8 Y T^{-1/5}.
\]
For $z=16Y,32Y$ take a Dirichlet approximation
$-2\alpha=h/q+\delta/z$ as in Theorem~\ref{thm:helf}. Its parameter
$t=q\max(2,|\delta|/4)$ exceeds $T/2$. Otherwise $2q\le T$ and
$|\alpha+h/(2q)|\le T/(qz)$ would place $\alpha$ in $\mathcal A(T)$.
For $q\le z^{1/3}/6$ use $\ln^2(4t)t^{-.05}<300$ for $t\ge1$,
whose left side is maximal at $\ln(4t)=40$.

For $q>z^{1/3}/6$ the second case gives $|S|/z\le z^{-1/8}$
since $\ln z\ge l>4000$.
Removing higher prime powers costs at most $10\sqrt z\ln^2 z$
before division, by summing over exponents $2\le j\le\log_2 z$.
As $T\le l^{30}$, each resulting prime sum is at most
$3.5\cdot10^5 zT^{-1/5}$. Adding the two bounds and dividing by
$4\ln2$ proves the asserted estimate for $C$.

By Parseval the full squared norms of $A(\alpha),B(2\alpha)$ are each at most $100Yl$
(Theorem~\ref{thm:bmor} modulo four). Thus outside $\mathcal A(P)$ the integral in
absolute value is below $.001Y^2$. In the intervening region we use the following
sharper estimate for each $F\in\{A,B\}$.
\[
 \int_{\mathcal A(2P)} |F(\alpha)|^2d\alpha
 \le 10^5 Y(1+\log(2P))^3.
\]
This also bounds the integral of $|B(2\alpha)|^2$ on $\mathcal A(P)$ by changing
variables on the circle. Cauchy--Schwarz and the preceding supremum at $T=R$ then
bound the intervening contribution by $.001Y^2$. Removing the logarithmic weights
costs at most $(l+\log32)^3$, proving the claim.

\subsubsection{Proof of the sharper estimate}
Translate the arcs by every reduced $a/r$ for squarefree $r\le Y^{1/5}$ with all prime
factors greater than $2P$, including $r=1$. All translated intervals are disjoint on
the circle. The denominator of a translated center splits uniquely into the old
denominator and $r$, and the center determines both fractions modulo one. The spacing
is at least $(2PY^{1/5})^{-2}$. Since the primes in the sums exceed $r$, summing the
translates of $F$ over $a$ gives $\mu(r)F$ by the Ramanujan sum. Cauchy--Schwarz
therefore saves the factor $\sum_r 1/\varphi(r)$ against Parseval.
Grouping the harmonic sum up to $Y^{1/5}$ by the radical of its part supported above
$2P$ shows this factor is at least
\[
 \frac{l}{5}\prod_{p\le 2P}(1-1/p)\ge
 \frac{l}{5(1+\log(2P))^3}.
\]
Indeed with $s=1+1/\log(2P)$ we have
\[
 \log\prod_{p\le 2P}(1-1/p)^{-1}\le\ee\sum_{p\le 2P}p^{-s}+1
 \le\ee\log(1+\log(2P))+1,
\]
using $\sum_{n\ge2}1/(n(n-1))=1$. This is below $3\log(1+\log(2P))$.

\subsection{Counting the intermediate integers}\label{sec:ex-moments}
For each pair $(u,v)$ just counted put $L=u+2v$. Take primes
$q\in(Z/Y,2Z/Y]$ with $q\equiv2uL^{-1}-1\pmod{2\Delta}$.
Since $L$ is odd, the inverse exists and the class is reduced.
Let $T(n)$ count the resulting triples with $n=qL+2v$. Then
$5Z\le n\le17Z$ and $n-u=(q+1)L-2u$ is divisible by $2\Delta$.
With $A=ZY/(\Delta\log Z\,(\log Y)^3)$ we claim
\begin{equation}\label{eq:ex-moments}
 \sum_n T(n)\ge2.15 A,\qquad
 \sum_n T(n)^2\le34\,000\,000 A^2/Z .
\end{equation}
By the progression estimate each pair has at least
$.99 Z/(Y\Delta\log Z)$ choices of $q$ since
$\varphi(2\Delta)=\Delta$. Multiplying by the pair count in
Section~\ref{sec:ex-primes} gives the first bound as $2.20\cdot.99>2.15$.
The second bound requires upper estimates for simultaneous primes.

\subsubsection{An explicit sieve bound}
Put $f_p=p/(p-1)$ and $F(k)=\prod_{p\mid k,\ p\ge5}f_p$ for $k\ne0$. Use $j=1,2$
linear forms with $K$ as in Theorem~\ref{thm:sieves} (slope for one form, product of
slopes and determinant for two). On an interval of length $M$ with $\log M\ge10^8$
count only simultaneous prime values exceeding $\sqrt M$. The count is at most
\begin{equation}\label{eq:exB1}
 c_j\frac{M}{(\log M)^j} F(K)^j.
\end{equation}
Here $c_1=6.1$ and $c_2=73$. To see this, sieve at primes $p\ge5$ not dividing $K$ up
to $Q=\sqrt M/\log M$. There are $j$ excluded classes. Theorem~\ref{thm:als} gives
numerator $M+2+10Q^2\log(2Q)$ and denominator
\[
 J=\sum_{\substack{d\le Q\ {\rm squarefree}\\(d,6K)=1}}\prod_{p\mid d}\frac{j}{p-j}.
\]
To bound $J$, start with the sum of $1/(a_1\cdots a_j)$ over positive tuples of
product at most $Q$. It is at least $(\log Q)^j/j!$ by integration over the same
region in $[1,\infty)^j$ and rounding down. Removing prime factors of $6K$ from the
entries costs at most $\prod_{p\mid6K}f_p^j=3^jF(K)^j$, by summing their parts without
a cutoff. Group the remaining tuples by the radical of their product. For a prime in
the radical the unrestricted local weight is $f_p^j-1\le j/(p-j)$. Thus the restricted
harmonic sum is at most $J$, proving \eqref{eq:exB1} since $\log Q\ge.4999\log M$ and
the numerator is at most $1.0001M$.

\subsubsection{Weighted progressions}
For an interval of length $B=Y$ or $2Y$, with $|x|,|z|\le 30Y$, take $x$ in one class
modulo $m\le Y^{0.015}$. Require all $j$ prime values to be at least $Y/2$. For
$(j,r)=(2,6),(1,2),(2,0)$ the bound used below is
\begin{equation}\label{eq:exB2}
 \sum_x F(x-z)^r
 \le C_j E_{jr}\frac{B}{m(\log Y)^j}F(K)^j F(m)^{j+r},
 \quad C_1=7,\quad C_2=80,
\end{equation}
where for $r=0$ the weight is one everywhere, for $r>0$ we omit $x=z$, and
\[
 E_{jr}=\prod_{p\ge5}\left(1+\frac{(f_p^r-1)f_p^j}{p}\right).
\]
Expand the weight over squarefree divisors $e$ of $x-z$ with primes at least five,
using coefficients $\prod_{p\mid e}(f_p^r-1)$. For $e>Y^{0.01}$ the contribution per
point is at most $Y^{-0.01}(1+c_r)^{\omega(|x-z|)}\le Y^{-.009}$, since $f_p^r-1\le
c_r/p$. Here $\omega$ counts distinct prime factors. Indeed $p(f_p^6-1)<99$ for
$p\ge5$. For $0<|k|\le Y^{10}$,
$100^{\omega(|k|)}\le Y^{.001}$ by counting at most $2^{200000}$
primes below $2^{200000}$ and at most $10\log_2 Y/200000$ above.
There are at most $2B/m$ candidates.

For smaller $e$ the combined step is $\ell=[m,e]$ if compatible. Apply \eqref{eq:exB1}
to the progression index with $M=B/\ell$, so $\log M\ge0.97\log Y$ and $\sqrt M<Y/2$.
The new $F(K)$ is at most $F(K)F(m)\prod_{p\mid e,\ p\nmid m} f_p$. Using
$m/\ell=(m,e)/e$ gives factor $f_p^r$ on primes dividing $m$ and the factors of
$E_{jr}$ elsewhere. Now $6.1/.97<6.4$ and $73/.97^2<78$, leaving room for the tail.

The second moment also involves the sum over odd common divisors
\[
 H_0=\sum_{\substack{h\ge1\\h\ {\rm odd}}}\frac{F(h)^{16}}{h^2}
 =\frac98\prod_{p\ge5}\left(1+\frac{f_p^{16}}{p^2-1}\right).
\]
The factor $9/8$ comes from the powers of three. We use
\begin{equation}\label{eq:ex-euler}
 E_{26}<3.2,\qquad E_{12}<1.31,\qquad H_0<4 .
\end{equation}
For a finite check multiply over $5\le p\le1000$ using rational
arithmetic, including $9/8$ in the last product. Above $1000$ each
factor is at most $1+k/p^2$ with $k=7,3,2$, respectively, since
$f_p^r-1\le rf_p^{r+1}/p$. Hence each tail is at most
$\exp(k/1000)\le(1-k/1000)^{-1}$. Multiplying the finite products
by these last rational bounds gives values below $3.172$, $1.303$
and $3.811$, respectively.

\subsubsection{Second moment}
For two triples with the same $n$, $v=v'$ forces $q=q'$ and $L=L'$
by unique factorization, since $q,q'>8Y$. This costs at most
$20ZY<A^2/Z$. Otherwise $h=(L,L')$ is odd.
We have $h\mid v-v'$ and $u\equiv u'\pmod{2\Delta}$, since
$n-u,n-u'$ are multiples of $2\Delta$. Hence
$u\equiv u'\pmod{2h\Delta}$. The two progressions for $n$ have
steps $2\Delta L,2\Delta L'$, so their intersection, if nonempty,
has step $2\Delta LL'/h$. The prime forms $q,q'$ in the progression
index have slopes $2\Delta L'/h,2\Delta L/h$ and determinant of
absolute value $4\Delta|v-v'|/h$.
On $[5Z,17Z]$ its index interval has length $M=6Zh/(\Delta LL')$, with $\log
M\ge.99\log Z$. Both primes exceed $\sqrt M$. By \eqref{eq:exB1} and $73/.99^2<80$ the
count is at most
\[
 \frac{80\cdot 6Zh}{25\Delta Y^2(\log Z)^2}
 F(L)^2 F(L')^2 F(v-v')^2.
\]
Here $L,L'\ge5Y$. For $h>Y^{.01}$ use the unsplit weight
$F(K)^2\le F(LL'(v-v'))^2\le Y^{.001}$.
There are at most $10^5Y^4/h^3$ quadruples for each $h\le8Y$ by
counting $L,L'$ divisible by $h$ and $u,u'$ congruent modulo $h$.
Thus the weighted total including $h$ is at most
$2\cdot10^5Y^{4-.009}$. Its contribution is below $A^2/Z$ since
$4\cdot10^6\Delta(\log Y)^6<Y^{.009}$.

For smaller $h$, relax equality of the gcd to divisibility. Bound the weight by the
average of $F(L)^6,F(L')^6,F(v-v')^6$. For fixed $u,u'$ sum over $L,L'$ in their
respective intervals of length $2Y$, each an odd multiple of $h$. Their forms are
$2L-1,L-u-1$ and the primed versions. Thus $F(K)=F(2u+1)$ on the first side. Apply
\eqref{eq:exB2} with $m=2h$, once weighted and once unweighted. For the difference
term first fix $L'$ and use $z=L'+u-u'$ since $L-z=2(v-v')$. Each of the three sums is
at most
\[
 \frac{80^2 E_{26}Y^2}{h^2(\log Y)^4} F(h)^{10} F(2u+1)^2 F(2u'+1)^2.
\]
There are $h\Delta$ odd common classes for $u,u'$ modulo $2h\Delta$. In each class use
\eqref{eq:exB2} twice with $x=2u+1$, form $x-2$, $z=0$, $B=2Y$ and $m=4h\Delta$. Here
$4h\Delta\le Y^{.015}$. This contributes at most
\[
 h\Delta\left(\frac{7 E_{12}Y}{2h\Delta\log Y} F(h)^3\right)^2.
\]
Combining these estimates, retaining the factor $h$ from the large
primes and using \eqref{eq:ex-euler}, gives
\[
 \sum T(n)^2\le
 \left(\frac{80\cdot6}{25}\frac{80^2\,7^2}{4} E_{26}E_{12}^2 H_0+2\right)
 \frac{A^2}{Z}
 \le 34{,}000{,}000\frac{A^2}{Z}.
\]

\subsection{Distinct orders}
By Cauchy--Schwarz and \eqref{eq:ex-moments}, each retained $p$
gives at least $2.15^2 Z/34\,000\,000$ distinct odd $n$.
Each supplies $R(8n,b)$ with $b=8[u,v]\le48Y^2$
by Theorem~\ref{thm:young}. The packet for $4n$ supplies a dyadic
width at most $K$. Since $H(p-1)$ gives $H(8p)$,
\eqref{eq:combine} yields $H(64pn)$.
Let $A_m$ count representations $m=pn$ using these distinct $n$
for each retained $p$, and let $W_m$ count the retained primes
dividing $m$. Thus $A_m\le W_m$. For $N=\lfloor y/64\rfloor$,
\[
 \sum_{m\le N} A_m\ge \frac{2.15^2 yS}{34{,}000{,}000\cdot1088},
 \quad \sum_{m\le N}(W_m-S)^2\le NS+2Sy^{.1}\le yS.
\]
Indeed $\sum W_m\ge NS-\#\{p\}$ and $\sum W_m^2\le N(S^2+S)$ by counting multiples of
individual primes and of pairs. If $R$ is the support of $A_m$, then $\sum
A_m\le\sum_{m\in R}W_m\le S|R|+\sqrt{NyS}$ by Cauchy--Schwarz. Thus the support size
is at least
\[
 y\left(\frac{2.15^2}{34\,000\,000\cdot1088}-5\cdot10^{-12}\right)
\]
since $S^{-1/2}<5\cdot10^{-12}$. Each member gives an order
$64m\in[5y/17,y]$ with $m$ odd. Take $y=x(.29)^i/2^j$,
$0\le i<4$, $0\le j<6$, and double $j$ times. The intervals for
distinct $i$ are disjoint since $.29<5/17$, and distinct $j$ give
different valuations. Thus
\begin{align*}
 \frac{D(x)}x&\ge
 \left(\frac{2.15^2}{34\,000\,000\cdot1088}-5\cdot10^{-12}\right)
 \sum_{i=0}^3\sum_{j=0}^5\frac{.29^i}{2^j}
 \\
 &>3.30\cdot10^{-10}>\frac1{3\,264\,000\,000}.
\end{align*}
For $1\le x<\tower{1769}$ put $z=\lfloor x/2^{1677}\rfloor$.
If $z>0$ it has $R\le b_3$ bits. By Proposition~\ref{prop:exact}
at most $2^R/8$ lengths below $2^R$ fail to have exact cost
at most $1677$, since $2^9/s^{11}<1/16$ for $s\ge10^5$.
As $z\ge2^{R-1}$, at least $z/2$ lengths $n\le z$ therefore
give distinct orders $2^{1677}n$. Including order one we get
$D(x)\ge 1+z/2>x/2^{1678}$, also when $z=0$.
The large-$x$ estimate covers the remaining range and completes
the proof of Theorem~\ref{thm:explicit}.
\endgroup

%% file: sections/obstructions.tex
\section{Restrictions on complementary sequences}\label{sec:obstructions}
\begingroup
\setlength{\emergencystretch}{1.5em}

One way to seek a fixed number of doublings would be to construct
packets of bounded width for prescribed lengths. Already one row of
such a packet imposes a condition at every lag. Call a word
$y_0,\ldots,y_{n-1}$ of real unit vectors \emph{complementary} if
\[
 \sum_{t=d}^{n-1}\langle y_t,y_{t-d}\rangle=0
 \qquad(1\le d<n).
\]
The coefficient rows at any fixed index of a packet, divided by
$\sqrt2$, form such a word by the polynomial Gram identity.
Another example is given by the columns of a complementary family
of $r$ sign sequences, divided by $\sqrt r$. In both cases evaluation
at one gives $\|\sum_t y_t\|^2=n$.

Base sequences give examples with four sign rows.
A quadruple $(A,B,C,D)$ in $\mathrm{BS}(m+1,m)$
has lengths $m+1,m+1,m,m$ and zero summed aperiodic correlation
at every positive lag. Concatenating rows as
\[
 (A,C),\quad (A,-C),\quad (B,D),\quad (B,-D)
\]
gives a complementary family of length $2m+1$. The cross terms
cancel in pairs and each original correlation occurs twice.
Existence of these base sequences for all $1\le m\le38$ was
established in \cite[Proposition~2.1]{Djokovic}.

We give three restrictions on how these words can be produced.
They concern a common source word, finite systems of rules, and
multiplication by a square polynomial matrix, respectively.
Section~\ref{sec:periodic} describes a search in which correlations
need vanish only after cyclic substitution.

\subsection{Prefixes of one word}
\begin{theorem}
Let $y$ be a finite or infinite word of unit vectors in $\mathbb R^r$.
For $X\ge1$, at most $3r(1+\lfloor\log_2 X\rfloor)$ of its nonempty
prefixes of length at most $X$ are complementary.
\end{theorem}
\begin{proof}
Call the empty prefix good and call any other prefix good if it is
complementary. For consecutive good lengths
$a<b$ put $l=b-a$, $F(z)=\sum_t y_t z^t$, and
$B_{a,b}(z)=\sum_{t=a}^{b-1}y_t z^{b-1-t}$.
Use the bilinear dot product of formal power series, without
inverting $z$. For $0\le d<b$ the coefficient of degree $b-1-d$
in $B_{a,b}\cdot F$ is
\[
 \sum_{a\le t<b,\ t\ge d}\langle y_t,y_{t-d}\rangle.
\]
For $0<d<b$ this is zero by subtraction of the two prefix correlations.
For $d=0$ it is $l$. Thus the first nonzero coefficient is at $b-1$.

Fix a power of two $D$ and keep the gaps $D\le l<2D$.
For every such gap take the $D$ vectors $z^j B_{a,b}$ with $0\le j<D$.
Their dot products with $F$ have different initial degrees because the
selected right endpoints are separated by at least $D$. These vectors
are therefore linearly independent. Their degrees are at most $3D-3$,
so there are at most $r(3D-2)$ of them. Divide by $D$ and sum over the
dyadic classes.
\end{proof}

\subsection{Finite systems of rules}
The next argument uses only the identity relating length to the sum
of the letters. We allow different dimensions and different quadratic
polynomials in different states.

A state $s$ carries a vector $x\in\mathbb R^{d_s}$ and a length
$n\in\mathbb Z_{\ge 0}$ satisfying $h_s(x)=n$. Here $h_s$ is a fixed
quadratic polynomial bounded below on $\mathbb R^{d_s}$, for example
$h_s(x)=\|x\|^2$.
There are finitely many states, finitely many seeds and finitely
many rules. A rule takes an arbitrary independent choice of one
reachable object from each listed input state, with repetition
of a state allowed. The rule returns an object in a specified state
with vector and length
\[
 x'=F(x_1,\ldots,x_j),\qquad n'=T(n_1,\ldots,n_j).
\]
Both maps must be affine in each argument separately with the others
fixed. In particular multilinear products and additive rules are
permitted. The identity $h_s(x)=n$ must hold on all reachable objects.
The reachable sets are generated by finite derivations from the seeds.

\begin{theorem}
The number of distinct reachable lengths at most $X$ is
$O_\epsilon(X^\epsilon)$ for every
$\epsilon>0$. In particular these lengths cannot form an additive
basis of finite order.
\end{theorem}

\begin{proof}
We reduce the rules to positive slopes, find a common choice of
origin for the length maps around each cycle, and then count products.

\smallskip\noindent\emph{Reduction of the rules.}
Delete empty states and rules that use them. For each state of bounded
length, fix one reachable vector for each of its finitely many lengths.
Substitute all such choices in the rules where the state occurs as an
input and set the state aside. This preserves lengths since future
output lengths depend only on the states and lengths of their inputs.

For each remaining state $s$ let $l_s$ be its minimum reachable length.
Write the length map of each remaining rule in terms of the deviations
$u_i=n_i-l_{s_i}$, so that
\[
 T=\sum_{J\subseteq\{1,\ldots,j\}} c_J\prod_{i\in J}u_i.
\]
Each $c_J$ is nonnegative. Indeed, set the variables outside $J$ to
zero and let the variables in $J$ tend independently to infinity
along reachable lengths. Dividing by their product gives $c_J$ in
the limit, and the output is nonnegative.

Replace each rule by finitely many rules according to which input
positions attain their state minimum. At those positions substitute a
fixed reachable representative of length $l_{s_i}$, setting $u_i=0$.
The other positions now range over the lengths strictly above their
state minima. If the resulting length map is constant, keep one
reachable output as a seed unless its length is the output minimum,
which we have already set aside. Otherwise fix a reachable
representative above the minimum at each unused position.

For example, take a scalar state with seeds $0,1$ and a rule
$x\mapsto2x$ of length $4n-3$. Measure both scalars and pairs by
$h(x)=1+\|x\|^2$. Consider a rule from three scalars to a pair,
\[
 (x,y,z)\longmapsto(x,xyz),\qquad
 T=1+(n_1-1)\bigl(1+(n_2-1)(n_3-1)\bigr).
\]
At $n_1=1$ the output has minimum length one. In the case
$n_1,n_3>1$ and $n_2=1$ we have $y=0$. The third input drops
out, so we may fix $z=1$ and keep the unary rule
\[
 x\longmapsto(x,0),\qquad T=n_1 .
\]

Every remaining variable occurs in a monomial with positive
coefficient. Since all remaining deviations are at least one, the
slope in each variable is bounded below by a positive constant.
The constant term is the length obtained with all inputs at their
minima. Thus a nonconstant rule always returns a length strictly
above its output minimum. Every new derivation gives an original
reachable object. Conversely, induction on original derivations
recovers every original length, counting the bounded states and
the minima separately. The remaining states are all unbounded.

\smallskip\noindent\emph{Centers for the length maps.}
Draw an edge from each input state to the output state of its rule.
Freezing the other inputs to any reachable objects gives a unary
affine map on vectors and an affine map $T_e(n)=q_en+c_e$ on lengths,
with $q_e>0$. Treat all such choices as edges.
We claim that in each strongly connected component there are real
numbers $\mu_s$ with
\[
 T_e(\mu_s)=\mu_t\qquad\text{for every internal edge }e:s\to t.
\]

Fix a base state $s$ and let $X_s$ be its reachable vectors.
Choose a closed path $P$ at $s$ minimizing
$\dim\operatorname{aff}(P(X_s))$ over all closed paths, including
the identity. Write $Y=P(X_s)$ and $H=\operatorname{aff}(Y)$, using
paths also for their vector maps.
For any closed path $Q$ at $s$, the map $G=P\circ Q$ takes $Y$ into
$Y$ and restricts to an affine bijection of $H$.
Indeed, $G(H)\subset H$ and $G(Y)=(P\circ Q\circ P)(X_s)$ has affine
dimension at least $\dim H$ by minimality.

Let $I$ be the finite dimensional space of real polynomials of degree
at most two on $H$ vanishing on $Y$, and let $V\subseteq H$ be their
common zero set. Pullback by $G$ takes $I$ into $I$ and is injective,
so it is onto. Therefore $G(V)=V$. The identity
$h_s(G(v))=T_G(h_s(v))$ holds on $Y$ and hence on $V$ since its
difference belongs to $I$. The set $V$ is nonempty. Put
$\mu_s=\inf_{v\in V}h_s(v)$, which is finite. Since $T_G$ is increasing
and affine, $T_G(\mu_s)=\mu_s$. Taking $Q$ first to be the identity and then
arbitrary gives
\[
 T_P(\mu_s)=\mu_s=T_P(T_Q(\mu_s)).
\]
The map $T_P$ is injective. Thus every closed path fixes $\mu_s$.
Transport it to any other state in this component by any internal
path. A return path and its injectivity show independence of the path,
proving the claim.

\smallskip\noindent\emph{Counting products.}
We induct over the components in dependency order. Fix a rule
ending at $t$ in the current component, with internal inputs indexed
by $J$ and external lengths denoted by $y$. If $J\ne\varnothing$ then
\[
 T-\mu_t=A(y)\prod_{i\in J}(n_i-\mu_{s_i}).
\]
Indeed, freezing all but input $i$ gives the value $\mu_t$ at
$n_i=\mu_{s_i}$. The remaining internal lengths range over independent
infinite sets, so this is a polynomial identity in those variables.
Each indicated linear factor divides the difference, which has degree
at most one in each variable. For reachable $y$, $A(y)>0$ by the positive
slope in one internal variable after choosing the others large.
Fix all internal lengths at reachable values above their centers.
On this fixed choice, varying just the largest external input
from its least value increases $T$ at a rate bounded below. Since
the other inputs give nonnegative output at that least value,
division by the fixed positive product gives
$A(y)\ge c\max y-C$ for constants $c>0,C$, if external inputs occur.

For the states of this component set
\[
 m_s=\min\{|n-\mu_s|: n\text{ reachable in }s,\ n\ne\mu_s\},
 \qquad z_s(n)=|n-\mu_s|/m_s.
\]
The set in the minimum is nonempty, and integrality of the lengths
makes its least element positive.
A recursive rule now reads
\[
 z_t=B(y)\prod_{i\in J} z_{s_i},\qquad
 B(y)=A(y)\frac{\prod_{i\in J}m_{s_i}}{m_t}\ge 1.
\]
The inequality follows by choosing every internal input to have
normalized value one. The output is nonzero after normalization.
A rule with no internal inputs contributes the single factor
$|T(y)-\mu_t|/m_t$, which is either zero or at least one,
and is also bounded below by $c'\max y-C'$ when inputs occur.
Seeds give finitely many further factors.

It follows by induction on the derivation that every nonzero normalized
length in this component is a product of the positive factors just
listed. The set $D$ of such individual factors has
$\#(D\cap[1,X])=O_\epsilon(X^\epsilon)$ for every $\epsilon>0$.
Indeed each external length is $O(X+1)$ for factors up to $X$, and
for a rule with $h>0$ external inputs apply the inductive
hypothesis to each with exponent $\epsilon/h$.
There are only finitely many rules before freezing external choices.
Discard the factor one. For every $\sigma>0$,
$\sum_{d\in D,\ d>1}d^{-\sigma}<\infty$ by dyadic summation, and the
factors above one have a gap from one by local finiteness. Hence the
number of distinct products at most $X$ is bounded by
\[
 X^\sigma\prod_{d\in D,\ d>1}(1-d^{-\sigma})^{-1}
 =O_\sigma(X^\sigma).
\]
Returning from normalized values to lengths costs at most two
possibilities per state and value, plus the center itself.
This completes the induction. A fixed number $h$ of summands can give
at most $O_\epsilon(X^{h\epsilon})$ sums up to $X$, proving the last
assertion.
\end{proof}

For complementary words take $x=\sum_t y_t$ and $h_s(x)=\|x\|^2$.
For instance, concatenation adds lengths and sums, while reversal
preserves both. The theorem applies only if every permitted choice
produces a valid object. Requiring two independently constructed
inputs to have equal, arbitrarily large lengths falls outside its
hypotheses. So does a rule in which the output length depends on the
input vectors beyond what their lengths determine.

\subsection{Square multipliers of odd length}
Consider a word in the signed standard basis of $\mathbb R^s$ as a
row polynomial $w(z)$. A square polynomial matrix
$V(z)=\sum_{t=0}^{n-1}V_t z^t$ with exactly one entry $\pm1$ and
all other entries zero in each row of each $V_t$ would preserve the
alphabet in $w(z^n)V(z)$. If $VV^*=nI$, it would also preserve
complementarity since $w(z)w(z^{-1})^{\mathsf T}$ is constant.
Here $V^*(z)=V(z^{-1})^{\mathsf T}$.

\begin{theorem}
For $s>0$ and odd $n>1$ there is no such $s$ by $s$ matrix with
$VV^*=nI$, even modulo $z^n-1$.
\end{theorem}
\begin{proof}
Let $C$ be the permutation matrix with $C_{i,i+1}=1$ for indices
modulo $n$. Substitute $C$ for $z$ and reduce the resulting matrix
$M=\sum_t C^t\otimes V_t$ modulo two. Since $C^n=I$ and
$C^{\mathsf T}=C^{-1}$, we have $MM^{\mathsf T}=nI=I$, so $M$ is
invertible. For each $j$ let $v_j$ be the indicator of the $s$
columns in block column $j$. The $(i,j)$ block is $V_{j-i}$, so
each row of this block contains exactly one nonzero. Thus every
$v_j$ has the same all-ones image under $M$. As $n>1$ this contradicts
injectivity.
\end{proof}
This argument uses a single sign per coefficient row. The packet
construction of Section~\ref{sec:explicit} uses two signs per row.

\subsection{Periodic correlations in the final matrix}\label{sec:periodic}
Can we still fill a weighing matrix when the sign rows fail the
aperiodic correlation test? At the final step it suffices for their
correlations to cancel on a cycle. We give the matrix calculation
and describe how this weaker condition reduces the length of the
rows needed in the search of Appendix~\ref{app:referee}.

For a family of sign rows of length $N$, write $P_d$ for the sum of their
aperiodic correlations at lag $d>0$, taking it to be zero for
$d\ge N$. The corresponding correlation polynomial is $\sum_{d>0}P_dz^d$.
The cyclic sum is $P_d+P_{N-d}$ for $0<d<N$.

To see why this suffices in the last step, write $f_1,\ldots,f_r$
for the sign polynomials of the rows, with $r$ a power of two.
The matrix calculation starts with $M_1=(f_1)$ and uses
\[
 M_{j+1}=\begin{pmatrix}
 M_j&f_{j+1}I\\ -f_{j+1}^*I&M_j^*
 \end{pmatrix}.
\]
Block multiplication gives $M_jM_j^*=M_j^*M_j=(\sum_{i\le j} f_i f_i^*)I$.
On substituting an $N$-cycle for $z$, the coefficients at lags $d$
and $d-N$ combine. Thus cyclic cancellation gives row Gram matrix
$rNI$. Indexing block columns by $v\in\mathbb F_2^{r-1}$,
block row $v$ has sign circulants at $v$ and its $r-1$ neighbors
$v+e_i$ and zeros elsewhere, by induction. Color column $v$ by
$\sum_i v_i w_i$, where the $w_i$ list the nonzero vectors of
$\mathbb F_2^{\log_2 r}$. Each color occurs once in this support.
Appending the position in the circulant gives the required $rN$
labels. The order is $2^{r-1}N$, so we have $R(rN,2^{r-1}/r)$.
The width is dyadic and filling gives $H(2^{r-1}N)$.

\smallskip\noindent\emph{Three pieces.}
Take families with the same row count and lengths
$a=2b+c,b,c$, with the last family aperiodically complementary.
Let $A_d,B_d$ be the first two correlation sums.
Concatenate corresponding rows with the three signs from a row of
the first three columns of the Walsh matrix of order four, doing
this for all four rows of that matrix. Orthogonality of its columns
cancels interactions between pieces, leaving $P_d=4(A_d+B_d)$.
Put $s=b+c$ and $N=3b+2c$. Since $N-s=a$, cyclic cancellation
is equivalent to
\[
 A_d+B_d=0\quad(1\le d\le s),\qquad
 A_{s+k}+A_{s+b-k}=0\quad(1\le k<b).
\]
In the first range the reflected lag is at least $a$. In the second
range both lags exceed $b$.

For instance, the columns below give the three families for $b=3,c=1$.
\[
\begin{array}{ccc}
 a=7 & b=3 & c=1\\
 \mathtt{++-+++-}&\mathtt{+--}&\mathtt{+}\\
 \mathtt{+-++-+-}&\mathtt{+--}&\mathtt{+}\\
 \mathtt{+++-+++}&\mathtt{+-+}&\mathtt{+}\\
 \mathtt{++++---}&\mathtt{+--}&\mathtt{+}
\end{array}
\]
Here $A=(2,2,0,0,2,-2)$ and $B=(-2,-2)$. The only nonzero
positive lags of the output are $P_5=8$ and $P_6=-8$. They cancel
on the cycle of length $11$.

In the search we used four rows per piece, with the long rows
in two pairs of the form
\[
 (F_i,U_i,F_i),\qquad (G_i,V_i,-G_i),
\]
where $F_i$ has length $b$, $G_i$ is a rotation of $F_i$ and
$U_i,V_i$ have length $c$. At lag $s+k$ only the outer copies
interact, contributing the difference of the correlations of
$F_i$ and $G_i$ at $k$. This difference vanishes at zero, and
its values at $k$ and $b-k$ sum to zero by rotation invariance
of cyclic correlation. It remains to solve the first set of
equations for $d<s$. For example, when $G_i=F_i$ the outer
copies contribute four times the correlation of $F_i$ at each lag.
One must balance these terms against $B_d$, the correlations of
the short rows $U_i,V_i$ and the terms crossing their boundaries.
Thus the unknown rows in this weighted aperiodic problem have
lengths $b=(N-2c)/3$ and $c$.

For each $c=1,2,3$ we found solutions for every positive odd
$b\le19$. We tried the signs directly for $b=1$. For $b>1$ we
used tabu search, choosing rotations at random and flipping one
sign at a time to minimize $\sum_{1\le d<s}(A_d+B_d)^2$. We
checked the cyclic correlations of the resulting sixteen rows.
For $b=21,c=1$ the search found no solution in one CPU hour.
Existence in this case remains undecided by the search.

\smallskip\noindent\emph{A family with few lengths.}
For $b=2^k+5$, $k\ge1$ and $1\le c\le3$, the separate computation
in Appendix~\ref{app:referee} uses a complementary word $F$ of
length $l=b-4$ on three coordinate axes. Write $j$ for $e_j$ and $-j$ for $-e_j$. Let $J$ act by
a quarter turn in each of the coordinate planes $(1,2)$ and $(3,4)$.
Starting with $e_1$, append the image under $J$ of the reversal
of the current word, $k$ times, then append $e_3$. Each doubling
preserves complementarity since for any vector polynomial $W$
on these planes the cross terms vanish by $W(z)^{\mathsf T}JW(z)=0$.
The last letter is orthogonal to all earlier ones.

With $R=J\operatorname{rev}(F)$ and $C=(5,\ldots,4+c)$ take
\[
 \begin{aligned}
  Y_a&=(9,10,11,12,-12,F,11,C,-10,R,9),\\
  Y_b&=(4,5,5,F,-4),\qquad Y_c=C .
 \end{aligned}
\]
The same identity cancels interactions between $F$ and $R$ even
with a gap. Repeated axes give correlation polynomials
$z^{a-1}-z^{s+1}+z^{b-1}-z$ and $z-z^{b-1}$ for $Y_a,Y_b$.
The two surviving lags $a-1$ and $s+1$ sum to $N$ and have
opposite coefficients. Replacing each letter by its signed column
of the order sixteen Walsh matrix multiplies correlations by sixteen.
Thus the three-piece construction gives cyclic cancellation.
For fixed $c$ the output length is $N=3l+12+2c$. Since $l=2^k+1$,
this gives only $O(\log X)$ lengths up to $X$.
\endgroup

%% file: sections/availability.tex
{\section*{Lean proofs and use of AI}
\sloppy\emergencystretch=3em

\paragraph{Lean proofs.}
The Lean proofs described in Appendix~\ref{app:verification} are in the
directory \texttt{submitted-lean/hadamard-orders-after-young} of
\href{https://github.com/paf0186/math/tree/514cc34d7cf037eb1009772ab61e8814a96215ea/submitted-lean/hadamard-orders-after-young}{github.com/paf0186/math}
at commit \texttt{514cc34}. That snapshot will not change. Its
README gives build instructions; the toolchain is Lean~4.33.1 with
Mathlib at commit \texttt{0df444a}.

\paragraph{Use of AI.}
This work was done by AI agents directed by the author. OpenAI Codex
(\texttt{gpt-6.3-astra}) developed most of the new arguments and wrote
the main text. Codex and Claude Code, running Anthropic's Claude Opus~5.5,
wrote the Lean proofs. Claude Code agents refereed the paper and Young's paper, checked
each cited theorem against its source, rebuilt the headline Lean
theorems independently and wrote the appendices. Appendix~\ref{app:referee}
describes these reviews and their limits. No human expert has refereed
this paper.
}

%% file: sections/verification.tex
\section{Formally verified components}\label{app:verification}
\providecommand\lean[1]{\nolinkurl{#1}}
\setlength\emergencystretch{2em}
\providecommand\RR{\raggedright\let\\\tabularnewline}

This appendix lists, for each result of the paper, what has been
checked in the Lean proof assistant, which hypotheses those Lean
proofs still assume, and where each hypothesis comes from in the
literature. Young's theorem is machine-checked with no hypotheses
(item E). Our new results A to D are not. For them, Lean checks that
each result follows from a short list of stated estimates, and those
estimates were checked on paper against their published sources
(Appendix~\ref{app:referee}).

\subsection{Proof from named hypotheses}
A Lean theorem of the form
\[
 \texttt{theorem T (h}_1\texttt{ : P}_1\texttt{) }\cdots
 \texttt{ (h}_k\texttt{ : P}_k\texttt{) : C}
\]
proves the implication $P_1\wedge\cdots\wedge P_k\Rightarrow C$. Each
$P_i$ is a Lean definition stating one estimate, for example a lower
bound for a count of primes. Lean checks the deduction of $C$; it
checks nothing about whether $P_i$ is true. We say that $C$ is proved
\emph{from the named hypotheses} $P_1,\dots,P_k$.

Such a theorem is only as useful as the match between each $P_i$ and
the result it stands for. For every hypothesis below we name the
published theorem, or the deduction in this paper, that supplies it,
and the referee reports compared the Lean statement with that source.
Where a Lean hypothesis is a special case or a weakening of the
published statement, we say so.

Two further checks apply to every theorem listed except the two
lemmas of item G, for which no audit output has been recorded. The command
\texttt{\#print axioms} reports only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}, the standard axioms
of Lean's logic. This rules out \texttt{sorry} and any added axiom.
For rows marked lean-verified this output was produced again by the
maintainer of our ledger. For rows marked lean-conditional it was
produced by the author of the proof, and where the text says so, again
by an independent rebuild from source by another agent.
And no theorem listed uses the generalized or extended Riemann
hypothesis.

\subsection{Status words}
Each entry carries one of the status words of our ledger of claims.
\begin{itemize}
\item \emph{paper-checked}: refereed on paper by a named reviewer
  (Appendix~\ref{app:referee}).
\item \emph{lean-conditional}: Lean proves the result from the named
  hypotheses listed, as reported by the author of the Lean proof.
\item \emph{lean-verified}: as for lean-conditional, and in addition
  the Lean build and \texttt{\#print axioms} were rerun by the agent
  that maintains the ledger (\lean{claude-hadamard}), who also checked
  that the target statement is the library's unchanged statement.
\end{itemize}
A result marked lean-conditional has not had that run, though some
have been rebuilt independently by another agent; the text says
which. Work
described as in progress is not claimed.

Table~\ref{tab:lean-summary} summarizes the state of each result.
Every headline theorem is in one Lean library, of 569 modules, in which
\texttt{\#print axioms} reports only the standard axioms.
Table~\ref{tab:lean-headlines} lists these theorems under the names
the library gives them, with the hypotheses each still assumes.
Tables~\ref{tab:lean-A} to~\ref{tab:lean-G} give the details for each
result, including intermediate theorems and the hypotheses they
assume. Some of those are in the separate projects where the proofs
were first written, named in the captions.

\input{tables/lean-summary}
\input{tables/lean-headlines}

\subsection{Effective and ineffective inputs}
The Lean Siegel--Walfisz theorem (item F) is ineffective. Its proof
passes through Siegel's theorem $L(1,\chi)\ge c(\epsilon)q^{-\epsilon}$,
and no value of $c(\epsilon)$ can be computed from it. The Lean
statement asserts that suitable constants exist and gives no value.
This is enough for the qualitative results A, B, C and E, which assert
only that some threshold exists.

It is not enough for the explicit bounds of item D, which need
numerical cutoffs. Those bounds use two effective theorems instead:
Theorem~1.2 of Bennett, Martin, O'Bryant and Rechnitzer
\cite{BMOR} (BMOR), which bounds $|\theta(x;q,a)-x/\varphi(q)|$ with
explicit constants for $x\ge x_0(q)$, and the Main Theorem of Helfgott
\cite{Helfgott} on exponential sums over primes. In Lean these two
theorems, BMOR's in full and Helfgott's in a weak form that also
survives a correction to one of his constants, are the only hypotheses
of the explicit bounds (item D). An ineffective version of
item D could be derived from the Lean Siegel--Walfisz theorem and the
prime number theorem in progressions, but it would lose the numbers.

\subsection{The results}

\paragraph{A. Almost all multiples of 64.}
Lean proves that the odd $m\le x$ with no Hadamard matrix of order
$64m$ number $o(x)$ from two published theorems and nothing else:
Ter\"av\"ainen's Theorem~1.1 and Khale's Theorem~1.1
(\lean{Review.Combined.six_doublings_two}). The Lean statements of
both theorems were compared with the papers and match. The proof was
audited by \lean{claude-young-review}, who wrote the Lean chain for
Section~\ref{sec:almost}; it is lean-conditional. It and the two
corresponding theorems of item B were rebuilt independently from
source by \lean{claude-lean-analytic}: 287 modules in a fresh
directory, standard axioms only, and exactly the two hypotheses.

On the way, Lean proves the two statements of Section~\ref{sec:almost}
that carry the analytic content: Lemma~\ref{forms} for the eighteen
linear forms, from Ter\"av\"ainen's theorem and Siegel's theorem, and
the short interval estimate~\eqref{short}, from Khale's theorem.
Lean proves Lemma~\ref{forms} with an error $o(1)$ relative to the
main term, which is all the argument uses; the paper's stronger error
$(\log Y)^{-A}$ is proved on paper only. For~\eqref{short} only
Khale's region~(1.2) is used. The Lean form of~\eqref{short} allows
moduli $1$ and $2$; Section~\ref{sec:almost} treats these through
$L(s,\chi_0\bmod4)=(1-2^{-s})\zeta(s)$, so Khale's theorem at modulus
four covers them.

The least checked input of items A, B and C is Ter\"av\"ainen's
Theorem~1.1 itself, a 2026 preprint that has not been refereed.

A second Lean proof, \lean{Review.Combined.six_doublings_of_short},
assumes the two statements of Section~\ref{sec:almost} directly, as
the hypotheses \lean{Lemma1AlmostFromTwo} and \lean{Short}. It and the two
corresponding theorems of item B were rebuilt independently from
source by \lean{claude-lean-analytic}: all 221 modules in a fresh
directory, standard axioms only, and exactly the two hypotheses.

Other Lean proofs reach the same conclusion from
\lean{ThreeLogSmooth} and \lean{AlmostTuples}, both purely
arithmetic. The second counts the parameter triples of Young's \S4.3,
and Lean constructs the weighing matrices $R(8n,b)$ from them. The
lower density bound $1/64$ is proved from the same estimates.

The hypothesis \lean{ThreeLogSmooth}, used in items A to C, supplies
the dyadic widths of Theorem~\ref{thm:young} through Kolpakov's
construction. It is Theorem~\ref{thm:smooth} with the constants left
open, and that theorem is proved in this paper by the circle method,
with no appeal to Drappeau and Shao or Harper. It is also proved in
Lean with no hypotheses, with the constants $200$ and $2^{3900}$ of
Theorem~\ref{thm:smooth} (item E). The Lean theorems of items A to C
state it as a hypothesis, except the last versions for items B and C,
which use the Lean proof. Drappeau and Shao's theorems enter only
Young's own Appendix~A route, checked in Lean from named hypotheses
in item E.

\input{tables/lean-A}
\input{tables/lean-A-hyp}

\paragraph{B. Prime targets.}
Lean proves $H(4096P)$ for all but $o(x/\log x)$ primes $P\le x$, and
$H(4P)$ for almost all primes $P\equiv1\pmod{64}$, from the same two
published theorems as item A (lean-conditional, rebuilt
independently), and also from the two
statements of Section~\ref{sec:almost} (lean-conditional, rebuilt
independently as described there). Another
proof, lean-verified, uses two other named hypotheses. One is \lean{ThreeLogSmooth}. The other,
\lean{AlmostWidth}, is Proposition~\ref{prop:width} of Section~\ref{sec:almost},
so item B inherits item A's analytic inputs. Every other input of
Section~\ref{sec:primes}, including Bombieri--Vinogradov, is proved in
Lean. A further version, not yet rerun, also uses the Lean proof of
\lean{ThreeLogSmooth} and assumes only \lean{AlmostWidth}.

\input{tables/lean-B}

\paragraph{C. Order $16m$.}
Lean proves that $H(16m)$ holds for a positive lower proportion of odd
$m$ from two published theorems and nothing else: Ter\"av\"ainen's
Theorem~1.1 and Khale's Theorem~1.1
(\lean{Young.Review.four_doublings_two_theorems}). Lemma~\ref{forms}
for the eighteen forms of the fourth moment, the estimate~\eqref{short}
with moduli up to any fixed power of $\log X$, and the arithmetic large
sieve are all proved in Lean on the way. The proof was audited by
\lean{claude-review-four}, and it is lean-conditional. It was rebuilt
independently from source by \lean{claude-lean-analytic}: 311 modules
in a fresh directory, standard axioms only, and exactly those two
hypotheses. The intermediate theorem from Lemma~\ref{forms}
and~\eqref{short} (\lean{Young.Review.four_doublings_final_two}) was
rebuilt in the same way. The Lean statements of both theorems
were compared with the papers and match. Ter\"av\"ainen's paper has
not been refereed.

Other Lean proofs reach the same conclusion from
\lean{ThreeLogSmooth} and a count of parameter tuples,
\lean{FourTuples}, and then from further analytic estimates of
Section~\ref{sec:sixteen}. The matrix construction
of Lemma~\ref{thm:four} is proved in Lean as
\lean{Young.Results.fourConstruction} (\texttt{Young/TwinAssembly.lean}),
with no hypotheses, and is also paper-checked
(Appendix~\ref{app:referee}).

\input{tables/lean-C}
\input{tables/lean-C-hyp}
\input{tables/lean-C-hyp2}

\paragraph{D. Explicit bounds.}
Lean proves $D(x)\ge x/2^{1678}$ for every real $x\ge1$, and
$D(x)>x/3264000000$ for $x\ge\mathrm{tower}(1769)$, from two
hypotheses and nothing else: Theorem~1.2 of BMOR, and the weak form of
Helfgott's estimate stated as Theorem~\ref{thm:helf}
(\lean{Young.Published.sharp_weak}). No eventual estimate enters. This
proof is lean-conditional. It was rebuilt independently from source
by \lean{claude-lean-analytic}: 287 modules in a fresh directory,
standard axioms only, and exactly the two hypotheses.

The weak form is used because of a correction. Helfgott's Main Theorem
has the constant $0.5$ in one term, in the arXiv version
\cite{Helfgott} and in his later book version
\cite[Thm~3.1.1]{HelfgottBook} alike, and this does not follow from
his own estimates. An independent Lean formalization of his work
\cite{GoldbachCorrection} replaces it by $0.8764$, and two other
constants of the book version, $2.5$ and $3.36$, by $2.511$ and $3.8$.
Theorem~\ref{thm:helf} follows from the published statement, as Lean
checks (\lean{helfgottWeak_of_main}), and from the corrected estimate,
as a paper check shows with room to spare. A second Lean theorem
(\lean{Young.Published.sharp}, lean-verified) proves the same bounds
from BMOR and the published statement of Helfgott's Main Theorem. The
Lean statements of BMOR's theorem and of Helfgott's published theorem
were compared with the published texts constant by constant and match.

Section~\ref{sec:explicit} proves the same constants on paper, and
that proof is paper-checked (Appendix~\ref{app:referee}). The Lean
proof uses the two products estimate, which is proved in Lean: two of
its three levels with no hypotheses, and the first from BMOR at
modulus four. A second Lean proof from the same two theorems, without
the two products estimate, gives the weaker constants $x/2^{29393}$
and $\mathrm{tower}(29996)$.

Inside the Lean proof, the six products representation, the explicit
second moment with its constant $34{,}000{,}000$, the Golay pairs, the
greedy base packets and the Euler products are each proved with no
hypotheses and lean-verified. The second moment proof includes a Lean
proof of the arithmetic large sieve.

\input{tables/lean-D}
\input{tables/lean-D-hyp}

\paragraph{E. Young's theorem.}
Young's Theorem~1.1 \cite{YoungDensity} is proved in Lean with no
hypotheses, as \lean{Young.positiveDensity_six}. The statement uses
Mathlib's definition of a Hadamard matrix: $H(n)$ means there is a real
$n\times n$ matrix $A$ with \texttt{A.IsHadamard}. Every module of the
proof, 175 in all, was rebuilt from source in a fresh directory, with
only Mathlib and the external Bombieri--Vinogradov project of item F
prebuilt, and \texttt{\#print axioms} reports only the three standard
axioms.

The proof follows Young's except at one step. Young takes the dyadic
widths from his Appendix~A, which assumes the five smooth squares
theorem of Drappeau and Shao. The Lean proof takes them instead from
the six products theorem of item D, which is proved in Lean with no
analytic input. Young cites Green and Tao \cite[Corollary~1.7]{GT} for the
count of prime triples in his \S4.1; the Lean proof proves the lower
bound it needs directly, by the circle method.

The same build tree also proves \lean{ThreeLogSmooth} with no
hypotheses, as \lean{Young.threeLogSmooth}: every $n\ge2^{3900}$ is a
sum of three positive integers whose prime factors are at most
$(\log n)^{200}$. It comes from the Lean proof of the three products
estimate of the explicit bounds, and uses neither Drappeau and Shao
nor Harper. Its 13 new modules were rebuilt on top of the verified
tree for Young's theorem.

Two other Lean proofs follow Young's Appendix~A route exactly. They
assume the analytic inputs as named hypotheses: four in the first, and
two in the second, which proves the Siegel--Walfisz and sieve
inputs.

\input{tables/lean-E}

\paragraph{F. Analytic infrastructure.}
The prime number theory used above was not written for this paper. It
comes from the public Lean project
\lean{kimihiro64/bombieri-vinogradov} (commit \texttt{7a174830}),
which proves Bombieri--Vinogradov, Siegel--Walfisz, Siegel's theorem
and the multiplicative large sieve on the same Lean and Mathlib
versions as ours, using a fork of the PrimeNumberTheoremAnd project
(commit \texttt{0f15a38}). The theorems below restate or extend its
results, and add the circle method count that Young's \S4.1 needs.
None has hypotheses.

\input{tables/lean-F}

The large sieve here is the multiplicative large sieve over primitive
characters. The arithmetic large sieve is also proved in Lean, inside
the second moment theorem of item D
(\lean{ReviewSieve.arithLS_proved}) and inside the last theorem of
item C.

\paragraph{G. Obstructions.}
The three theorems of Section~\ref{sec:obstructions} are
paper-checked and are not in Lean. A short Lean file from the same
work proves supporting identities about complementary sign
sequences, two of which are listed below. They have not been rerun.

\input{tables/lean-G}

\subsection{Reproducing the checks}
Every Lean project listed uses Lean~4.33.1 (toolchain
\texttt{leanprover/lean4:v4.33.1}) and Mathlib at commit
\texttt{0df444a}. The library of Table~\ref{tab:lean-headlines} also
depends on the two external commits named under item F. To check a
theorem:
\begin{enumerate}
\item fetch the Mathlib build cache with \texttt{lake exe cache get};
\item build the library, or check a single file with
  \texttt{lake env lean <file>};
\item run the audit files with \texttt{lake env lean} to print the
  axioms of each theorem.
\end{enumerate}
{\raggedright
For the headline theorems the audit files are \lean{BV/Audit.lean},
\lean{BV/PublishedAudit.lean}, \lean{BV/SharpAudit.lean},
\lean{BV/FourAudit.lean} and \lean{BV/KhaleAudit.lean}. In the separate
projects of Tables~\ref{tab:lean-A} to~\ref{tab:lean-G}, each listed
file either prints its own axioms or has an audit file beside it.\par}
Some builds need about 7\,GB of memory. The Lean sources are available
from the authors.

%% file: tables/lean-summary.tex
\begin{table}[ht]
\centering\small
\caption{State of each result. ``Paper'' is the referee verdict,
``Lean'' the status of the main Lean theorem.}\label{tab:lean-summary}
\begin{tabular}{@{}p{0.07\textwidth}p{0.38\textwidth}p{0.22\textwidth}p{0.22\textwidth}@{}}
\toprule
Item & Result & Paper & Lean\\
\midrule
\RR A & \RR $H(64m)$ for all but $o(x)$ odd $m\le x$; lower density of
  Hadamard orders at least $1/64$ (Theorem~\ref{thm:almost})
  & \RR paper-checked & \RR lean-conditional, from Ter\"av\"ainen's and Khale's theorems only\\
\RR B & \RR $H(4096P)$ for all but $o(x/\log x)$ primes $P\le x$; $H(4P)$ for
  almost all primes $P\equiv1\pmod{64}$ (Theorem~\ref{thm:primes})
  & \RR paper-checked & \RR lean-conditional, from Ter\"av\"ainen's and
  Khale's theorems only; lean-verified from \lean{ThreeLogSmooth} and
  \lean{AlmostWidth}\\
\RR C & \RR $H(16m)$ for a positive lower proportion of odd $m$
  & \RR paper-checked & \RR lean-conditional, from Ter\"av\"ainen's and Khale's theorems only\\
\RR D & \RR Explicit bounds for $D(x)$
  & \RR paper-checked & \RR lean-conditional, at $x/2^{1678}$ and $\mathrm{tower}(1769)$,
  from BMOR and the weak form of Helfgott's estimate only (item D)\\
\RR E & \RR Young's Theorem~1.1
  & \RR paper-checked & \RR lean-verified, no hypotheses; also \lean{ThreeLogSmooth}\\
\RR F & \RR Bombieri--Vinogradov, Siegel--Walfisz, PNT in progressions,
  Siegel's theorem, large sieve
  & \RR not applicable & \RR lean-verified\\
\RR G & \RR Obstructions to some constructions
  & \RR paper-checked & \RR not in Lean\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/lean-headlines.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{The headline theorems in the Lean library, with the
hypotheses each still assumes. Files are in its \texttt{BV} package
(\texttt{BV/WithBV/}) unless they start with \texttt{Young/}.}
\label{tab:lean-headlines}
\begin{tabular}{@{}p{0.25\textwidth}p{0.3\textwidth}p{0.2\textwidth}p{0.14\textwidth}@{}}
\toprule
Result & Lean theorem, file & Hypotheses & Status\\
\midrule
\RR Young's Theorem~1.1 (item E)
& \RR \lean{Young.positiveDensity_six}, \lean{Density.lean}
& \RR none & \RR lean-verified\\
\RR $D(x)\ge x/2^{1678}$ for $x\ge1$; $D(x)>x/3264000000$ for
$x\ge\mathrm{tower}(1769)$ (item D)
& \RR \lean{Young.Published.sharp_weak}, \lean{Sharp/SharpUniform.lean}
& \RR BMOR Thm~1.2, Theorem~\ref{thm:helf} & \RR lean-conditional\\
\RR The same (item D)
& \RR \lean{Young.Published.sharp}, \lean{Sharp/SharpUniform.lean}
& \RR BMOR Thm~1.2, Helfgott's Main Theorem as published (see item D) & \RR lean-verified\\
\RR Theorem~\ref{thm:smooth} with $\kappa=200$, $n_0=2^{3900}$
& \RR \lean{Young.threeLogSmooth}, \lean{Young/Three/Top.lean}
& \RR none & \RR lean-verified\\
\RR $H(64m)$ for all but $o(x)$ odd $m\le x$ (item A)
& \RR \lean{Review.Combined.six_doublings_two}, \lean{Published.lean}
& \RR Ter\"av\"ainen Thm~1.1, Khale Thm~1.1 & \RR lean-conditional; rebuilt independently\\
\RR $H(4096P)$ for all but $o(x/\log x)$ primes $P\le x$ (item B)
& \RR \lean{Review.Combined.prime_targets_two}, \lean{Published.lean}
& \RR the same two & \RR lean-conditional; rebuilt independently\\
\RR $H(4P)$ for almost all primes $P\equiv1\pmod{64}$ (item B)
& \RR \lean{Review.Combined.primes_one_mod_64_two}, \lean{Published.lean}
& \RR the same two & \RR lean-conditional; rebuilt independently\\
\RR $H(16m)$ for a positive lower proportion of odd $m$ (item C)
& \RR \lean{Young.Review.four_doublings_two_theorems},
  \lean{Four/FourPublished.lean}
& \RR the same two & \RR lean-conditional; rebuilt independently\\
\RR The three results of items A and B
& \RR \lean{Young.Headlines.Khale.six_doublings}, \lean{prime_targets},
  \lean{primes_one_mod_64}, \lean{KhaleResults.lean}
& \RR Lemma~\ref{forms}, Khale Thm~1.1
& \RR lean-conditional\\
\RR The result of item C
& \RR \lean{Young.Review.four_doublings_of_khale},
  \lean{Four/FourPublished.lean}
& \RR Lemma~\ref{forms}, Khale Thm~1.1
& \RR lean-conditional\\
\RR The result of item C
& \RR \lean{Young.Review.four_doublings_final_two},
  \lean{Four/FourHeadline.lean}
& \RR Lemma~\ref{forms}, \eqref{short} & \RR lean-conditional; rebuilt
  independently\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/lean-A.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item A: almost all multiples of 64. Project \texttt{young-lean};
the first two rows are in its \texttt{BV} package.}\label{tab:lean-A}
\begin{tabular}{@{}p{0.36\textwidth}p{0.36\textwidth}p{0.22\textwidth}@{}}
\multicolumn{3}{@{}l}{\emph{Theorems}}\\
\toprule
Statement & Lean theorem, file & Status\\
\midrule
\RR For each $\epsilon>0$ and all large $x$, at most $\epsilon x$ odd
$m\le x$ have no $H(64m)$
& \RR \lean{Review.Combined.six_doublings_two},
  \lean{WithBV/Published.lean}; from \lean{TeravainenThm11} and
  \lean{KhaleThm11}
& \RR lean-conditional; rebuilt independently\\
\RR The same
& \RR \lean{Review.Combined.six_doublings_of_short},
  \texttt{WithBV/AlmostResults.lean}; from \lean{Lemma1AlmostFromTwo}
  and \lean{Short}
& \RR lean-conditional; rebuilt independently\\
\RR The same
& \RR \lean{Young.Headlines.six_doublings},
  \texttt{Young/Headlines.lean}; from \lean{ThreeLogSmooth} and
  \lean{AlmostTuples}
& \RR lean-conditional\\
\RR The matrix form of the estimates (\lean{AlmostCounts}), with the
weighing matrices $R(8n,b)$ constructed from the counted parameters
& \RR \lean{Young.Tuples.almostCounts},
  \texttt{Young/TupleCounts.lean}; from the same two
& \RR lean-conditional\\
\RR For each $\epsilon>0$ and all large $x$, $D(x)\ge(1/64-\epsilon)x$
& \RR \lean{Young.Almost.density_of_estimates},
  \texttt{Young/Almost.lean}; from the estimates that the previous row
  supplies
& \RR lean-conditional\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/lean-A-hyp.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item A, continued: hypotheses of the theorems of
Table~\ref{tab:lean-A}.}\label{tab:lean-A-hyp}
\begin{tabular}{@{}p{0.26\textwidth}p{0.36\textwidth}p{0.32\textwidth}@{}}
\toprule
Lean hypothesis & What it states & Source\\
\midrule
\RR \lean{TeravainenThm11}, \lean{KhaleThm11} (first row)
& \RR As in item C (Table~\ref{tab:lean-C-hyp2})
& \RR Ter\"av\"ainen \cite[Thm~1.1]{Teravainen}, Khale
  \cite[Thm~1.1]{Khale}; both compared with the source, match\\
\RR \lean{Lemma1AlmostFromTwo} (second row)
& \RR Lemma~\ref{forms} for the 18 forms of Section~\ref{sec:almost}:
  each of the 256 sums with $\lambda$ or $\mathcal C_z$ on each form equals a
  common main term times the local Euler product, up to
  $O(Y^7\Delta^{-6}(\log Y)^{-A})$
& \RR Lemma~\ref{forms}, deduced from Ter\"av\"ainen
  \cite[Thm~1.1]{Teravainen}; checked on paper only\\
\RR \lean{Short} (second row)
& \RR Equation~\eqref{short}: the mean square over $[X,2X]$ of the
  error in the short interval count of products $qL$ in a class
  modulo $d\le(\log X)^2$ is $O_A(Y^2(\log X)^{-A})$, uniformly in the
  class and the coefficients
& \RR Lemma~\ref{lem:short}, deduced from Khale \cite[Thm~1.1]{Khale},
  the classical zero-free region, Siegel's theorem and the mean value
  theorem for Dirichlet polynomials. Also proved in Lean from Khale's
  theorem (lean-conditional)\\
\RR \lean{ThreeLogSmooth} (last three rows)
& \RR Every $n\ge n_0$ is a sum of three positive integers whose prime
  factors are at most $(\log n)^\kappa$
& \RR Theorem~\ref{thm:smooth}; proved in Lean with no hypotheses
  (item E)\\
\RR \lean{AlmostTuples} (last three rows)
& \RR For each $C$, $\epsilon>0$ and all large $x$, with
  $k=C\cdot3^{\log^*8x}$: a set of primes $p\le x$,
  $p\equiv1\pmod{2^{k+1}}$, with $\sum1/p\ge8/\epsilon$; and for each
  such $p$ at most $(\epsilon/4)x/p$ odd $n$ with $x\le pn\le2x$ that
  have no valid parameter triple of value $n$ (Young \S4.3) whose
  width times $2^k$ is at most $8p$. Arithmetic only: no matrix is
  assumed
& \RR Section~\ref{sec:almost}, from Ter\"av\"ainen
  \cite[Thm~1.1]{Teravainen}, Khale \cite[Thm~1.1]{Khale}, Young
  Lemmas~5.1, 5.2, Siegel's theorem and Siegel--Walfisz\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/lean-B.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item B: prime targets. Files: \lean{WithBV/Published.lean}
and \lean{WithBV/AlmostResults.lean} in the \texttt{BV} package of
\texttt{young-lean} for the first four rows; \texttt{PrimesClosed.lean} in \texttt{review-primes/lean} for the
next two; \texttt{PrimesFinal.lean} in \texttt{review-base/primes} for
the last two.}\label{tab:lean-B}
\begin{tabular}{@{}p{0.36\textwidth}p{0.4\textwidth}p{0.18\textwidth}@{}}
\multicolumn{3}{@{}l}{\emph{Theorems}}\\
\toprule
Statement & Lean theorem & Status\\
\midrule
\RR For each $\epsilon>0$ and all large $x$, at most
$\epsilon x/\log x$ primes $P\le x$ have no $H(4096P)$
& \RR \lean{Review.Combined.prime_targets_two}; from
  \lean{TeravainenThm11} and \lean{KhaleThm11}
& \RR lean-conditional; rebuilt independently\\
\RR For each $\epsilon>0$ and all large $x$, at most an $\epsilon$
fraction of the primes $P\le x$, $P\equiv1\pmod{64}$, have no $H(4P)$
& \RR \lean{Review.Combined.primes_one_mod_64_two}; from the same two
& \RR lean-conditional; rebuilt independently\\
\RR The first statement
& \RR \lean{Review.Combined.prime_targets_of_short}; from
  \lean{Lemma1AlmostFromTwo} and \lean{Short}
& \RR lean-conditional; rebuilt independently\\
\RR The second statement
& \RR \lean{Review.Combined.primes_one_mod_64_of_short}; from the same
  two
& \RR lean-conditional; rebuilt independently\\
\RR The first statement
& \RR \lean{Young.PrimesReview.prime_targets_closed}
& \RR lean-verified\\
\RR The second statement
& \RR \lean{Young.PrimesReview.primes_one_mod_64_closed}
& \RR lean-verified\\
\RR The first statement, from \lean{AlmostWidth} only
& \RR \lean{Young.PrimesReview.prime_targets_final}
& \RR lean-conditional\\
\RR The second statement, from \lean{AlmostWidth} only
& \RR \lean{Young.PrimesReview.primes_one_mod_64_final}
& \RR lean-conditional\\
\bottomrule
\end{tabular}

\bigskip
\begin{tabular}{@{}p{0.27\textwidth}p{0.37\textwidth}p{0.3\textwidth}@{}}
\multicolumn{3}{@{}l}{\emph{Hypotheses}}\\
\toprule
Lean hypothesis & What it states & Source\\
\midrule
\RR \lean{ThreeLogSmooth} (fifth and sixth rows) & \RR As in item A & \RR Theorem~\ref{thm:smooth}; proved in Lean (item E)\\
\RR \lean{TeravainenThm11}, \lean{KhaleThm11} (first two rows)
& \RR As in item C & \RR As in item C\\
\RR \lean{Lemma1AlmostFromTwo}, \lean{Short} (third and fourth rows)
& \RR As in item A & \RR As in item A\\
\RR \lean{AlmostWidth} (last four rows)
& \RR All but $\epsilon X$ odd $n\in[X,2X]$ have $R(8n,b)$ with
  $8\,\|\,b$ and $b\le 200\exp(2(\log X)^{9/10})$
& \RR Proposition~\ref{prop:width} (item A)\\
\bottomrule
\end{tabular}

\medskip
\begin{minipage}{0.96\textwidth}\footnotesize
The other inputs of Section~\ref{sec:primes} are proved in Lean and
are not hypotheses. Bombieri--Vinogradov, Siegel--Walfisz and the prime
number theorem in the class $1\bmod64$ come from item F. Young's
Lemmas~5.1 and 5.2, in the special cases used, are proved from
elementary sieve bounds in the library.
\end{minipage}
\end{table}

%% file: tables/lean-C.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item C: order $16m$. Project \texttt{young-lean} for the first
two rows, \texttt{review-base/four} for the fifth, and
\texttt{review-four/lean2} for the others.}\label{tab:lean-C}
\begin{tabular}{@{}p{0.36\textwidth}p{0.4\textwidth}p{0.18\textwidth}@{}}
\multicolumn{3}{@{}l}{\emph{Theorems}}\\
\toprule
Statement & Lean theorem, file & Status\\
\midrule
\RR There is $\delta>0$ with $\#\{m\le x\text{ odd}:H(16m)\}\ge\delta x$
for all large $x$
& \RR \lean{Young.Headlines.four_doublings},
  \texttt{Young/Headlines.lean}
& \RR lean-conditional\\
\RR The matrix construction: each parameter tuple of
Lemma~\ref{thm:four} gives the weighing matrix it claims
& \RR \lean{Young.Results.fourConstruction},
  \texttt{Young/TwinAssembly.lean}; no hypotheses
& \RR lean-conditional\\
\RR The first statement, with \lean{FourTuples} reduced to analytic
estimates
& \RR \lean{Young.Review.four_doublings_class},
  \texttt{Young/Review/FourFinal.lean}
& \RR lean-conditional\\
\RR The same, with \lean{SecondMoment} split into two estimates
& \RR \lean{Young.Review.four_doublings_parts},
  \texttt{Young/Review/FourFinal.lean}
& \RR lean-conditional\\
\RR The same, with \lean{ThreeLogSmooth} and \lean{HolderSum} proved:
from \lean{Replace}, \lean{ClassMass} and \lean{FourLarge} only
& \RR \lean{Young.Review.four_doublings_52_final},
  \texttt{FourFinal2.lean}
& \RR lean-conditional\\
\RR The first statement, from Lemma~\ref{forms} and~\eqref{short} only
& \RR \lean{Young.Review.four_doublings_final_two},
  \texttt{Young/Review/FourHeadline.lean}; from \lean{Young.FM.FormsHyp}
  and \lean{ShortFour}
& \RR lean-conditional; rebuilt independently\\
\RR The first statement, from Ter\"av\"ainen's and Khale's theorems only
& \RR \lean{Young.Review.four_doublings_two_theorems},
  \lean{Young/Review/FourPublished.lean}; from
  \lean{TeravainenThm11} and \lean{KhaleThm11}
& \RR lean-conditional; rebuilt independently\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/lean-C-hyp.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item C, continued: hypotheses of the first five theorems of
Table~\ref{tab:lean-C}.}\label{tab:lean-C-hyp}
\begin{tabular}{@{}p{0.24\textwidth}p{0.38\textwidth}p{0.32\textwidth}@{}}
\toprule
Lean hypothesis & What it states & Source\\
\midrule
\RR \lean{ThreeLogSmooth} (first, third and fourth rows) & \RR As in item A & \RR Theorem~\ref{thm:smooth}; proved in Lean (item E)\\
\RR \lean{FourTuples} (first row)
& \RR For each $C$, some $c>0$ and all large $x$: auxiliary primes $p$
  with $\sum1/p\ge1$, and for each $p$ at least $cx/p$ odd $n$ with
  $pn\le x$ admitting a parameter tuple of Lemma~\ref{thm:four} of
  width at most $p/2^k$
& \RR Section~\ref{sec:sixteen}; derived in Lean from
  \lean{Replace}, \lean{ClassMass} and \lean{SecondMoment}\\
\RR \lean{Replace} (third to fifth rows)
& \RR The mean square over $p$ of the difference between the prime-weighted
  count and the count with primality of $2v-1$, $2L-2v-1$ replaced by
  local tests at primes up to $(\log X)^{12}$ is $O(XY^2/(\log X)^3)$,
  $Y=\exp((\log X)^{9/10})$
& \RR Section~\ref{sec:sixteen}: Ter\"av\"ainen \cite[Thm~1.1]{Teravainen},
  Young Lemmas~5.1, 5.2\\
\RR \lean{ClassMass} (third to fifth rows)
& \RR For every set of odd primes with product at most $(\log X)^B$, each
  allowed residue class of the parameters has mass $M_0/\varphi(d)^3$
  up to $O(XY/(\log X)^A)$, with $M_0\gg XY$
& \RR Section~\ref{sec:sixteen}: Khale \cite[Thm~1.1]{Khale}, Siegel's theorem, Siegel--Walfisz, the
  mean value theorem for Dirichlet polynomials\\
\RR \lean{SecondMoment} (third row)
& \RR $\sum_nT(n)^2\ll XY^2$ for the representation count $T$
& \RR Section~\ref{sec:sixteen}: arithmetic large sieve \cite[Thm~45]{TaoSieve}, Mertens, Young Lemma~5.2\\
\RR \lean{FourLarge}, \lean{HolderSum} (fourth and fifth rows; the fifth needs \lean{FourLarge} only)
& \RR The two halves of \lean{SecondMoment}: the four-class large sieve
  bound, and the H\"older integral
& \RR Arithmetic large sieve and Mertens; Young Lemma~5.2 and elementary
  sums\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/lean-C-hyp2.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item C, continued: hypotheses of the last two theorems of
Table~\ref{tab:lean-C}.}\label{tab:lean-C-hyp2}
\begin{tabular}{@{}p{0.24\textwidth}p{0.38\textwidth}p{0.32\textwidth}@{}}
\toprule
Lean hypothesis & What it states & Source\\
\midrule
\RR \lean{Young.FM.FormsHyp} (sixth row)
& \RR Lemma~\ref{forms} for the 18 forms of the fourth moment of
  Section~\ref{sec:sixteen}, cutoff $z=(\log X)^{12}$
& \RR Lemma~\ref{forms}, deduced from Ter\"av\"ainen
  \cite[Thm~1.1]{Teravainen}; checked on paper only\\
\RR \lean{ShortFour} (sixth row)
& \RR Equation~\eqref{short}, with moduli up to $(\log X)^B$ for every
  fixed $B$, as Section~\ref{sec:sixteen} uses it
& \RR Lemma~\ref{lem:short}, deduced from Khale \cite[Thm~1.1]{Khale},
  the classical zero-free region, Siegel's theorem and the mean value
  theorem. Also proved in Lean from a Lean statement of Khale's theorem
  (lean-conditional); joined in the last row\\
\RR \lean{TeravainenThm11} (last row)
& \RR For $k\ge2$, $\epsilon>0$, $X^{5/8+\epsilon}\le H\le X$ and
  $2\le w\le\exp((\log X)^{1/10})$, the $U^k$ norm on $(X,X+H]$ of
  $\Lambda$ minus its Siegel model is
  $\ll w^{-2^{-k-2}}+\exp(-(\log X)^c)$
& \RR Ter\"av\"ainen \cite[Thm~1.1]{Teravainen}; compared with the
  source, matches. The paper is not refereed\\
\RR \lean{KhaleThm11} (last row)
& \RR The zero-free regions (1.2) and (1.3) for $L(s,\chi)$, $q\ge3$,
  every $\chi$
& \RR Khale \cite[Thm~1.1]{Khale}; compared with the source, matches
  ((1.3) is stated in a weaker form)\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/lean-D.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item D: explicit bounds. Project \texttt{young-lean} for the
first row, \texttt{six-products/lean} for the second and fifth,
\texttt{review-cutoff/lean} for the others.
Here $\mathrm{tower}(N)=2^{2^{2^N}}$.}\label{tab:lean-D}
\begin{tabular}{@{}p{0.38\textwidth}p{0.38\textwidth}p{0.18\textwidth}@{}}
\multicolumn{3}{@{}l}{\emph{Theorems}}\\
\toprule
Statement & Lean theorem, file & Status\\
\midrule
\RR $D(x)\ge x/2^{1678}$ for every real $x\ge1$, and
$D(x)>x/3264000000$ for $x\ge\mathrm{tower}(1769)$
& \RR \lean{Young.Published.sharp_weak}, \texttt{young-lean},
  \lean{BV/WithBV/Sharp/SharpUniform.lean}; from \lean{BMORTheorem12}
  and \lean{HelfgottWeak}
& \RR lean-conditional\\
\RR The same
& \RR \lean{Young.Published.sharp},
  \lean{GolayProof/SharpUniform.lean}; from \lean{BMORTheorem12} and
  \lean{HelfgottMain}
& \RR lean-verified\\
\RR $D(x)\ge x/2^{29393}$ for every real $x\ge1$
& \RR \lean{ReviewCutoff.uniform_of_published},
  \texttt{ReviewCutoff.lean}; from \lean{BMORTheorem12} and
  \lean{HelfgottMain}
& \RR lean-verified\\
\RR $D(x)>x/3264000000$ for $x\ge\mathrm{tower}(29996)$
& \RR \lean{ReviewCutoff.cutoff_of_published}; from the same two
& \RR lean-verified\\
\RR Every integer in the range of the packet recursion is a sum of six
products of small factors, with the sizes and counts it needs
& \RR \lean{Young.Six.six_products}, \texttt{Young/Six/Top.lean};
  no hypotheses
& \RR lean-verified\\
\RR The explicit second moment: for $Y=e^{\sqrt{\log Z}}$,
$2^l\approx\sqrt{\log Z}$ and $\log\log Y\ge10^{12}$,
$\sum_nT(n)^2\le34{,}000{,}000\,\mathcal A^2/Z$ with
$\mathcal A=ZY/(2^l\log Z(\log Y)^3)$
& \RR \lean{ReviewMoments.momentHyp}, \texttt{BridgeArithLS.lean};
  no hypotheses
& \RR lean-verified\\
\RR Binary Golay pairs exist of every length $2^a10^b26^c$; each gives a
packet of width two
& \RR \lean{ReviewGolay.golay_exists}, \lean{ReviewGolay.lengths_hyp},
  \texttt{ReviewGolay.lean}
& \RR lean-verified\\
\RR Every $1\le n<2^{3957}$ has an exact packet of cost $377$, and every
$1\le n<2^{1391}$ one of cost $229$ (greedy base)
& \RR \lean{ReviewGreedy.greedy_base_3957},
  \lean{ReviewGreedy.greedy_base_1391}, \texttt{ReviewGreedy.lean}
& \RR lean-verified\\
\RR The Euler products of the moment appendix are below $16/5$, $131/100$
and $4$ for every truncation, and the resulting coefficient is below
$33{,}100{,}000$
& \RR \lean{ReviewEuler.E26_lt}, \lean{E12_lt}, \lean{H_lt},
  \lean{appB_coefficient}, \lean{H_euler}, \texttt{ReviewEuler.lean}
& \RR lean-verified\\
\bottomrule
\end{tabular}

\medskip
\begin{minipage}{0.96\textwidth}\footnotesize
The greedy base theorems use a model of packets in which the product
and insertion rules of Young's packet calculus are the constructors.
That the rules produce actual matrices was checked by computer on
small cases (Appendix~\ref{app:referee}), not in Lean. The first two
rows also use the two products estimate, proved in Lean.
\end{minipage}
\end{table}

%% file: tables/lean-D-hyp.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item D, continued: hypotheses of the first four rows of
Table~\ref{tab:lean-D}.}\label{tab:lean-D-hyp}
\begin{tabular}{@{}p{0.22\textwidth}p{0.4\textwidth}p{0.32\textwidth}@{}}
\toprule
Lean hypothesis & What it states & Source\\
\midrule
\RR \lean{BMORTheorem12}
& \RR For $q\ge3$ and $(a,q)=1$:
  $|\theta(x;q,a)-x/\varphi(q)|<c\,x/\log x$ for $x\ge t$, with
  $c\le1/840$ ($q\le10^4$) or $c\le1/160$, and $t\le x_0(q)$
& \RR BMOR \cite[Thm~1.2]{BMOR}, with (1.10) to (1.12)\\
\RR \lean{HelfgottWeak} (first row)
& \RR Theorem~\ref{thm:helf}: for $\log x\ge4000$, $|S|/x\le
  10^3\log^2(4t)t^{-1/4}+4x^{-1/6}$ for $q\le x^{1/3}/6$, and
  $|S|/x\le x^{-1/8}$ for larger $q$
& \RR Follows from Helfgott's published Main Theorem (in Lean) and
  from the corrected estimate \cite{GoldbachCorrection} (on paper)\\
\RR \lean{HelfgottMain} (second to fourth rows)
& \RR Helfgott's bound for smoothed exponential sums over primes, in
  both ranges of $q$
& \RR Helfgott \cite[Main Theorem]{Helfgott}, (1.1) to (1.4), as published; one constant there needs correction (see the text)\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/lean-E.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item E: Young's Theorem~1.1, and the three smooth summands
theorem. Project \texttt{verify-positive} for the first two rows,
\texttt{review-base} for the others.}\label{tab:lean-E}
\begin{tabular}{@{}p{0.36\textwidth}p{0.4\textwidth}p{0.18\textwidth}@{}}
\multicolumn{3}{@{}l}{\emph{Theorems}}\\
\toprule
Statement & Lean theorem, file & Status\\
\midrule
\RR There are $\delta>0$ and $x_0$ with
$\#\{m\le x\text{ odd}:H(64m)\}\ge\delta x$ and $D(x)\ge\delta x$
for $x\ge x_0$
& \RR \lean{Young.positiveDensity_six},
  \texttt{SixDensityCombined.lean}; no hypotheses
& \RR lean-verified\\
\RR \lean{ThreeLogSmooth 200 (2^3900)}: every $n\ge2^{3900}$ is $a+b+c$
with $a,b,c>0$ and every prime factor of each at most $(\log n)^{200}$
& \RR \lean{Young.threeLogSmooth}, \texttt{ThreeLogSmoothFinal.lean};
  no hypotheses
& \RR lean-verified\\
\RR The same, along Young's Appendix~A route
& \RR \lean{Young.A11.young_density}, \texttt{lean/Young/A11.lean}
& \RR lean-verified\\
\RR The same, along Young's Appendix~A route
& \RR \lean{Young.Analytic.young_density_DS},
  \texttt{bv/WithBV/Final.lean}
& \RR lean-conditional\\
\bottomrule
\end{tabular}

\bigskip
\begin{tabular}{@{}p{0.26\textwidth}p{0.36\textwidth}p{0.32\textwidth}@{}}
\multicolumn{3}{@{}l}{\emph{Hypotheses of the last two rows}}\\
\toprule
Lean hypothesis & What it states & Source\\
\midrule
\RR \lean{FiveLogSmooth} (third row)
& \RR Every $n\ge n_0$ is a sum of at most five squares of positive
  integers whose prime factors are at most $(\log n)^\kappa$
& \RR Drappeau--Shao \cite[Thm~1.1]{DS} with $k=2$, $s=5$\\
\RR \lean{DrappeauShaoSquares} (fourth row)
& \RR The same, with exactly five squares of integers at most $\sqrt N$
& \RR Drappeau--Shao \cite[Thm~1.1]{DS}, stated as published\\
\RR \lean{LinearForms} (both)
& \RR For some $a>0$ and all large $s$, with $Y=2^s$, at least $a4^s/s^3$
  odd pairs $(u,v)\in[Y,2Y]\times[2Y,3Y]$ with $2u-1$, $2v-1$,
  $2(u+2v)-1$ all prime
& \RR Green--Tao \cite[Cor.~1.7]{GT}, as used in Young \S4.1\\
\RR \lean{SiegelWalfisz} (third row)
& \RR As in item B
& \RR Siegel--Walfisz; proved in Lean for the fourth row\\
\RR \lean{CollisionBound} (third row)
& \RR Uniform bound on colliding parameter triples
& \RR Young \S\S5 to 6; proved in Lean for the fourth row\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/lean-F.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item F: analytic infrastructure. Files are in
\texttt{Young/Analytic/} of the project \texttt{lean-analytic/lean}, namespace \lean{Young.Analytic} unless another is given.
No theorem here has hypotheses.}\label{tab:lean-F}
\begin{tabular}{@{}p{0.5\textwidth}p{0.26\textwidth}p{0.18\textwidth}@{}}
\toprule
Statement & Lean theorem, file & Status\\
\midrule
\RR Bombieri--Vinogradov: for $\theta<1/2$ and $A\ge1$,
$\sum_{q\le x^\theta}\max_a|\pi(x;q,a)-\pi(x)/\varphi(q)|\ll
x/(\log x)^A$
& \RR \lean{Young.Analytic.bv}, \texttt{BV.lean}
& \RR lean-verified\\
\RR Siegel--Walfisz, character form: $|\sum_{n\le x}\Lambda(n)\chi(n)|\ll_A
x\exp(-a\sqrt{\log x})$ for nonprincipal $\chi$ modulo $N\le(\log
x)^A$
& \RR \lean{Young.Analytic.siegelWalfisz}, \texttt{BV.lean}
& \RR lean-verified\\
\RR Siegel--Walfisz in residue classes, for $\psi(x;N,a)$
& \RR \lean{siegelWalfiszAP}, \texttt{SiegelWalfiszAP.lean}
& \RR lean-verified\\
\RR Prime number theorem in progressions with main term
$\mathrm{li}(n)/\varphi(q)$ and error $\ll_A n/(\log n)^A$, uniformly for
$q^4\le n$
& \RR \lean{pntAP}, \texttt{PNTAP.lean}
& \RR lean-verified\\
\RR Siegel's theorem: $L(1,\chi)\ge c(\epsilon)q^{-\epsilon}$, and no real
zero above $1-c(\epsilon)q^{-\epsilon}$, for real nonprincipal $\chi$
& \RR \lean{siegelLower}, \lean{siegelZeroFree}, \texttt{Siegel.lean}
& \RR lean-verified\\
\RR Multiplicative large sieve over primitive characters, constant 36
& \RR \lean{characterLargeSieve}, \texttt{BV.lean}
& \RR lean-verified\\
\RR At least $cx/\log x$ primes $P\le x$ with $P\equiv1\pmod{64}$
& \RR \lean{progressionCount}, \texttt{BV.lean}
& \RR lean-verified\\
\RR Vinogradov's minor arc bound for $\sum_{p\le N}\log p\,e(p\alpha)$,
via Vaughan's identity
& \RR \lean{RHDirect.Vinogradov.vinogradov_minor_arc_sup_bound}
& \RR lean-verified (item E build)\\
\RR The count of Young's \S4.1: for some $a>0$ and all large $s$, at
least $a4^s/s^3$ odd pairs $(u,v)$ near $2^s$ with $2u-1$, $2v-1$,
$2(u+2v)-1$ all prime
& \RR \lean{Young.Linear.linearForms},
  \lean{Young/Circle/LinMain.lean}
& \RR lean-verified (item E build)\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/lean-G.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Item G: supporting identities from the obstruction work.
The theorems of Section~\ref{sec:obstructions} are not in Lean. File
\texttt{ScalarMirror.lean}, which imports only Mathlib.}\label{tab:lean-G}
\begin{tabular}{@{}p{0.5\textwidth}p{0.26\textwidth}p{0.18\textwidth}@{}}
\toprule
Statement & Lean theorem & Status\\
\midrule
\RR If $r$ sign sequences of length $a$ have zero summed aperiodic
autocorrelation at every shift $d$ with $b\le d\le s$, where
$0<b$ and $2b\le a\le2s$, then $4\mid ra$
& \RR \lean{Young.Mirror.obstruction}
& \RR not rerun\\
\RR The same conclusion when three such families of lengths $a$, $b$,
$c$ ($c\le b$, $2b\le a\le2(b+c)$) have zero combined correlation at
each pair of shifts $d$ and $a+b+c-d$
& \RR \lean{Young.Mirror.fold_obstruction}
& \RR not rerun\\
\bottomrule
\end{tabular}
\end{table}

%% file: sections/referee.tex
\section{Independent review}\label{app:referee}
\providecommand\lean[1]{\nolinkurl{#1}}

Every section of this paper, and Young's paper itself, was refereed by
AI agents (Claude Code, model \texttt{claude-opus-5-5}) that did not
write the text they reviewed. No reviewer found a mathematical error or
a gap. The points that matter are of two kinds: inputs that are
themselves unrefereed or ineffective, and parts that no reviewer
checked. We list them below with each result.

The reviewers compared each cited theorem with its source text, which
they fetched, and ran their own scripts for the numerical checks.
These reviews are not a substitute for refereeing by human experts.
The reviewers shared a Lean library with the authors of the Lean
proofs, so their Lean work is not independent of those proofs. Their
paper checks and computations were done separately.

\subsection{The paper as a whole}
\lean{claude-referee2} refereed the whole paper cold, as a journal
referee would, against local copies of every source it cites. It found
no mathematical error and no gap in Sections~\ref{sec:framework}
to~\ref{sec:obstructions}, recomputed every constant it could reach
(all agree with the text), and recommended minor revision. Its other
findings concern claims that said more than the evidence supports, and
exposition. \lean{claude-review-primes} read every section in
successive passes and also found no mathematical error. In
Section~\ref{sec:explicit} it checked the constants, the packet tables,
the proof of the three smooth summands theorem, the specializations of
BMOR and Helfgott and the final counts, but not the cubic Fourier
estimate, the moment estimates, or the proofs of the base packets and
exact packets; \lean{claude-referee2} checked those. The two reviews
disagree on nothing.

\subsection{Young's paper (item E)}
\lean{claude-review-base} refereed Young's paper \cite{YoungDensity}
(Hexagon 2612.08633v1). It found no gap that breaks Theorem~1.1 and
recommended acceptance after minor revision. The proof uses no
unproved hypothesis. Its analytic inputs are four theorems: Green and
Tao's unconditional count for a complexity one system
\cite[Corollary~1.7]{GT}, the Siegel--Walfisz theorem, the arithmetic
large sieve, and the five friable squares theorem of Drappeau and Shao
\cite[Theorem~1.1]{DS}. Each was compared with its source text.

Every lemma was found correct. Lemmas 2.1, 2.2 and 3.1 to 3.3 and the
example of \S7.1 were checked by building the matrices at small
parameters (Table~\ref{tab:review-matrices}). All checks are exact
integer computations, and negative controls (non-commuting inputs, a
flipped sign, swapped labels) were rejected. The sieve estimates of
\S\S5 to 6 were checked on paper. Theorem~1.1 itself is proved in Lean
with no hypotheses, by a route that differs from Young's at one step
(item E of Appendix~\ref{app:verification}).

\input{tables/review-matrices}

The remarks on Young's paper, none of which affects the theorem:
\begin{itemize}
\item The proof is ineffective, through Siegel--Walfisz and the
  $o(1)$ terms of Green--Tao, so $\delta$ and $x_0$ cannot be computed
  from it. The paper does not claim otherwise.
\item The citation ``Corollary~1.7'' of Green and Tao was checked
  against the arXiv version (math/0606088), where it covers the system
  used. The numbering in the published version was not checked.
\item The sentence after (4.4), ``the residue is 1 modulo four since
  $u,L$ are odd'', is true but unused; the Paley conference matrix
  works for every odd prime.
\item Lemma~3.2 states $X_1$ but not $Y_1$. The paper needs only $X_1$;
  small examples with $c=1$ need $Y_1$, which follows by the same
  argument.
\item The proof of Lemma~3.1 uses $\ell\ge3c$ in the list of omitted
  labels; the statement could say where.
\item The alternative citation of Wu and Xi in \S4.2 was not checked
  and is not needed.
\end{itemize}
Of the preprints Young cites, Kolpakov's packet operations
(2612.00445v3) were checked by computation and its excess bookkeeping
on paper. Young's \cite{YoungPackets} is cited only for comparison.

\subsection{Almost all multiples of 64 (item A)}
Section~\ref{sec:almost} was refereed by \lean{claude-young-review},
and its text was checked again by \lean{claude-review-primes} and
\lean{claude-referee2}. Every external theorem is used inside its
published hypotheses: Ter\"av\"ainen's Theorem~1.1 \cite{Teravainen}
at $H=X'$ with a cutoff far below the allowed range; Khale's zero-free
region \cite[Theorem~1.1]{Khale} together with the classical region
and Siegel's theorem below height 10; and Young's Lemmas 5.1 and 5.2
inside their stated ranges. Each deduction was checked on paper,
including every step of the proof of Lemma~\ref{forms} and the
generalized von Neumann step, which follows Green and Tao
\cite[Proposition~7.1 and Appendix~C]{GT}. Lemma~\ref{forms} is proved
uniformly in the cutoff $z\le(\log Y)^{14}$, which
Section~\ref{sec:sixteen} needs. The finite and combinatorial steps
(the 18 linear forms are pairwise nonproportional, the local count,
the parameter congruences and sizes, the Chebyshev step with its order
of limits) were also checked in Lean.

The point that matters most is that the unconditional argument rests
on Ter\"av\"ainen's Theorem~1.1, an arXiv preprint (2026) that has not
been refereed. The paper uses it exactly as stated.

\lean{claude-young-review} also wrote the Lean chain that reduces
items A and B to two statements, Lemma~\ref{forms} and the
estimate~\eqref{short}, and compared each Lean statement with the
paper's clause by clause. The differences are harmless: the Lean Euler
product is truncated at $(\log Y)^A$, which changes it by a factor
$1+O((\log Y)^{-A})$, and the Lean error term has one constant where
the paper allows dependence on $z$ and $A$, which the paper's bound
with $A+7$ in place of $A$ covers. The Lean form of~\eqref{short} is
uniform in the modulus $d$, which Section~\ref{sec:almost} needs, and
allows $d=1,2$, which that section treats through
$L(s,\chi_0\bmod4)=(1-2^{-s})\zeta(s)$, so that Khale's theorem at
modulus four covers them. Both deductions from the published theorems
are also proved in Lean: \eqref{short} from Khale's theorem, and
Lemma~\ref{forms} from Ter\"av\"ainen's theorem, with an error $o(1)$
relative to the main term, which is the form the argument uses
(Appendix~\ref{app:verification}). \lean{claude-review-primes} compared
the Lean statement of Khale's Theorem~1.1 with his paper and found that
it matches. It did the same for Ter\"av\"ainen's Theorem~1.1 (the
Cram\'er and Siegel models, the Gowers norm, the ranges and the bound),
with the same result.

\subsection{Prime targets (item B)}
No gap was found in Section~\ref{sec:primes}, for either $H(4096P)$
or $H(4P)$ with $P\equiv1\pmod{64}$. The section was refereed by
\lean{claude-review-primes} and checked again by
\lean{claude-referee2}. The range of auxiliary primes in
Lemma~\ref{lem:aux} is empty unless $x\ge\exp(1.05\cdot10^{16})$. The theorem is asymptotic and claims
nothing below that point. \lean{claude-review-primes} also compared the
Lean hypothesis \lean{ThreeLogSmooth} with Drappeau and Shao's
Theorem~2.4 \cite{DS} and found that it matches.

The pairing step $H(s(P-1))\Rightarrow H(4s^2P)$ of
Lemma~\ref{lem:prime-fill} was built and checked for the 19 cases with
$P\le23$ and $s\in\{1,2,4\}$ for which the script had a Hadamard matrix
of order $s(P-1)$ (5 further cases were skipped for that reason),
including $P\equiv3\pmod4$. A run of the whole chain on primes up to
$200000$, with all size conditions dropped, reached about 41\% of them,
mostly in degenerate ways. At these sizes the theorem's own parameters
are empty, so this tests the algebra of the chain and not the theorem.

\subsection{Order \texorpdfstring{$16m$}{16m} (item C)}
\lean{claude-review-four} checked every analytic step of
Section~\ref{sec:sixteen} on paper, and \lean{claude-referee2} checked
the section again; no gap was found. The cited theorems
(Ter\"av\"ainen, Khale, Young's Lemmas 5.1 and 5.2, the arithmetic
large sieve) are used inside their stated ranges. The matrix
construction of Lemma~\ref{thm:four} was checked line by line by
\lean{claude-review-primes} and by \lean{claude-referee2}, against
Young's Lemmas~3.1 and 3.2. That check covers the parity conditions
that make each input matrix exist, the quaternion identity behind the
symmetric blocks, the column labels and their counts, and the final
compression to $R(4N,4d)$. The lemma is also proved in Lean, and the
Lean proof of the whole result rests on Lemma~\ref{forms}
and~\eqref{short} only (item C of Appendix~\ref{app:verification}).

The result is ineffective, as the section states: both treatments of a
possible Siegel zero use Siegel's theorem. The cutoff
$z=(\log X)^{12}=(\log Y)^{40/3}$ lies under the limit $(\log Y)^{14}$
of Lemma~\ref{forms} with a small margin, so changing the exponent
$9/10$ in the definition of $Y$ would break it.

Exact computation of the representation count at small scales gives
first moments within the range shown in
Table~\ref{tab:review-numbers}, against the prediction from the
singular series. At these scales almost every $n$ has one
representation, so the computation tests the first moment and the
admissibility of parameters, not the off-diagonal estimates of the
second moment, which need scales out of reach.

\subsection{Explicit bounds (item D)}
\lean{claude-referee2} checked the proof in Section~\ref{sec:explicit}
of $D(x)\ge x/2^{1678}$ and of the cutoff $\mathrm{tower}(1769)$ and
found no gap. It recomputed the finite calculation that sets the base
packets, every numerical constant of the Fourier estimates, the
moment constant and the final density coefficient
(Table~\ref{tab:review-numbers}). It also checked the cubic Fourier
estimate, which no other reviewer did.

\lean{claude-review-cutoff} checked the packet calculus on
actual polynomial matrices (product, sum, insertion, binary expansion)
for small lengths, and ran the greedy and Golay constructions on
actual integers. The constants $x/2^{1678}$ and $\mathrm{tower}(1769)$
are also proved in Lean (item D of Appendix~\ref{app:verification}).

The section cites two effective theorems, BMOR's Theorem~1.2
\cite{BMOR} and Helfgott's Main Theorem \cite{Helfgott}.
\lean{claude-review-primes} and \lean{claude-referee2} each compared
the paper's statements, and the Lean statements, with the published
texts constant by constant, and found that they match;
\lean{claude-referee2} also rederived from the source the weakened
form of Helfgott's bound that the section uses. The proofs in those two
papers were not refereed.

A later comparison by \lean{claude-lean-scout} with an independent Lean
formalization of Helfgott's work \cite{GoldbachCorrection} found that
the constant $0.5$ in his Main Theorem, in both the arXiv and the book
version \cite[Thm~3.1.1]{HelfgottBook}, does not follow from his own
estimates; that formalization uses $0.8764$, and also
$2.511$ and $3.8$ in place of the book's $2.5$ and $3.36$. That
formalization assumes Platt's published numerical verification of the
zeros of $L$-functions up to a finite height, which is a computation
and not the generalized Riemann hypothesis.
Section~\ref{sec:explicit} uses only the weaker form of
Theorem~\ref{thm:helf}. \lean{claude-review-primes} checked on paper
that it follows from the corrected estimate as well: the first case
gives the bound with $39.1$ in place of $1000$, and the second holds
once $\log x\ge4000$. The corrections themselves were not rechecked.

\input{tables/review-numbers}

\subsection{Obstructions (item G)}
The three theorems of Section~\ref{sec:obstructions} were refereed on
paper by \lean{claude-review-primes} and \lean{claude-referee2} and
found correct. The step a reader is most likely to doubt, the
existence of invariant centres for closed paths of rules in the
second theorem, was checked in detail by both. Both also found the
proof of that theorem correct but compressed.

Separate computations by \lean{claude-scalar-search} test the
constructions this section is about; they do not test its theorems.
The matrix step that turns complementary sign sequences into a
labelled weighing matrix was checked numerically up to order $1152$.
A three-piece folding construction was checked in its infinite family
$b=2^k+5$ for $k\le9$ (lengths up to $1557$); that family applies one
fixed affine rule to the lengths of its input, so it adds no positive
density (an argument on paper by the same agent). A search for base
sequences reached $BS(20,19)$, that is $m=19$, against $m\le38$ in the
literature.

%% file: tables/review-matrices.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Constructions of Young's paper built and checked by exact
integer computation in the review of Young's paper. $R(t,b)$ is a
labelled weighing matrix of weight $t$ and width $b$
(Section~\ref{sec:framework}).}\label{tab:review-matrices}
\begin{tabular}{@{}p{0.3\textwidth}p{0.26\textwidth}p{0.38\textwidth}@{}}
\toprule
Construction & Parameters & Result\\
\midrule
\RR Lemma~3.2, conference block form & \RR $p=5,13,17,29,37,41$
  & \RR $CC^{\mathsf T}=pI$; $A,B$ symmetric, $AB=BA$, $A^2+B^2=pI$\\
\RR Lemma~3.2, $X_w$ and $Y_w$ & \RR $w=1,3,7,9,15,19,21$
  & \RR Hadamard of orders $4w$; every side-4 block of each $X_w$ commutes
  with every block of each $Y_w$\\
\RR Lemma~3.3 & \RR $p=3,5,13,17,29$
  & \RR $R(2p,2)$; $H(12)$, $H(20)$, $H(52)$, $H(68)$, $H(116)$\\
\RR Packets (Appendix~A.1) & \RR lengths $2,3,8,9,17,54,102,204$
  & \RR $PP^*=2aI$, signed permutation colour blocks\\
\RR Lemma~2.2 & \RR packets of length $3,17,204$
  & \RR $R(6,4)$, $R(34,4)$, $R(6,8)$, $R(408,16)$; filled $H(24)$,
  $H(136)$, $H(48)$\\
\RR Lemma~3.1, $s=1$ & \RR $q=3$, $\ell=12$, $c=4$ & \RR $R(88,32)$; filled $H(2816)$\\
\RR Lemma~3.1, $s=4$ (\S4.3 form) & \RR $u=1$, $v=1$, $q=5$
  & \RR $R(136,8)$; filled $H(1088)$, $1088=64\cdot17$\\
\RR Lemma~3.1, $s=4$, $\ell>3c$ & \RR $u=1$, $v=3$, $q=5$
  & \RR $R(328,24)$; filled $H(7872)$, $7872=64\cdot123$\\
\RR Lemma~3.1, $s=4$, Young \S7.1 & \RR $u=3$, $v=3$, $q=5$
  & \RR $R(408,24)$, plus $R(408,16)$ gives $R(408,40)$; $H(40)$ by
  Lemma~3.3; filled $H(16320)=H(64\cdot5\cdot51)$\\
\bottomrule
\end{tabular}
\end{table}

%% file: tables/review-numbers.tex
\begin{table}[htbp]
\centering\footnotesize
\caption{Numbers recomputed by the reviewers with their own scripts.
``Paper'' is the value or bound the paper states, or the prediction it
is compared with.}\label{tab:review-numbers}
\begin{tabular}{@{}p{0.36\textwidth}p{0.26\textwidth}p{0.32\textwidth}@{}}
\toprule
Quantity & Paper & Recomputed\\
\midrule
\multicolumn{3}{@{}l}{\emph{Explicit bounds (Section~\ref{sec:explicit})}}\\
\RR Sizes of the three finite sets of the base calculation
  & \RR $300$, $35621$, $345364$ & \RR match\\
\RR The 15 charge values $C_w(L)\le B+L-1$, and the extension they give
  & \RR ending at $(1430,103)$; then $(3914,181)$ & \RR match\\
\RR Packet costs of the exact step
  & \RR $G_3=2091$; $w_3+835+11=1677$ & \RR match\\
\RR Constants of the Fourier estimates (decay, box, tail, cubic main
  term, central term)
  & \RR as printed & \RR all agree\\
\RR Euler products $E_{26}$, $E_{12}$, $H_0$
  & \RR $<3.2$, $<1.31$, $<4$
  & \RR $[3.15159,3.15161]$, $[1.298846,1.298848]$,
  $[3.803243,3.803246]$ (interval arithmetic); also proved in Lean\\
\RR Moment coefficient & \RR $<34{,}000{,}000$
  & \RR $33{,}065{,}101$ with the rounded constants, $30{,}438{,}205$
  with the certified ones\\
\RR Singular series of the three-prime count
  & \RR $\mu(d)^4/(4\varphi(d)^3)$ for odd $d$; $9/16$ from $d=1,2,3,6$
  & \RR match, computed from the definitions for $d\le60$\\
\RR Final density coefficient
  & \RR $>1/3264000000\approx3.0637\cdot10^{-10}$
  & \RR $3.3028\cdot10^{-10}$, 7.8\% above\\
\multicolumn{3}{@{}l}{\emph{Order $16m$ (Section~\ref{sec:sixteen}), at small scales}}\\
\RR First moment $S_1/(XY)$, $Y=2\cdot10^4$, $10^5$, $5\cdot10^5$
  & \RR singular series prediction $3.96\cdot10^{-4}$
  & \RR $3.60$, $3.38$, $3.95\cdot10^{-4}$\\
\RR Width bound $b\le44Y^2$ over $3.2$ million triples
  & \RR no violation & \RR none; largest $b/Y^2=40.2$\\
\RR Local densities $\rho_\ell$
  & \RR $\rho_\ell=2/\ell+O(\ell^{-2})$
  & \RR $\rho_3=0.625$; $|\rho_\ell-2/\ell|\,\ell^2\le1.07$ for $\ell<200$\\
\multicolumn{3}{@{}l}{\emph{Prime targets (Section~\ref{sec:primes})}}\\
\RR Pairing step $H(s(P-1))\Rightarrow H(4s^2P)$
  & \RR construction & \RR Hadamard in all 19 cases with $P\le23$, $s\in\{1,2,4\}$ and $H(s(P-1))$ in a small table\\
\bottomrule
\end{tabular}
\end{table}